%% file: main.tex
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\IfFileExists{mathpazo.sty}{\usepackage{mathpazo}}{}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{graphicx,booktabs,array,longtable,tabularx}
\usepackage{tikz}\usetikzlibrary{arrows.meta}
\usepackage{tocloft}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{hyperref}
\definecolor{linkblue}{RGB}{22,76,128}
\hypersetup{colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
 pdftitle={Point masses maximise the region of strong gravity. Sharp gradient bounds for every anisotropic p-Laplacian and convex order for Newtonian excess measures},
 pdfauthor={Eren Ercan}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\title{\vspace{-2.7em}Point masses maximise the region of strong gravity\\[3pt]
\large Sharp gradient bounds for every anisotropic $p$-Laplacian\\
and convex order for Newtonian excess measures}
\author{Eren Ercan\\\small\href{mailto:eren321@gmail.com}{eren321@gmail.com}}
\date{\small 30 December 2026\vspace{-1.25em}}
\begin{document}
\maketitle
\begin{abstract}
Among positive measures of given mass on $\mathbb R^d$, $d\ge2$, a point mass maximises the volume where the Newtonian field $g_\mu=\nabla\Delta^{-1}\mu$ exceeds any prescribed strength. This gives the sharp weak-type $(1,d/(d-1))$ constant. In the plane it gives $|\{|P'|>\lambda|P|\}|\le\pi n^2/\lambda^2$ for every polynomial of degree $n$. The proof removes mass by taking maxima over balls of variable radius. Near equality for an integrated power forces concentration of the source and closeness of the observation set to a ball.

For every norm $H$, every $1<p<\infty$ and every finite positive measure of mass $M$, we construct whole-space solutions of the anisotropic $p$-Laplace equation by approximation. Every resulting solution satisfies, for $\lambda>0$ and $W$ the dual unit ball,
\[
 |\{H(D U)\ge\lambda\}|\le |W|\left(\frac{M}{d|W|\lambda^{p-1}}\right)^{d/(d-1)} .
\]
A pole gives equality. A Hamilton--Jacobi evolution proves the bound for general increasing flux laws with a radial exterior profile.

For every probability $\mu$, the displacement $x\mapsto x-tg_\mu(x)$ pushes Lebesgue measure to $dx+t\nu_t[\mu]$ for a probability $\nu_t[\mu]$. A point source gives the extremal convex remainder. We prove $W_1(\nu_t[\mu],\mu)\le C_dt^{1/d}$ without moment assumptions and obtain one c\`adl\`ag martingale for all times when $\mu$ has finite first moment. Every nonzero projection has infinite $d$-th moment at positive times. An atom lowers the threshold to $d/(d-1)$.
\end{abstract}

\enlargethispage{12pt}{\linespread{.90}\small\setlength{\cftbeforesecskip}{0pt}\setlength{\parskip}{0pt}\renewcommand{\cftsecfont}{\normalfont\small}\renewcommand{\cftsecpagefont}{\normalfont\small}\tableofcontents}
\clearpage

\section*{Table of results}
\addcontentsline{toc}{section}{Table of results}
\renewcommand{\arraystretch}{1.1}
\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.48\textwidth}>{\raggedright\arraybackslash}p{0.19\textwidth}@{}}
\toprule
Input or hypotheses & Conclusion & Statement and proof\\
\midrule
\endfirsthead
\toprule
Input or hypotheses & Conclusion & Statement and proof\\
\midrule
\endhead
Finite positive measure \(\mu\) of mass \(M\) on \(\mathbb R^d\), \(d\ge2\) & \(|\{|g_\mu|>\lambda\}|\le|\{M|K_d|>\lambda\}|\) for every \(\lambda>0\); for \(M>0\), equality at arbitrarily large levels only for point masses &
\hyperref[thm:field]{Theorem \ref*{thm:field}}; \hyperref[sec:proof]{proof}\\
$0<q<d/(d-1)$, fixed observation volume & Stability for the integral of $|g_\mu|^q$, with the optimal power for source concentration & \hyperref[thm:stability]{Theorem \ref*{thm:stability}}\newline\hyperref[pf:stability]{proof}\\
Finite positive measure, any norm $H$, $1<p<\infty$ & Solutions by approximation of the anisotropic $p$-Laplace equation satisfy the sharp point-source bound at every level & \hyperref[thm:allp]{Theorem \ref*{thm:allp}}\newline\hyperref[sec:allp]{construction}\\
$1<p<d$, finite energy for any norm, or truncations as in Theorem~\ref{thm:ptrunc} & Sharp distribution bound for $H(\nabla U)$ with coefficient given by the dual unit ball $W$ & \hyperref[thm:ptrunc]{Theorem \ref*{thm:ptrunc}}\newline\hyperref[cor:allenergy]{Corollary \ref*{cor:allenergy}}\\
Increasing flux $F$, prescribed exterior profile & Point source bound $|W|(M/(d|W|F(\lambda)))^{d/(d-1)}$, including all $p>1$ & \hyperref[thm:flux]{Theorem \ref*{thm:flux}}\newline\hyperref[sec:exterior]{proof}\\
Finite positive measure & \(\int\Phi(|g_\mu|)\le\int\Phi(M|K_d|)\) for every nondecreasing \(\Phi\ge0\) &
\hyperref[cor:monotone]{Corollary \ref*{cor:monotone}}\\
Polynomial \(P\) of degree \(n\) & \(|\{|P'|>\lambda|P|\}|\le\pi n^2/\lambda^2\) &
\hyperref[cor:polynomial]{Corollary \ref*{cor:polynomial}}\\
Borel set \(E\), least mass \(\operatorname{cap}_\nabla(E)\) whose field is at least one on \(E\) & \(|E|\le\omega_d(\operatorname{cap}_\nabla(E)/s_d)^{d/(d-1)}\), with equality for balls &
\hyperref[cor:capacity]{Corollary \ref*{cor:capacity}}\\
Normal matrix \(A\), vector \(b\) & The mean over \(\theta\) of the squared departure from normality of \(A+re^{i\theta}bb^*\) is nondecreasing in \(r\) &
\hyperref[thm:normal]{Theorem \ref*{thm:normal}}; \hyperref[sec:matrices]{proof}\\
Complex measure in the plane & Sharp logarithmically averaged inequality for its Cauchy transform &
\hyperref[thm:complex]{Theorem \ref*{thm:complex}}; \hyperref[sec:matrices]{proof}\\
Subharmonic \(u\), affine \(\omega(y)\) & The maximum of \(u\) over the ball \(B(y,\mathsf N^{-1}(\omega(y)))\) is subharmonic in \(y\) &
\hyperref[lem:moving]{Lemma \ref*{lem:moving}}\\
\midrule
Arbitrary probability, \(d\ge2\) & Positive excess of mass \(t\); convex integral comparisons; joint source and inverse-time Jensen inequality &
\hyperref[thm:main]{Theorem \ref*{thm:main}}; \hyperref[sec:construction]{construction}; \hyperref[sec:comparison]{comparison}\\
Arbitrary probability, \(d\ge2\) & \(W_1(\nu_t[\mu],\mu)\le C_dt^{1/d}\), with no source moment assumption &
\hyperref[thm:transport]{Theorem \ref*{thm:transport}}; \hyperref[sec:transport]{proof}\\
Any nonzero linear image & Every \(d\)-th and higher output moment is infinite; criterion at each \(p>1\); all moment orders are invariant in positive time &
\hyperref[thm:moments]{Theorem \ref*{thm:moments}}; \hyperref[sec:high-moments]{proof}\\
Source with at least one atom & Infinite \(d/(d-1)\)-th moment in every nonzero linear image, with no condition on the remaining source &
\hyperref[cor:atomic-moments]{Corollary \ref*{cor:atomic-moments}}\\
Convex Lipschitz test; averaged Laplacian bound & Sharp bound attained by the radial Huber function and a point source &
\hyperref[thm:curvature]{Theorem \ref*{thm:curvature}}; \hyperref[sec:curvature]{proof}\\
\(0<q<d/(d-1)\) & Point-source moments in closed form; sharp additive increment for \(q\ge1\) &
\hyperref[sec:gamma]{gamma formula}; \hyperref[sec:sharp-moments]{increment}\\
Arbitrary source; or finite \(q\)-moment & Joint weak continuity and universal scaling limit; convergence in moment topology when available &
\hyperref[sec:continuity]{weak topology}; \hyperref[sec:moment-topology]{moments}\\
Finite first moment & One c\`adl\`ag martingale at all times, with a covariance identity under finite second moment and field energy &
\hyperref[thm:mart]{Theorem \ref*{thm:mart}}\newline\hyperref[sec:quadratic]{covariance}\\
Finite positive source or constant positive definite elliptic matrix & Mass scaling and affine form of all principal comparisons &
\hyperref[sec:affine]{formulas and proof}\\
\bottomrule
\end{longtable}
\normalsize
\renewcommand{\arraystretch}{1}

\section{The region of strong field}\label{sec:introduction}

\subsection{The sharp inequality}

How should a given mass be distributed so that gravity exceeds a prescribed strength in the largest possible region? Splitting it into distant pieces is wasteful, but pieces at a moderate distance reinforce each other, and the region need be neither connected nor nearly round. We show that nothing beats a single point.

Write \(s_d=|S^{d-1}|\), \(\omega_d=|B_1|=s_d/d\), and normalise the Newtonian kernel by
\[
K_d(x)=\frac{x}{s_d|x|^d},\qquad \operatorname{div}K_d=\delta_0 .
\]
For a finite positive Borel measure \(\mu\) on \(\mathbb R^d\), \(d\ge2\), the field
\[
g_\mu=K_d*\mu
\]
is defined by an absolutely convergent integral at almost every point. It satisfies \(\operatorname{div}g_\mu=\mu\), and for \(d=3\) the gravitational acceleration caused by \(\mu\) is \(-4\pi G\,g_\mu\).

\begin{theorem}[Sharp field inequality]\label{thm:field}
Let \(\mu\) be a finite positive Borel measure on \(\mathbb R^d\), \(d\ge2\), with total mass \(M\). For every \(\lambda>0\),
\begin{equation}\label{eq:field}
\boxed{\quad
\bigl|\{x:|g_\mu(x)|>\lambda\}\bigr|\ \le\ \bigl|\{x:M|K_d(x)|>\lambda\}\bigr|
=\omega_d\Bigl(\frac{M}{s_d\lambda}\Bigr)^{d/(d-1)} .
\quad}
\end{equation}
Moreover, with \(\beta=d/(d-1)\),
\[
\lim_{\lambda\to0}\lambda^{\beta}\bigl|\{|g_\mu|>\lambda\}\bigr|=\omega_d\Bigl(\frac M{s_d}\Bigr)^{\beta},
\qquad
\lim_{\lambda\to\infty}\lambda^{\beta}\bigl|\{|g_\mu|>\lambda\}\bigr|=\frac{\omega_d}{s_d^\beta}\sum_{x}\mu(\{x\})^{\beta} .
\]
For \(M>0\), equality in \eqref{eq:field} along a sequence \(\lambda_j\to\infty\) holds only if \(\mu\) is a point mass.
\end{theorem}

For \(d=3\) a body of mass \(M\) produces an acceleration larger than \(a\) in a region of volume at most \(\frac{4\pi}3(GM/a)^{3/2}\). In harmonic analysis it is the best constant in the weak-type \((1,d/(d-1))\) inequality for \(\nabla\Delta^{-1}\) on positive measures. On the line, with the kernel \(1/x\), the corresponding statement is the classical identity of Boole and Loomis \cite{Boole,Loomis}, \(|\{|\sum_jm_j/(x-x_j)|>\lambda\}|=2\sum_jm_j/\lambda\). Sharp weak-type constants are rare in several variables; for the Riesz transforms, where point masses are not extremal, see \cite{BHV}. At a single level equality also occurs for other measures, for example for radial measures with \(\mu(B_r)>s_d\lambda r^{d-1}\) whenever \(\omega_dr^d\) is smaller than the right side of \eqref{eq:field}.

The strength of \eqref{eq:field} is that the comparison holds level by level. Minkowski's inequality gives \(\int_E|g_\mu|\le\sup_y\int_EM|K_d(x-y)|\,dx\) for every set \(E\), and hence a comparison of all convex functionals. It does not control the volume of a level set with the right constant, because the weak \(L^{d/(d-1)}\) functional is not convex. The direction of the field is essential as well. For the scalar potential \(s_d^{-1}\int|x-y|^{1-d}\,d\mu(y)\), which dominates \(|g_\mu|\), the analogous inequality is false: the kernel \(|x|^{1-d}\) is strictly subharmonic away from the origin, so the region above a given level grows when a point mass is spread over a small sphere.

\begin{figure}[!t]
\centering
\makebox[\textwidth][c]{\input{fig_field_flow.tex}}
\caption{The inequality and its proof in the plane, for five point masses \(0.36,\,0.22,\,0.17,\,0.15,\,0.10\); units are chosen so that the critical field strength is \(1\) and a single mass \(1\) has the unit disc as its region of strong gravity (dashed). (a)~The region \(\{|\nabla u_0|\ge1\}\) of the five masses. (b)~The deformation used in the proof, with \(\delta=1/10\): the regions \(\{|\nabla u_k|\ge1\}\) for \(k=0,1,2,\dots\), from light to dark. Every \(u_k\) is subharmonic, and its mass follows the law \((1-t)^{d-1}\) of a shrinking point mass. (c)~The volume lost in one step (points) is at most the flux \(s_dm_k\delta\) (thin segments). As the step size tends to zero and the mass tends to zero, the remaining area vanishes. Thus the initial volume is at most \(\int_0^1s_d(1-t)^{d-1}dt=\omega_d\). The grid calculation illustrates the proof. Panel (b) closes narrow gaps at gradient jumps for display. The areas in (c) use the unfiltered grid, and the dashed curve is the point-source area.}
\label{fig:flow}
\end{figure}

\subsection{The idea of the proof}

Scale so that \(\lambda=1\), and write the field as \(\nabla u\) with a subharmonic potential \(u\) that behaves like \(m\,\mathsf N(|x|)\) at infinity, where \(\mathsf N(r)=\log r\) for \(d=2\) and \(\mathsf N(r)=-r^{2-d}/(d-2)\) for \(d\ge3\). For a point mass the region \(\{|\nabla u|\ge1\}\) is a ball of radius \(m^{1/(d-1)}\). Let this radius shrink with speed one; the mass must then decrease by the law
\[
m(t)=\bigl(m^{1/(d-1)}-t\bigr)^{d-1},
\]
and the volume decreases at the rate \(s_dm(t)\), the flux of the field. We impose the same law on an arbitrary potential:
\begin{equation}\label{eq:strategy}
\begin{array}{c}
u\ \longmapsto\ u_t\ \text{ subharmonic, with mass }m(t),\\[1mm]
\bigl|\{|\nabla u|\ge1\}\bigr|\ \le\ \bigl|\{|\nabla u_t|\ge1\}\bigr|+\displaystyle\int_0^ts_dm(\tau)\,d\tau .
\end{array}
\end{equation}
As \(t\uparrow m^{1/(d-1)}\), the remaining mass and volume vanish. This gives \eqref{eq:field}.

Two operations have to be combined. The eikonal flow \(u^\delta(y)=\max_{|x-y|\le\delta}u(x)\) moves the boundary of the region with speed one and loses no more than the flux, but it keeps the mass. The operator
\[
\Psi_\delta u(y)=\inf_{R\ge\delta}\Bigl\{\max_{|x-y|\le R}u(x)-\delta^{d-1}\mathsf N(R)\Bigr\}
\]
has the required mass, and it agrees with \(u^\delta\), up to a constant, wherever \(|\nabla u^\delta|\ge1\). What has to be proved is that \(\Psi_\delta u\) is subharmonic, that is, that the reduced mass distribution is still positive. An infimum of subharmonic functions is in general not subharmonic. It is so here because of Lemma~\ref{lem:moving}: the maximum of a subharmonic function over the ball \(B(y,R(y))\) is subharmonic in \(y\) as soon as \(\mathsf N(R(y))\) is an affine function. The proof transports a small sphere of centres to a small sphere around the maximum point by a conformal linear map, and dimension enters through a defect that has a sign, \(2(d-2)\bigl(|e+\kappa|-e\cdot(e+\kappa)\bigr)\ge0\).

The flux argument survives a change of equation. For the anisotropic $p$-Laplacian the flux of a gradient $q$ is $H(q)^{p-1}DH(q)$, where we first take $H$ smooth and uniformly convex as in Section~\ref{sec:flux}. A point source has constant flux through dilates of the dual unit ball. To recover this law for general data, we evolve the potential with a speed depending on the gradient. A slope above the threshold travels just as in the eikonal flow, whereas a small exterior slope moves fast enough to remove the prescribed mass. Theorem~\ref{thm:flux} makes this precise for general increasing fluxes.

For every norm $H$ and $1<p<\infty$, Theorem~\ref{thm:allp} constructs solutions by approximation for every finite positive measure $\mu$ of mass $M$. With $W$ the dual unit ball and $D U$ the gradient defined by truncation, the assertion is
\[
 -\operatorname{div} Z=\mu,\quad Z\in\partial(H^p/p)(D U),\qquad
 |\{H(D U)\ge\lambda\}|\le |W|\left(\frac{M}{d|W|\lambda^{p-1}}\right)^{d/(d-1)}.
\]
Here $\partial$ is the convex subdifferential. Figure~\ref{fig:polyhedral} shows why a set of possible fluxes is needed. The bound holds for every limit in that construction and for every finite-energy solution when $p<d$ (Corollary~\ref{cor:allenergy}).

\subsection{Consequences}

\begin{corollary}[All monotone functionals]\label{cor:monotone}
Let \(\mu\) be as in Theorem~\ref{thm:field}. For every nondecreasing \(\Phi:[0,\infty)\to[0,\infty]\) and every Borel set \(E\) of finite volume, with \(E^*\) the centred ball of the same volume,
\[
\int_{\mathbb R^d}\Phi(|g_\mu|)\,dx\le\int_{\mathbb R^d}\Phi(M|K_d|)\,dx,
\qquad
\int_E\Phi(|g_\mu|)\,dx\le\int_{E^*}\Phi(M|K_d|)\,dx .
\]
In particular \(\|g_\mu\|\le M\|K_d\|\) in every rearrangement-invariant quasi-norm, and \(\int_E|g_\mu|^q\le M^q\int_{E^*}|K_d|^q\) for all \(0<q<d/(d-1)\).
\end{corollary}

For \(q\ge1\) the last bound follows from Minkowski's inequality. For \(0<q<1\), and for the logarithmic mean \(\int_E\log|g_\mu|\le\int_{E^*}\log(M|K_d|)\) obtained as \(q\to0\), convexity gives nothing.

\begin{corollary}[Logarithmic derivatives]\label{cor:polynomial}
Let \(P\) be a complex polynomial of degree \(n\ge1\). For every \(\lambda>0\),
\[
\Bigl|\Bigl\{z\in\mathbb C:\Bigl|\frac{P'(z)}{P(z)}\Bigr|>\lambda\Bigr\}\Bigr|\le\frac{\pi n^2}{\lambda^2},
\]
with equality for \(P(z)=(z-a)^n\).
\end{corollary}

The size of the set where a logarithmic derivative is large has been studied since Macintyre and Fuchs \cite{MacintyreFuchs}. For its one-dimensional Hausdorff content a logarithmic factor in \(n\) is unavoidable; see Anderson and Eiderman \cite{AndersonEiderman}. For area there is no such loss, and the constant is that of a single multiple root.

\begin{corollary}[An isoperimetric inequality for fields]\label{cor:capacity}
For a Borel set \(E\subset\mathbb R^d\) let \(\operatorname{cap}_\nabla(E)\) be the infimum of the masses \(\mu(\mathbb R^d)\) of positive measures with \(|g_\mu|\ge1\) almost everywhere on \(E\). Then
\[
|E|\le\omega_d\Bigl(\frac{\operatorname{cap}_\nabla(E)}{s_d}\Bigr)^{d/(d-1)},
\]
with equality for balls: \(\operatorname{cap}_\nabla(B_r)=s_dr^{d-1}=|\partial B_r|\).
\end{corollary}

In the plane this is dual to the Ahlfors--Beurling inequality \(|E|\le\pi\gamma(E)^2\) for the analytic capacity \(\gamma\), in which Cauchy transforms are bounded above by one \cite{AhlforsBeurling}. Here they are bounded below.

\begin{corollary}[Speed of planar flows]\label{cor:euler}
Let \(v(t)\) be the Biot--Savart velocity on \(\mathbb R^2\) of an Euler or Navier--Stokes flow with nonnegative initial vorticity in \(L^1\cap L^\infty\) of integral \(\Gamma\). For all times \(t\ge0\) and all \(\lambda>0\),
\[
|\{x:|v(x,t)|>\lambda\}|\le\frac{\Gamma^2}{4\pi\lambda^2}.
\]
For a uniform background velocity $V$ the same estimate holds for $|v-V|$ in its moving frame. The constant is that of a point vortex.
\end{corollary}

The last consequence concerns matrices. For a complex \(n\times n\) matrix \(T\) with eigenvalues \(z_1,\dots,z_n\), Schur's inequality states that
\[
\operatorname{dep}(T)^2:=\|T\|_{\rm HS}^2-\sum_k|z_k|^2\ge0,
\]
with equality for normal matrices. This number is the squared departure from normality.

\begin{theorem}[Rank-one perturbations of normal matrices]\label{thm:normal}
Let \(A\) be a normal \(n\times n\) matrix and \(b\in\mathbb C^n\). Then
\[
r\longmapsto\frac1{2\pi}\int_0^{2\pi}\operatorname{dep}\bigl(A+re^{i\theta}bb^*\bigr)^2\,d\theta
\]
is nondecreasing on \([0,\infty)\).
\end{theorem}

The average over \(\theta\) is needed: for \(A=\operatorname{diag}(1-2i,0,1+2i)\) and \(b=(1,1,1)^{\mathsf T}\), \(\operatorname{dep}(A+rbb^*)^2\) is about \(15.4\) at \(r=1.1\) and about \(11.7\) at \(r=6\). For \(d=2\) and finitely many point masses, Theorem~\ref{thm:normal} is equivalent to \eqref{eq:field}. The same dictionary and Schur's inequality give a sharp averaged form for all complex measures.

\begin{theorem}[Complex measures in the plane]\label{thm:complex}
Let \(\mu\) be a complex Borel measure on \(\mathbb C\) with total variation \(\|\mu\|\), and \(C_\mu(z)=\int(z-\zeta)^{-1}d\mu(\zeta)\). For every \(\lambda>0\),
\[
\int_\lambda^\infty\bigl|\{|C_\mu|>s\}\bigr|\,\frac{ds}s\ \le\ \frac{\pi\|\mu\|^2}{2\lambda^2},
\]
with equality for point masses.
\end{theorem}

\subsection{The displacement map and its excess measure}\label{sec:intro-excess}

The positive excess construction and its convex comparisons already appear in \cite[Theorem~1.1]{EarlierExcess}. The weak gradient estimate in \cite[(3.1)]{EarlierExcess} provides a starting point for comparison with the sharp bound above.

The second part of the paper studies the map \(x\mapsto x-tg_\mu(x)\). By Corollary~\ref{cor:monotone} the distribution of its displacement is extremal for point sources. The map can fold a region, reverse a radial direction, or collapse an open set. Its pushforward of Lebesgue measure nevertheless has a positive excess whose mass is determined by the source, and point sources are extremal for this excess in the sense of convex order.

For a probability measure \(\mu\) put
\[
T_t^\mu=\operatorname{Id}-tg_\mu .
\]
The values of the field on its exceptional null set do not affect a pushforward of \(dx\). We write \(\mathcal P_q\) for the probabilities with finite \(q\)-th absolute moment, \(\alpha\le_{\rm cx}\gamma\) for convex order on \(\mathcal P_1\), and \(\beta=d/(d-1)\).

\begin{theorem}[Positive excess and convex comparisons]\label{thm:main}
Let \(d\ge2\). For every probability measure \(\mu\) and every \(t>0\), there is a probability measure \(\nu_t[\mu]\) such that
\[
(T_t^\mu)_\#dx=dx+t\nu_t[\mu].
\]
Put \(\nu_0[\mu]=\mu\) and \(\kappa_t=\nu_t[\delta_0]\). The following assertions hold.
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item For every nonnegative lower semicontinuous convex function \(f\), with extended integrals,
\[
\mu(f)\le\nu_s[\mu](f)\le\nu_t[\mu](f)
\le(\mu*\kappa_t)(f),\qquad0\le s\le t.
\]
On \(\mathcal P_1\), this is ordinary convex order and all laws have the source barycentre. The convolution law is optimal: a law \(\lambda\in\mathcal P_1\) is a universal convolution upper bound precisely when \(\kappa_t\le_{\rm cx}\lambda\).
\item Let \((\lambda_i)\) be a probability vector, let \(t_i>0\), and set
\[
\mu_*=\sum_i\lambda_i\mu_i,\qquad
t_*=\left(\sum_i\frac{\lambda_i}{t_i}\right)^{-1}.
\]
Then
\[
\nu_{t_*}[\mu_*](f)\le
\sum_i\lambda_i\nu_{t_i}[\mu_i](f).
\]
The same conclusion holds for arbitrary probability mixtures with finite positive mean inverse time.
\item For a convex Lipschitz function \(f\), the compensated remainder
\[
\mathcal R_t(\mu,f)=\frac1t\int
[f(x-tg_\mu(x))-f(x)+t\nabla f(x)\cdot g_\mu(x)]\,dx
\]
is finite and satisfies the sharp bound
\[
0\le\mathcal R_t(\mu,f)\le
\frac{2d}{d+1}\left(\frac t{s_d}\right)^{1/d}\operatorname{Lip}(f).
\]
For \(f\ge0\), \(\nu_t[\mu](f)=\mu(f)+\mathcal R_t(\mu,f)\) as an extended equality. The same equality holds as a finite difference whenever \(f\) is integrable under \(\mu\).
\item The map \((t,\mu)\mapsto\nu_t[\mu]\) is jointly weakly continuous on \([0,\infty)\times\mathcal P(\mathbb R^d)\), and
\[
(x\mapsto t^{-1/d}x)_\#\nu_t[\mu]\Rightarrow\kappa_1
\qquad(t\to\infty).
\]
\end{enumerate}
\end{theorem}

The finite-difference assertion in (iii) uses the transport theorem below to cover signed tests whose integrability does not require a full first moment.

\begin{figure}[!htbp]
\centering
\makebox[\textwidth][c]{\input{fig_mechanism.tex}}
\caption{The point source and the unit-ball source in dimension three at \(t=4\pi\). For the point source, the radial map is \(h(r)=r-r^{-2}\). A target ball pulls back to the annulus between the roots of \(h(r)=\pm R\), which gives the excess distribution explicitly. The radial remainder for \(f(x)=|x|\) integrates to \(3/2\), the sharp convex Lipschitz constant at this scale. Panel (c) compares the point-source tail with the uniform-ball tail: their moment thresholds are \(3/2\) and \(3\), respectively. The latter is the universal upper threshold proved in Theorem~\ref{thm:moments}.}
\label{fig:mechanism}
\end{figure}

For arbitrary probability measures, define the extended first transport cost by
\[
W_1(\alpha,\gamma)=\inf_{\pi\in\Pi(\alpha,\gamma)}
\int|x-y|\,\pi(dx,dy).
\]
It may be finite when both first moments are infinite.

\begin{theorem}[Uniform finite transport]\label{thm:transport}
For every \(d\ge2\), there is an explicit finite constant \(C_d\) such that
\[
W_1(\nu_t[\mu],\mu)\le C_dt^{1/d}
\]
for every probability source and every \(t\ge0\). Constants \(C_d^{\rm ball}\) and, for \(d\ge3\), \(C_d^{\rm test}\) are given in \eqref{eq:n:12.17} and \eqref{eq:n:13.2}. The time exponent is sharp, since
\[
W_1(\kappa_t,\delta_0)=
\frac{2d}{d+1}\left(\frac t{s_d}\right)^{1/d}.
\]
If \(g_\mu-g_\eta\in L^1\), then also
\[
W_1(\nu_t[\mu],\nu_t[\eta])\le\|g_\mu-g_\eta\|_1.
\]
\end{theorem}

\begin{theorem}[Moment criteria and positive-time invariance]\label{thm:moments}
Let \(B:\mathbb R^d\to\mathcal H\) be linear, where \(\mathcal H\) is a real Hilbert space. For each \(p>1\), \(a\in\mathbb R^d\), and \(t>0\),
\[
\nu_t[\mu](\|B(\,\cdot-a)\|^p)<\infty
\]
if and only if the corresponding source moment is finite and
\[
\int
\bigl(\|B(x-a)\|+\|Bg_\mu(x)\|\bigr)^{p-2}
\|Bg_\mu(x)\|^2\,dx<\infty.
\]
The integrand is zero where both norms vanish. For \(p\ge2\), this condition is equivalent to finiteness of
\[
\int\left[
\|B(x-a)\|^{p-2}\|Bg_\mu(x)\|^2+\|Bg_\mu(x)\|^p
\right]dx.
\]
For every fixed source and linear map, the set of finite output moment orders \(q>0\) is identical at every positive time. Every nonzero \(B\) has infinite output moment of every order \(q\ge d\). If \(\mu\) has an atom, every order \(q\ge d/(d-1)\) is infinite in each nonzero linear image. Bounded compact source densities have finite output moments of every order \(0<q<d\), while point sources have finite output moments precisely for \(0<q<d/(d-1)\).
\end{theorem}

Every moment order strictly below \(d/(d-1)\) is preserved for arbitrary sources having that moment. At the upper end, every positive-time output has infinite \(d\)-th moment, and bounded compact source densities attain every lower order.

For the next result, \(\Delta f\) is the positive distributional Laplacian measure of a convex function, and \(\overline F_t(r)=\kappa_t\{|z|>r\}\).

\begin{theorem}[Sharp bounds from averaged Laplacians]\label{thm:curvature}
Let \(f\) be convex and \(L\)-Lipschitz. Suppose
\[
A_{\mu,f}(r):=\frac1{s_dr^{d-1}}
\int\Delta f(B(y,r))\,\mu(dy)\le Hr
\]
for almost every \(r>0\). Then
\[
\mathcal R_t(\mu,f)\le
B_d(t;L,H):=\int_0^\infty\overline F_t(r)\min(Hr,L)\,dr.
\]
This bound is sharp for each \(d,t,L,H\); a point source and
\(f(x)=\int_0^{|x|}\min(Hs,L)\,ds\) attain it. The global condition
\(\Delta f\le dH\,dx\) is sufficient for the averaged hypothesis. The bound applies to every probability source.
\end{theorem}

The geometric input in the construction is a minimum-point Jacobian comparison. Determinant control by the trace also appears in ABP arguments \cite{CabreRosOtonSerra}, and the planar minimum-image argument appears in gravitational lensing \cite{Wucknitz}. The finite excess identity and its compensated convex remainder are proved below directly, with the singular part of the pushforward retained throughout.

\section{Potentials of prescribed mass}\label{sec:potentials}

Put
\[
\mathsf N(r)=\begin{cases}\log r,&d=2,\\[1mm]-\dfrac{r^{2-d}}{d-2},&d\ge3,\end{cases}
\qquad \mathsf N'(r)=r^{1-d},\qquad
\nabla\bigl[\mathsf N(|x|)\bigr]=\frac{x}{|x|^d}=s_dK_d(x).
\]
Thus \(\Delta\,\mathsf N(|\cdot|)=s_d\delta_0\). For \(m>0\) let \(\mathcal S_m\) be the set of subharmonic functions \(u:\mathbb R^d\to[-\infty,\infty)\) for which there is a constant \(c\) with
\begin{equation}\label{eq:Sm}
u(x)=m\,\mathsf N(|x|)+c+O(|x|^{1-d})\qquad(|x|\to\infty).
\end{equation}
If \(\mu\ge0\) has compact support and mass \(m\), then \(\mathsf N(|\cdot|)*\mu\in\mathcal S_m\), because \(\mathsf N(|x-y|)-\mathsf N(|x|)=O(|x|^{1-d})\) uniformly for \(y\) in a compact set. Gradients are distributional gradients; for subharmonic functions they are locally integrable. We use the following standard fact \cite[Theorem~3.2.13]{Hormander}: if subharmonic functions \(v_j\) converge in \(L^1_{\rm loc}\) to a subharmonic function \(v\), then \(\nabla v_j\to\nabla v\) in \(L^1_{\rm loc}\).

\begin{lemma}[Mass and field]\label{lem:mass}
Let \(u\in\mathcal S_m\) and \(\mu=s_d^{-1}\Delta u\). Then \(\mu(\mathbb R^d)=m\) and \(\nabla u=s_dg_\mu\) almost everywhere. If the error in \eqref{eq:Sm} is at most \(C|x|^{1-d}\) for \(|x|\ge\rho_0\), then \(\mu(\mathbb R^d\setminus B_r)\le C'/r\) for \(r\ge2\rho_0\), where \(C'\) depends only on \(d\) and \(C\).
\end{lemma}
\begin{proof}
Let \(\bar u(r)\) be the mean of \(u\) over \(|x|=r\). The divergence theorem gives \(\bar u'(r)=r^{1-d}\mu(B_r)\) for almost every \(r\). Hence
\[
\int_r^{2r}\rho^{1-d}\mu(B_\rho)\,d\rho=\bar u(2r)-\bar u(r)=m\int_r^{2r}\rho^{1-d}\,d\rho+O(r^{1-d}),
\qquad \int_r^{2r}\rho^{1-d}d\rho\simeq r^{2-d}.
\]
Since \(\rho\mapsto\mu(B_\rho)\) is nondecreasing, \(\mu(B_r)\le m+O(1/r)\) and \(\mu(B_{2r})\ge m-O(1/r)\). This proves the statements about the mass.

The field \(q=\nabla u-s_dg_\mu\) is locally integrable, curl-free and divergence-free, so its components are harmonic. As \(r\to\infty\), the functions \(r^{d-2}[u(rx)-c-m\log r\,\mathbf 1_{d=2}]\) are subharmonic and converge to \(m\,\mathsf N(|x|)\) uniformly on compact subsets of \(\mathbb R^d\setminus\{0\}\); therefore \(r^{d-1}(\nabla u)(r\,\cdot)\to ms_dK_d\) in \(L^1_{\rm loc}(\mathbb R^d\setminus\{0\})\). The measures \(\mu_r(E)=\mu(rE)\) converge weakly to \(m\delta_0\), so \(r^{d-1}g_\mu(r\,\cdot)=g_{\mu_r}\to mK_d\) in \(L^1_{\rm loc}\). Thus the averages of \(|q|\) over the annuli \(\{r<|x|<4r\}\) tend to zero, and the mean value property forces \(q=0\).
\end{proof}

\begin{lemma}[A bound without the sharp constant]\label{lem:crude}
If \(\mu\) is a positive measure of mass \(m\) and \(\lambda>0\), then \(|\{s_d|g_\mu|\ge\lambda\}|\le\omega_d(dm/\lambda)^{d/(d-1)}\).
\end{lemma}
\begin{proof}
Let \(E\subset\{s_d|g_\mu|\ge\lambda\}\) have finite volume \(\omega_d\rho^d\). For every \(y\), \(\int_E|x-y|^{1-d}dx\le\int_{B_\rho}|x|^{1-d}dx=s_d\rho\). Hence \(\lambda\omega_d\rho^d\le\int_Es_d|g_\mu|\,dx\le s_d\rho m\), that is \(\rho^{d-1}\le dm/\lambda\).
\end{proof}

For \(R>0\) put
\[
M_u(y,R)=\max_{|x-y|\le R}u(x).
\]

\begin{lemma}[Maxima over balls]\label{lem:maxima}
Let \(u\in\mathcal S_m\).
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item For fixed \(y\), \(M_u(y,R)\) is a nondecreasing convex function of \(\mathsf N(R)\). The function \(M_u\) is locally Lipschitz on \(\mathbb R^d\times(0,\infty)\).
\item \(M_u(y,R)=m\,\mathsf N(|y|+R)+c+O(|y|^{1-d})\) as \(|y|\to\infty\), uniformly in \(R>0\).
\item \(M_u(y,R)=m\,\mathsf N(R)+c+O(R^{1-d})\) as \(R\to\infty\), locally uniformly in \(y\).
\end{enumerate}
The constants in (b) depend only on \(d,m\) and the constants in \eqref{eq:Sm}.
\end{lemma}
\begin{proof}
The first assertion of (a) is Hadamard's three spheres theorem: on the annulus \(R_1<|x-y|<R_2\) compare \(u\) with the function \(\alpha\,\mathsf N(|x-y|)+\beta\) that equals \(M_u(y,R_i)\) for \(|x-y|=R_i\). A finite convex function is locally Lipschitz, and \(M_u(y,R-|h|)\le M_u(y+h,R)\le M_u(y,R+|h|)\) transfers this to the variable \(y\).

For (b) put \(r=|y|\) and let \(|x-y|\le R\). If \(|x|\ge r/2\), then \(u(x)\le m\,\mathsf N(r+R)+c+O(r^{1-d})\). If \(|x|<r/2\), the maximum principle gives \(u(x)\le m\,\mathsf N(r/2)+c+O(r^{1-d})\), which is smaller than \(m\,\mathsf N(r)+c\) for large \(r\). The point \(x=y+Ry/r\) gives the lower bound. The proof of (c) is the same with \(R\) in place of \(r\), since \(\mathsf N(|y|+R)=\mathsf N(R)+O(R^{1-d})\) locally uniformly in \(y\).
\end{proof}

\section{Maxima over moving balls}\label{sec:moving}

Let \(I=\mathsf N((0,\infty))\), so that \(I=\mathbb R\) for \(d=2\) and \(I=(-\infty,0)\) for \(d\ge3\), and use \(\omega=\mathsf N(R)\) as the radial variable:
\[
U(y,\omega)=M_u(y,R),\qquad \omega=\mathsf N(R)\in I .
\]
For a fixed radius, \(M_u(\cdot,R)\) is subharmonic because it is a maximum of translates of \(u\). The proof needs more: the radius must be allowed to change with the centre.

\begin{lemma}[Moving balls]\label{lem:moving}
Let \(u\not\equiv-\infty\) be subharmonic on \(\mathbb R^d\), and let \(\omega(y)=\omega_0+a\cdot y\) with \(\omega_0\in\mathbb R\), \(a\in\mathbb R^d\). Then \(y\mapsto U(y,\omega(y))\) is subharmonic on the open set \(\{\omega(y)\in I\}\).
\end{lemma}

\begin{figure}[!t]
\centering
\makebox[\textwidth][c]{\input{fig_moving_balls.tex}}
\caption{The comparison behind Lemma~\ref{lem:moving}. As the centre \(y_0+\eta\) runs over a small sphere (left), the radius \(R(y_0+\eta)\) changes to first order by \(\kappa\cdot\eta\). The conformal linear map \(A\) with \(A^{\mathsf T}e=e+\kappa\) carries the sphere of centres to a sphere of points \(x_0+A\eta\) around the maximum point \(x_0\) (right). To first order each of these points stays in the ball with the corresponding centre. To second order it does so after a displacement \(q(\eta)e\) whose average over the sphere is nonnegative, by \eqref{eq:conformal-defect}; the average of \(u\) over the image sphere is at least \(u(x_0)\) because \(A\) is conformal.}
\label{fig:moving}
\end{figure}

\begin{proof}
Suppose first that \(u\) is smooth. Fix \(y_0\), write \(R(y)=\mathsf N^{-1}(\omega(y))\), \(R_0=R(y_0)\), and let \(x_0=y_0+R_0e\), \(|e|=1\), be a maximum point of \(u\) on \(\overline B(y_0,R_0)\). Such a point exists on the boundary, and \(\nabla u(x_0)=|\nabla u(x_0)|\,e\). Since \(\mathsf N'(R)=R^{1-d}\),
\[
\kappa:=\nabla R(y_0)=R_0^{d-1}a,\qquad D^2R(y_0)=\frac{d-1}{R_0}\,\kappa\otimes\kappa,
\]
so that
\begin{equation}\label{eq:radius-expansion}
R(y_0+\eta)^2=R_0^2+2R_0\,\kappa\cdot\eta+d(\kappa\cdot\eta)^2+O(|\eta|^3).
\end{equation}

\emph{The comparison map.} Put \(k=|e+\kappa|\). If \(k>0\), let \(O\) be the rotation in the plane of \(e\) and \(e+\kappa\) that satisfies \(O^{\mathsf T}e=(e+\kappa)/k\) and is the identity on the orthogonal complement of this plane (any plane containing \(e\) if \(e\) and \(e+\kappa\) are parallel); if \(k=0\), let \(O=\operatorname{Id}\). Set \(A=kO\). Then \(A^{\mathsf T}e=e+\kappa\). With
\[
q(\eta)=\frac1{2R_0}\bigl[d(\kappa\cdot\eta)^2-|(A-\operatorname{Id})\eta|^2\bigr],\qquad
\varphi(\eta)=x_0+A\eta+\bigl(q(\eta)-\varepsilon|\eta|^2\bigr)e,\quad\varepsilon>0,
\]
the identity \(e\cdot(A-\operatorname{Id})\eta=\kappa\cdot\eta\) gives
\[
\begin{aligned}
|\varphi(\eta)-(y_0+\eta)|^2
&=\bigl|R_0e+(A-\operatorname{Id})\eta+(q-\varepsilon|\eta|^2)e\bigr|^2\\
&=R_0^2+2R_0\,\kappa\cdot\eta+|(A-\operatorname{Id})\eta|^2+2R_0q(\eta)-2R_0\varepsilon|\eta|^2+O(|\eta|^3)\\
&=R(y_0+\eta)^2-2R_0\varepsilon|\eta|^2+O(|\eta|^3).
\end{aligned}
\]
Hence \(\varphi(\eta)\in B(y_0+\eta,R(y_0+\eta))\) and \(U(y_0+\eta,\omega(y_0+\eta))\ge u(\varphi(\eta))\) for small \(\eta\ne0\).

\emph{The average of the defect.} Let \(\langle\cdot\rangle_r\) be the mean over \(|\eta|=r\), so that \(\langle\eta\otimes\eta\rangle_r=(r^2/d)\operatorname{Id}\). From \(\operatorname{tr}O=d-2+2(1+e\cdot\kappa)/k\) and \(|\kappa|^2=k^2-2(1+e\cdot\kappa)+1\),
\begin{equation}\label{eq:conformal-defect}
\begin{aligned}
\frac{2dR_0}{r^2}\langle q\rangle_r
&=d|\kappa|^2-\|A-\operatorname{Id}\|_{\rm HS}^2
=d|\kappa|^2-\bigl(dk^2-2k\operatorname{tr}O+d\bigr)\\
&=2(d-2)\bigl(|e+\kappa|-e\cdot(e+\kappa)\bigr)\ \ge\ 0 .
\end{aligned}
\end{equation}
For \(k=0\) both sides vanish.

\emph{Conclusion.} Taylor's formula at \(x_0\) and \(\operatorname{tr}(A^{\mathsf T}D^2u(x_0)A)=k^2\Delta u(x_0)\) give
\[
\langle u\circ\varphi\rangle_r
=u(x_0)+|\nabla u(x_0)|\bigl(\langle q\rangle_r-\varepsilon r^2\bigr)+\frac{k^2r^2}{2d}\Delta u(x_0)+O(r^3)
\ge u(x_0)-\varepsilon|\nabla u(x_0)|r^2+O(r^3).
\]
Consequently the continuous function \(f(y)=U(y,\omega(y))\) satisfies \(\liminf_{r\to0}r^{-2}\bigl(\langle f(y_0+\eta)\rangle_r-f(y_0)\bigr)\ge0\) at every \(y_0\), because \(\varepsilon>0\) is arbitrary. A continuous function with this property is subharmonic (Blaschke--Privalov): if \(h\) is harmonic near a closed ball, \(f\le h\) on its boundary and \(f>h\) somewhere inside, then for small \(\epsilon>0\) the function \(f-h+\epsilon|y|^2\) has an interior maximum, where the lower limit would be at most \(-\epsilon\).

For general \(u\), let \(u_j=u*\rho_{1/j}\) with radial mollifiers. These smooth subharmonic functions decrease to \(u\). By upper semicontinuity and compactness \(M_{u_j}(y,R)\downarrow M_u(y,R)\), and a decreasing limit of subharmonic functions is subharmonic or identically \(-\infty\); here it is finite.
\end{proof}

For \(a=0\) the lemma is the classical statement for a fixed radius, and as \(|a|\to\infty\) it turns into the three spheres theorem. The whole family of affine functions is what allows a minimum to be taken over \(\omega\). The next lemma is the counterpart for subharmonic functions of Kiselman's minimum principle for plurisubharmonic functions \cite{Kiselman}.

\begin{lemma}[Partial minimisation]\label{lem:minimum}
Let \(D\subset\mathbb R^d\) be a ball, \(J\) an open interval, and \(W:D\times J\to\mathbb R\) a continuous function, convex in its second variable, such that \(y\mapsto W(y,\omega_0+a\cdot y)\) is subharmonic wherever it is defined, for all \(\omega_0,a\). Suppose that there are \(\alpha<\beta\) in \(J\) and \(\theta>0\) with
\begin{equation}\label{eq:interior-minimum}
\min_{\alpha\le\omega\le\beta}W(y,\omega)\le\min\{W(y,\alpha),W(y,\beta)\}-\theta\qquad(y\in D).
\end{equation}
Then \(V(y)=\inf_{\omega\in J}W(y,\omega)\) is subharmonic on \(D\).
\end{lemma}
\begin{proof}
By convexity in \(\omega\) and \eqref{eq:interior-minimum}, \(V(y)=\min_{[\alpha,\beta]}W(y,\cdot)\). Let \(W_\varepsilon=W*\rho_\varepsilon+\varepsilon\omega^2\), where \(\rho_\varepsilon\) is a mollifier on \(\mathbb R^d\times\mathbb R\). Translations preserve the class of affine functions \(\omega_0+a\cdot y\), and \((\omega_0+a\cdot y)^2\) is convex in \(y\); hence \(W_\varepsilon\) is smooth, satisfies the same hypothesis on slightly smaller domains, and is strictly convex in \(\omega\). Since \(W_\varepsilon\to W\) uniformly on compact sets, for small \(\varepsilon\) and \(y\) in a smaller ball the minimum of \(W_\varepsilon(y,\cdot)\) over \([\alpha,\beta]\) is attained at one interior point \(\omega_\varepsilon(y)\), which depends smoothly on \(y\). Put \(V_\varepsilon(y)=W_\varepsilon(y,\omega_\varepsilon(y))\) and \(a=\nabla\omega_\varepsilon(y)=-\nabla_y\partial_\omega W_\varepsilon/\partial_\omega^2W_\varepsilon\). Because \(\partial_\omega W_\varepsilon=0\) along the graph of \(\omega_\varepsilon\),
\begin{equation}\label{eq:tangent-laplacian}
\begin{aligned}
\Delta V_\varepsilon(y)&=\Delta_yW_\varepsilon+a\cdot\nabla_y\partial_\omega W_\varepsilon\\
&=\Delta_yW_\varepsilon+2a\cdot\nabla_y\partial_\omega W_\varepsilon+|a|^2\partial_\omega^2W_\varepsilon
=\Delta_z\Big|_{z=y}W_\varepsilon\bigl(z,\omega_\varepsilon(y)+a\cdot(z-y)\bigr)\ \ge\ 0 .
\end{aligned}
\end{equation}
The functions \(V_\varepsilon\) converge to \(V\) locally uniformly, so \(V\) is subharmonic.
\end{proof}

Identity \eqref{eq:tangent-laplacian} says that the Laplacian of the minimum equals the Laplacian of \(W\) along the tangent plane to the graph of the minimiser. This is why affine radii suffice in Lemma~\ref{lem:moving}.

\section{An operator that removes mass}\label{sec:operator}

Let \(u\in\mathcal S_m\) and \(0<\delta<m^{1/(d-1)}\). Define
\begin{equation}\label{eq:Psi}
u^\delta(y)=M_u(y,\delta),\qquad
\Psi_\delta u(y)=\inf_{R\ge\delta}\bigl\{M_u(y,R)-\delta^{d-1}\mathsf N(R)\bigr\}.
\end{equation}
For \(u=m\,\mathsf N(|\cdot|)\) and \(|y|\ge m^{1/(d-1)}-\delta\) the infimum is attained at \(R=\delta|y|/(m^{1/(d-1)}-\delta)\), and \(\Psi_\delta u=m'\,\mathsf N(|y|)+\text{const}\) with \(m'=(m^{1/(d-1)}-\delta)^{d-1}\): the ball \(\{|\nabla u|\ge1\}\) of radius \(m^{1/(d-1)}\) has lost the length \(\delta\) from its radius. The next proposition shows that this law of mass holds for every potential, while the region of strong field of \(u^\delta\) is kept.

\begin{proposition}\label{prop:operator}
Let \(u\in\mathcal S_m\), \(0<\delta<m^{1/(d-1)}\) and \(m'=(m^{1/(d-1)}-\delta)^{d-1}\).
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \(u^\delta\in\mathcal S_m\) and \(\Psi_\delta u\in\mathcal S_{m'}\); both functions are locally Lipschitz.
\item \(\nabla\Psi_\delta u=\nabla u^\delta\) almost everywhere on \(\{|\nabla u^\delta|\ge1\}\). In particular
\[
\bigl|\{|\nabla\Psi_\delta u|\ge1\}\bigr|\ \ge\ \bigl|\{|\nabla u^\delta|\ge1\}\bigr| .
\]
\end{enumerate}
\end{proposition}
\begin{proof}
(i) By Lemma~\ref{lem:moving} with \(a=0\), \(u^\delta\) is subharmonic, and Lemma~\ref{lem:maxima}(b) gives \(u^\delta\in\mathcal S_m\).

For \(\Psi_\delta u\), the function \(R\mapsto m\,\mathsf N(r+R)-\delta^{d-1}\mathsf N(R)\) decreases up to \(R_*=\delta r/(m^{1/(d-1)}-\delta)\) and increases afterwards, and its minimum is \(m'\,\mathsf N(r)+c'\) with a constant \(c'=c'(m,\delta,d)\). Since \(R_*\ge\delta\) for large \(r\), Lemma~\ref{lem:maxima}(b) yields \(\Psi_\delta u(y)=m'\,\mathsf N(|y|)+c+c'+O(|y|^{1-d})\).

It remains to prove subharmonicity on an arbitrary ball \(D\). By Lemma~\ref{lem:maxima}(a) the slopes of the convex functions \(U(y,\cdot)\) at \(\mathsf N(\delta)\) are bounded by some \(L\), uniformly for \(y\in D\). Choose \(\ell>L\) and put
\[
W(y,\omega)=U(y,\omega)-\delta^{d-1}\omega+\ell\,(\mathsf N(\delta)-\omega)_+,\qquad\omega\in I .
\]
For \(\omega<\mathsf N(\delta)\) convexity gives \(W(y,\omega)-W(y,\mathsf N(\delta))\ge(\ell-L+\delta^{d-1})(\mathsf N(\delta)-\omega)>0\); hence \(\Psi_\delta u(y)=\inf_{\omega\in I}W(y,\omega)\) on \(D\), without a constraint. The added terms are convex functions of \(\omega\), so \(W\) is convex in \(\omega\) and, by Lemma~\ref{lem:moving}, subharmonic along every affine function \(\omega_0+a\cdot y\). By Lemma~\ref{lem:maxima}(c),
\[
W(y,\mathsf N(R))=(m-\delta^{d-1})\,\mathsf N(R)+c+O(R^{1-d})\qquad(R\to\infty)
\]
uniformly on \(D\). For \(d=2\) this tends to \(+\infty\). For \(d\ge3\) it tends to \(c\), and at some radius \(R_1>\delta\) it is smaller than \(c\) by a fixed amount. Hence \eqref{eq:interior-minimum} holds if \(\alpha<\mathsf N(\delta)\) and \(\beta=\mathsf N(R_2)\) with a sufficiently large \(R_2\), and \(\Psi_\delta u\) is subharmonic by Lemma~\ref{lem:minimum}. The minimising radii stay in a compact subset of \([\delta,\infty)\) for \(y\in D\), so \(\Psi_\delta u\) is locally Lipschitz by Lemma~\ref{lem:maxima}(a).

(ii) By definition \(\Psi_\delta u\le u^\delta-\delta^{d-1}\mathsf N(\delta)\) everywhere. Let \(y\) be a point at which both functions are differentiable and \(|\nabla u^\delta(y)|\ge1\), and let \(e=\nabla u^\delta(y)/|\nabla u^\delta(y)|\). The inclusion \(B(y+he,\delta)\subset B(y,\delta+h)\) gives
\[
M_u(y,\delta+h)\ge u^\delta(y+he)=u^\delta(y)+h|\nabla u^\delta(y)|+o(h)\ge M_u(y,\delta)+h+o(h),
\]
so the right derivative of \(U(y,\cdot)\) at \(\mathsf N(\delta)\) is at least \(\delta^{d-1}\). By convexity \(U(y,\omega)-\delta^{d-1}\omega\) is minimal over \(\omega\ge\mathsf N(\delta)\) at \(\omega=\mathsf N(\delta)\), that is, \(\Psi_\delta u(y)=u^\delta(y)-\delta^{d-1}\mathsf N(\delta)\). Therefore \(\Psi_\delta u-u^\delta\) has a maximum at \(y\), and the gradients agree there. Rademacher's theorem completes the proof.
\end{proof}

\section{The volume lost under the eikonal flow}\label{sec:eikonal}

For \(u\in\mathcal S_m\) and every \(t>0\) the function \(u^t=M_u(\cdot,t)\) belongs to \(\mathcal S_m\), by Lemma~\ref{lem:moving} with \(a=0\) and Lemma~\ref{lem:maxima}(b). The family \(u^t\) solves \(\partial_tu^t=|\nabla u^t|\). At a point where \(|\nabla u^t|=1\) the level moves with speed one against the field. In a smooth region the rate at which \(\{|\nabla u^t|\ge1\}\) loses volume is therefore the flux of the field through its boundary, which is at most \(s_dm\). The point of the next proposition is that the gradient jumps created by the maximum do not increase this rate.

\begin{proposition}\label{prop:eikonal}
Let \(u\in\mathcal S_m\) and \(h>0\). Then
\begin{equation}\label{eq:eikonal}
\bigl|\{|\nabla u|\ge1\}\bigr|\ \le\ \bigl|\{|\nabla u^h|\ge1\}\bigr|+s_d\,m\,h .
\end{equation}
\end{proposition}
\begin{proof}
\emph{Step 1: smooth potentials.} Let \(u\in\mathcal S_m\) be smooth with \(\nabla u(x)\to0\) as \(|x|\to\infty\). Fix \(\vartheta>0\) and a smooth function \(b\ge0\) supported in \((1,1+\vartheta)\) with \(\int b=1\). Put
\[
\Phi(r)=\int_0^rb,\qquad B(r)=\int_r^\infty\frac{b(\rho)}\rho\,d\rho,\qquad F(p)=B(|p|)\,p\quad(p\in\mathbb R^d).
\]
Then \(\Phi=0\) on \([0,1]\), \(\Phi=1\) on \([1+\vartheta,\infty)\), \(F(p)=B(0)p\) for \(|p|\le1\), and \(B(0)\le1\).

Let \(w(y,t)=u^t(y)=\max_{|e|\le1}u(y+te)\) for \(y\in\mathbb R^d\), \(t>0\). The functions \((y,t)\mapsto u(y+te)\), \(|e|\le1\), have second derivatives bounded below, uniformly on bounded sets. Hence \(w\) is locally semiconvex, \(g=\nabla_yw\) has locally bounded variation in \((y,t)\), and the singular part of the matrix measure \(D^2w\) is nonnegative. From \(u^{t+h}=(u^t)^h\) and the inclusions of balls used above, \(\partial_tw=|g|\) almost everywhere. We claim that
\begin{equation}\label{eq:entropy}
\nu:=\operatorname{div}_yF(g)+\partial_t\Phi(|g|)\ \ge\ 0\qquad\text{as a measure on }\mathbb R^d\times(0,\infty).
\end{equation}

\emph{Diffuse part.} Write \(\widetilde D\) for the sum of the absolutely continuous and the Cantor part of a derivative and \(e=g/|g|\). The chain rule in \(BV\) \cite[Theorem~3.96]{AFP} gives \(|g|\,\widetilde D_j|g|=\sum_ig_i\widetilde D_jg_i\), and \(\widetilde D_tg_j=\widetilde D_j|g|\) because \(D^2w\) is symmetric. Since \(\partial_iF_j(p)=B(|p|)\delta_{ij}-b(|p|)p_ip_j/|p|^2\),
\[
\widetilde\nu
=B(|g|)\sum_j\widetilde D_jg_j-b(|g|)\sum_{i,j}e_ie_j\widetilde D_jg_i+b(|g|)\sum_je_j\widetilde D_tg_j
=B(|g|)\,\widetilde{\Delta_yw}\ \ge\ 0,
\]
because every \(u^t\) is subharmonic, so that \(\Delta_yw\) is a nonnegative measure.

\emph{Jump part.} On the jump set of \((g,|g|)=Dw\) the difference of the two traces is a positive multiple of the unit normal \((n_y,n_t)\), since the jump part of \(D^2w\) is symmetric and nonnegative. Here \(n_y\ne0\), since otherwise \(g\), and with it \(|g|\), would not jump. Put \(n=n_y/|n_y|\). The traces of \(g\) are \(p_\pm=\tau+y_\pm n\) with \(\tau\perp n\) and \(y_-<y_+\), and with \(r_\pm=|p_\pm|=\sqrt{|\tau|^2+y_\pm^2}\) the density of the jump part of \(\nu\) is \(|n_y|\) times
\[
\mathcal J=\bigl(B(r_+)y_+-B(r_-)y_-\bigr)+\frac{r_+-r_-}{y_+-y_-}\bigl(\Phi(r_+)-\Phi(r_-)\bigr).
\]
This is linear in \(b\). If \(b\) is replaced by a unit mass at \(\rho>0\), so that \(B(r)=\rho^{-1}\mathbf 1_{r<\rho}\) and \(\Phi(r)=\mathbf 1_{r\ge\rho}\), then
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}ll@{}}
\(r_-,r_+<\rho\):&\(\mathcal J=(y_+-y_-)/\rho>0\),\\
\(r_-,r_+\ge\rho\):&\(\mathcal J=0\),\\
\(r_-<\rho\le r_+\):&\(\mathcal J=\dfrac{r_+-r_-}{y_+-y_-}-\dfrac{y_-}\rho\ \ge\ \dfrac{y_-}{r_-}-\dfrac{y_-}{\rho}\ge0\) if \(y_->0\), and \(\mathcal J>0\) if \(y_-\le0\),\\
\(r_+<\rho\le r_-\):&\(\mathcal J=\dfrac{y_+}\rho-\dfrac{r_+-r_-}{y_+-y_-}\ \ge\ \dfrac{|y_+|}{r_+}-\dfrac{|y_+|}\rho\ge0\) if \(y_+<0\), and \(\mathcal J>0\) if \(y_+\ge0\).
\end{tabular}
\end{center}
The last two lines use the convexity of \(y\mapsto\sqrt{|\tau|^2+y^2}\): the slope of a chord lies between the slopes \(y_-/r_-\) and \(y_+/r_+\) at its ends. Integration over \(b\) gives \(\mathcal J\ge0\) and proves \eqref{eq:entropy}.

\emph{Integration.} Let \(\zeta_L\) be a cut-off function, \(\zeta_L=1\) on \(B_L\), \(0\le\zeta_L\le1\). Test \eqref{eq:entropy} with \(\zeta_L(y)\) on a time interval \((t_1,t_2)\subset(0,h]\). Since \(t\mapsto\nabla u^t\in L^1_{\rm loc}\) is continuous,
\[
\int\zeta_L\Phi(|\nabla u^{t_2}|)\,dy-\int\zeta_L\Phi(|\nabla u^{t_1}|)\,dy
\ \ge\ \int_{t_1}^{t_2}\!\!\int\nabla\zeta_L\cdot F(\nabla u^t)\,dy\,dt .
\]
For large \(L\) one has \(|\nabla u^t|\le1\) on the support of \(\nabla\zeta_L\) for all \(t\le h\), because \(\nabla u^t(y)\) is a value of \(\nabla u\) at distance at most \(t\) from \(y\). There \(F(\nabla u^t)=B(0)\nabla u^t\), and the inner integral equals \(-B(0)\int\zeta_L\,d(\Delta u^t)\ge-s_dm\). As \(t_1\to0\), \(\nabla u^{t_1}\to\nabla u\) uniformly on compact sets. Letting \(t_1\to0\), \(t_2=h\), \(L\to\infty\) and then \(\vartheta\to0\) gives
\begin{equation}\label{eq:eikonal-smooth}
\bigl|\{|\nabla u|>1\}\bigr|\le\bigl|\{|\nabla u^h|\ge1\}\bigr|+s_dmh .
\end{equation}

\emph{Step 2: general potentials.} Applying \eqref{eq:eikonal-smooth} to \(u/\lambda\in\mathcal S_{m/\lambda}\) gives \(|\{|\nabla u|>\lambda\}|\le|\{|\nabla u^h|\ge\lambda\}|+s_dmh/\lambda\) for smooth \(u\) and \(\lambda>0\). Let now \(u\in\mathcal S_m\) be arbitrary and \(u_j=u*\rho_{1/j}\) with radial mollifiers. As \(\mathsf N(|\cdot|)\) is harmonic away from the origin, \(u_j\) satisfies \eqref{eq:Sm} with constants independent of \(j\), and \(\nabla u_j\to0\) at infinity. Moreover \(u_j\downarrow u\) and \((u_j)^h\downarrow u^h\). After passing to a subsequence, \(\nabla u_j\to\nabla u\) and \(\nabla(u_j)^h\to\nabla u^h\) almost everywhere. By Lemma~\ref{lem:maxima}(b) and Lemma~\ref{lem:mass} the Riesz measures of \((u_j)^h\) have uniformly small mass outside large balls, and Lemma~\ref{lem:crude}, applied to their restrictions to the complement of \(B_{L/2}\), shows that \(|\{|y|>L,\,|\nabla(u_j)^h|\ge\lambda\}|\to0\) as \(L\to\infty\), uniformly in \(j\). Fatou's lemma on the left and its reverse form on the right give
\[
\bigl|\{|\nabla u|>\lambda\}\bigr|\le\bigl|\{|\nabla u^h|\ge\lambda\}\bigr|+s_dmh/\lambda ,\qquad\lambda>0.
\]
For \(\lambda<1\) the left side is at least \(|\{|\nabla u|\ge1\}|\). Let \(\lambda\uparrow1\); the sets on the right decrease to \(\{|\nabla u^h|\ge1\}\) and have finite volume. This is \eqref{eq:eikonal}.
\end{proof}

\section{Proof of the sharp field inequality}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{thm:field}: the inequality]
Suppose first that \(\mu\) has compact support, and put
\[
u_0=\frac1{s_d\lambda}\,\mathsf N(|\cdot|)*\mu,\qquad m_0=\frac{M}{s_d\lambda},\qquad\rho=m_0^{1/(d-1)} .
\]
Then \(u_0\in\mathcal S_{m_0}\) and \(\nabla u_0=g_\mu/\lambda\). We have to prove \(\mathcal A(u_0)\le\omega_d\rho^d\), where \(\mathcal A(u)=|\{|\nabla u|\ge1\}|\).

Let \(n\ge2\), \(\delta=\rho/n\) and \(u_{k+1}=\Psi_\delta u_k\) for \(0\le k\le n-2\). By Proposition~\ref{prop:operator}, \(u_k\in\mathcal S_{m_k}\) with \(m_k=(\rho-k\delta)^{d-1}\), and Propositions~\ref{prop:eikonal} and~\ref{prop:operator} give
\[
\mathcal A(u_k)\ \le\ \mathcal A(u_k^\delta)+s_dm_k\delta\ \le\ \mathcal A(u_{k+1})+s_dm_k\delta .
\]
Lemma~\ref{lem:crude} gives \(\mathcal A(u_{n-1})\le\omega_d(d\,m_{n-1})^{d/(d-1)}=d^{d/(d-1)}\omega_d\delta^d\). Summation yields
\[
\mathcal A(u_0)\le\sum_{k=0}^{n-2}s_d(\rho-k\delta)^{d-1}\delta+d^{d/(d-1)}\omega_d\delta^d
\ \xrightarrow[n\to\infty]{}\ s_d\int_0^\rho(\rho-t)^{d-1}dt=\omega_d\rho^d .
\]
For general \(\mu\) let \(\mu_j\) be its restriction to \(B_j\). Then \(g_{\mu_j}\to g_\mu\) wherever the integral defining \(g_\mu\) converges absolutely, hence almost everywhere, and Fatou's lemma gives \(|\{|g_\mu|>\lambda\}|\le\liminf_j|\{|g_{\mu_j}|>\lambda\}|\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:field}: the two limits and equality]
Write \(V_\mu(\lambda)=|\{|g_\mu|>\lambda\}|\) and \(\beta=d/(d-1)\). We use that weak convergence \(\mu_j\to\mu\) of positive measures with bounded, uniformly tight masses implies \(g_{\mu_j}\to g_\mu\) in \(L^1_{\rm loc}\), and that, by the inequality just proved, the parts of the sets \(\{|g_{\mu_j}|>1\}\) outside large balls have uniformly small volume.

\emph{Small levels.} The dilates \(\mu^r(E)=\mu(E/r)\) satisfy \(g_{\mu^r}(x)=r^{1-d}g_\mu(x/r)\). With \(r=\lambda^{1/(d-1)}\) this gives \(\lambda^\beta V_\mu(\lambda)=V_{\mu^r}(1)\). As \(\lambda\to0\), \(\mu^r\to M\delta_0\) weakly, and \(V_{\mu^r}(1)\to V_{M\delta_0}(1)=\omega_d(M/s_d)^\beta\).

\emph{Large levels.} Let \(x_1,x_2,\dots\) be the atoms and \(m_1\ge m_2\ge\cdots\) their masses. Rescaling around \(x_i\) as in the first part shows that \(V_\mu(\lambda)\) restricted to a small ball around \(x_i\) is at least \((1-o(1))\omega_d(m_i/(s_d\lambda))^\beta\). Hence \(\liminf\lambda^\beta V_\mu(\lambda)\ge\omega_ds_d^{-\beta}\sum_im_i^\beta\).

For the upper bound fix \(\eta>0\), let \(x_1,\dots,x_k\) be the atoms of mass at least \(\eta\), and take a partition into cubes of side \(\ell\). For a cube \(Q\) let \(Q^*\) be the union of \(Q\) with its neighbours. On \(Q\) the part of \(\mu\) outside \(Q^*\) contributes at most \(C_\ell=M/(s_d\ell^{d-1})\) to the field, so
\[
Q\cap\{|g_\mu|>\lambda\}\subset\{|g_{\mu|_{Q^*}}|>\lambda-C_\ell\}.
\]
For small \(\ell\) every \(Q^*\) that contains none of \(x_1,\dots,x_k\) has \(\mu(Q^*)\le2\eta\), and the cubes with \(x_i\in Q^*\) lie in a ball \(D_i\) with \(\mu(D_i)\le m_i+\eta/k\). Theorem~\ref{thm:field}, applied to \(\mu|_{Q^*}\) and to \(\mu|_{D_i^*}\) for a slightly larger ball \(D_i^*\) with the same property, gives
\[
\limsup_{\lambda\to\infty}\lambda^\beta V_\mu(\lambda)\le\omega_ds_d^{-\beta}\Bigl[\sum_{i\le k}\Bigl(m_i+\frac\eta k\Bigr)^\beta+\sum_Q\mu(Q^*)(2\eta)^{\beta-1}\Bigr],
\qquad\sum_Q\mu(Q^*)\le3^dM.
\]
The right side tends to \(\omega_ds_d^{-\beta}\sum_im_i^\beta\) as \(\eta\to0\).

\emph{Equality.} If \(V_\mu(\lambda_j)=\omega_d(M/(s_d\lambda_j))^\beta\) for a sequence \(\lambda_j\to\infty\), then \(\sum_im_i^\beta=M^\beta\). Since \(\sum_im_i\le M\) and \(\beta>1\), there is one atom and it has mass \(M\).
\end{proof}
\section{Proofs of the consequences}\label{sec:consequences}

\subsection{Functionals, polynomials, capacity and flows}

\begin{proof}[Proof of Corollary~\ref{cor:monotone}]
For a measurable function \(f\) let \(f^*(s)=\inf\{\lambda:|\{|f|>\lambda\}|\le s\}\). Theorem~\ref{thm:field} says that \(g_\mu^*\le M K_d^*\) on \((0,\infty)\). Since \(\Phi\) is nondecreasing,
\[
\int_E\Phi(|g_\mu|)\,dx\le\int_0^{|E|}\Phi(g_\mu^*(s))\,ds\le\int_0^{|E|}\Phi(MK_d^*(s))\,ds=\int_{E^*}\Phi(M|K_d|)\,dx ,
\]
and the same with \(|E|=\infty\). The logarithmic case follows from \(\Phi=\max(\log,-N)+N\) and \(N\to\infty\).
\end{proof}

\begin{proof}[Proof of Corollaries~\ref{cor:polynomial}, \ref{cor:capacity} and~\ref{cor:euler}]
If \(P\) has the zeros \(z_1,\dots,z_n\) and \(\mu=\sum_j\delta_{z_j}\), then \(P'(z)/P(z)=\sum_j(z-z_j)^{-1}=2\pi\,\overline{g_\mu(z)}\) in complex notation. Theorem~\ref{thm:field} with \(M=n\) and level \(\lambda/(2\pi)\) gives the volume \(\pi(n/\lambda)^2\).

If \(|g_\mu|\ge1\) almost everywhere on \(E\), then \(|E|\le|\{|g_\mu|>\lambda\}|\) for every \(\lambda<1\), and \(\lambda\to1\) gives the inequality for the capacity. For \(E=B_r\) it yields \(\operatorname{cap}_\nabla(B_r)\ge s_dr^{d-1}\), and the point mass \(s_dr^{d-1}\delta_0\) has a field of size at least one on \(B_r\).

For the flows, the vorticity \(\varpi(t)\) stays nonnegative and its integral is conserved. The velocity is \(v=\nabla^\perp\Delta^{-1}\varpi\), so \(|v(t)|=|g_{\varpi(t)}|\), and Theorem~\ref{thm:field} applies at each time with \(M=\Gamma\).
\end{proof}

\begin{remark}[Signed measures]\label{rem:signed}
Let \(\mu\) be a finite signed measure with total variation \(\|\mu\|\) and positive and negative parts of mass \(m_\pm\). For \(0<\theta<1\), \(\{|g_\mu|>\lambda\}\subset\{|g_{\mu_+}|>\theta\lambda\}\cup\{|g_{\mu_-}|>(1-\theta)\lambda\}\). With \(\beta=d/(d-1)\), \(\sigma=\beta/(\beta+1)\) and \(\theta=m_+^\sigma/(m_+^\sigma+m_-^\sigma)\), Theorem~\ref{thm:field} gives
\[
\bigl|\{|g_\mu|>\lambda\}\bigr|\le\frac{\omega_d}{(s_d\lambda)^\beta}\bigl(m_+^\sigma+m_-^\sigma\bigr)^{\beta+1}\le2\,\omega_d\Bigl(\frac{\|\mu\|}{s_d\lambda}\Bigr)^\beta .
\]
\end{remark}

\subsection{Stability for integrated powers}
Equality at one level of the field need not determine the source.
An integral over a region of prescribed volume is more rigid.
The comparison now concerns both the region and the source.

\begin{theorem}\label{thm:stability}
Let $M>0$, $0<q<d/(d-1)$ and $|E|=|B_R|$, $0<R<\infty$.
For a positive measure of mass $M$ put
\[
 \delta=1-\frac{\int_E|g_\mu|^q\,dx}
                    {\int_{B_R}M^q|K_d|^q\,dx},
 \qquad \gamma=\frac1{\max\{1,d-(d-1)q\}} .
\]
There is a point $a$ such that
\[
 \frac1M\int\min\{1,|y-a|/R\}\,d\mu(y)
 +\left(\frac{|E\mathbin{\triangle} B_R(a)|}{|E|}\right)^2
 \le C_{d,q}\delta^\gamma .
\]
The power $\gamma$ for the source cannot be increased. In
particular equality requires a point mass and the ball about it,
up to a null set.
\end{theorem}
\begin{proof}\phantomsection\label{pf:stability}
By scaling take $R=M=1$. Write $K=K_d$ and let
$D=1-\int_E|g_\mu|$, since $\int_{B_1}|K|=1$.
We first prove $D\le C_{d,q}\delta^\gamma$. In decreasing
rearrangements on $(0,|B_1|)$ write $v=(|g_\mu|\mathbf1_E)^*$
and $w=|K|^*$. We have $v\le w$ and
$w(s)=c_ds^{-(d-1)/d}$. If $q\ge1$, then
$w^q-v^q\ge w^{q-1}(w-v)$ and $w$ is bounded below.
If $q<1$, split at $|B_\rho|$, $0<\rho\le1$. On the first
interval $\int w=\rho$. On the second,
$w-v\le q^{-1} w^{1-q}(w^q-v^q)$. Hence
\[
 D\le \rho+C_{d,q}\rho^{-(d-1)(1-q)}\delta .
\]
Take $\rho=\delta^\gamma$, or let $\rho$ decrease to zero if
$\delta=0$.

For $K_y(x)=K(x-y)$ set $b_y=1-\int_E|K_y|$. This equals
the sum over $B_1(y)\setminus E$ and $E\setminus B_1(y)$ of
the integrals of $\big||K_y|-1/s_d\big|$. In particular
\[
 b_y\ge c_d |E\mathbin{\triangle} B_1(y)|^2 .
\]
Indeed if the missing volume is $v_0$, at least $v_0/2$ of it
lies at distance at least $v_0/(2s_d)$ from the sphere, by
the volume of the inner shell. Use the radial derivative there.

Let $Y,Z$ be independent with law $\mu$ and put
$L_{y,z}=|K_y|+|K_z|-|K_y+K_z|$. By the triangle inequality,
\[
 D\ge {\mathbb E} b_Y+\tfrac12{\mathbb E}\int_E L_{Y,Z}.
\]
We claim $b_y+b_z+\int_E L_{y,z}\ge c_d\min\{1,|y-z|\}$.
For $0<l=|y-z|\le1/2$ take the ball of radius $l/8$ about the
midpoint. The two vectors there form an obtuse angle and have
lengths comparable to $l^{1-d}$. On its intersection with $E$
the loss $L_{y,z}$ is at least $c_d l^{1-d}$, and on the omitted
part the integrand of $b_y$ has the same lower bound. Integrate
over the ball. For $l>1/2$ the two unit balls have symmetric
difference bounded below by a dimensional constant, so the
estimate for $b_y,b_z$ suffices. Averaging the claim and then
choosing $Y=a$ with the sum of the two asserted errors at most
twice its mean proves the bound.

For $q<1$ put unit mass uniformly on the sphere of radius
$\rho<1$ and take $E=B_1$. Its field vanishes inside and equals
$K$ outside, so $\delta=\rho^{d-(d-1)q}$, while the truncated
mean distance to any centre is at least $c_d\rho$ by pairing
antipodes. For $q\ge1$ place masses $1-\epsilon,\epsilon$ at
zero and distance three, with $E=B_1$. The second field on
$E$ is bounded by $\epsilon |K|$, so $\delta=O_{d,q}(\epsilon)$.
The truncated mean distance is at least $\epsilon$ for
$0<\epsilon<1/2$ by the triangle inequality.
\end{proof}

\subsection{Rank-one perturbations and complex measures}\label{sec:matrices}

Let \(A=\operatorname{diag}(a_1,\dots,a_n)\) with distinct \(a_j\in\mathbb C\), let \(b,c\in\mathbb C^n\) with \(m_j=b_j\bar c_j\ne0\), and put
\[
T(w)=A+w\,bc^*,\qquad f(z)=\sum_j\frac{m_j}{z-a_j},\qquad
\det(z-T(w))=\prod_j(z-a_j)\,\bigl(1-wf(z)\bigr).
\]
For \(w\ne0\) the eigenvalues \(z_1(w),\dots,z_n(w)\) of \(T(w)\) are the solutions of \(f(z)=1/w\). The area of a level set of \(f\) can be read off from them.

\begin{lemma}\label{lem:dictionary}
Let \(h(r)=\frac1{2\pi}\int_0^{2\pi}\sum_k|z_k(re^{i\theta})|^2d\theta\). Then \(h\) is continuous on \([0,\infty)\), locally absolutely continuous on \((0,\infty)\), and
\begin{equation}\label{eq:dictionary}
h'(r)=\frac2{\pi r}\,\bigl|\{z:|f(z)|>1/r\}\bigr|\qquad\text{for almost every }r>0 .
\end{equation}
\end{lemma}
\begin{proof}
Outside the finite set \(\Sigma\) of critical values of \(1/f\) the eigenvalues are locally given by \(n\) holomorphic functions with distinct values. The function \(H(w)=\sum_k|z_k(w)|^2\) is continuous on \(\mathbb C\), and \(\Delta H=4S\) with \(S=\sum_k|z_k'|^2\) on \(\mathbb C\setminus\Sigma\). Near \(w_0\in\Sigma\) the \(z_k\) are given by Puiseux series in \((w-w_0)^{1/e}\) with \(e\le n\), so \(|\nabla H|=O(|w-w_0|^{1/e-1})\) and \(S\) is locally integrable. The flux of \(\nabla H\) through small circles around \(w_0\) tends to zero, and \(\Delta H=4S\) holds on \(\mathbb C\) in the sense of distributions. Therefore
\[
2\pi r\,h'(r)=\int_{|w|=r}\partial_rH=4\int_{|w|<r}\sum_k|z_k'(w)|^2\,dw .
\]
The map \(z\mapsto1/f(z)\) takes every noncritical value \(w\) at the \(n\) points \(z_k(w)\) and has the derivative \(1/z_k'(w)\) there. By the change of variables formula the last integral is \(|\{|1/f|<r\}|\).
\end{proof}

The average of the Hilbert--Schmidt norm has no interaction between \(A\) and \(bc^*\):
\begin{equation}\label{eq:HS-average}
\frac1{2\pi}\int_0^{2\pi}\|T(re^{i\theta})\|_{\rm HS}^2\,d\theta=\|A\|_{\rm HS}^2+r^2\|b\|^2\|c\|^2 .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:normal}]
By unitary invariance \(A\) is diagonal. Let \(E_i\) be its spectral projections. In an orthonormal basis that contains the normalised nonzero vectors \(E_ib\), the matrix \(A+wbb^*\) is the direct sum of a diagonal matrix that does not depend on \(w\) and a matrix \(\operatorname{diag}(\alpha_i)+wb'b'^*\) with distinct \(\alpha_i\) and \(b'_i=\|E_ib\|>0\). The first summand does not contribute to the departure from normality, so we may assume that \(A=\operatorname{diag}(a_j)\) with distinct \(a_j\) and \(b_j>0\). Take \(c=b\). Then \(|f|=2\pi|g_\mu|\) for the positive measure \(\mu=\sum_jb_j^2\delta_{a_j}\) of mass \(\|b\|^2\), and Theorem~\ref{thm:field} gives \(|\{|f|>1/r\}|\le\pi\|b\|^4r^2\). By \eqref{eq:dictionary}, \(h'(r)\le2r\|b\|^4\). With \eqref{eq:HS-average},
\[
\frac{d}{dr}\,\frac1{2\pi}\int_0^{2\pi}\operatorname{dep}(T(re^{i\theta}))^2\,d\theta=2r\|b\|^4-h'(r)\ge0\qquad\text{for almost every }r .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:complex}]
Let first \(\mu=\sum_jm_j\delta_{a_j}\) with distinct \(a_j\) and \(m_j\ne0\). Choose \(b_j,c_j\) with \(b_j\bar c_j=m_j\) and \(|b_j|=|c_j|=|m_j|^{1/2}\); then \(\|b\|^2=\|c\|^2=\|\mu\|\) and \(f=C_\mu\). Schur's inequality and \eqref{eq:HS-average} give \(h(r)\le\|A\|_{\rm HS}^2+r^2\|\mu\|^2\), while \(h(0)=\|A\|_{\rm HS}^2\). Integrating \eqref{eq:dictionary} and substituting \(s=1/\rho\),
\[
\frac2\pi\int_{1/r}^\infty\bigl|\{|C_\mu|>s\}\bigr|\frac{ds}s=\int_0^rh'(\rho)\,d\rho\le r^2\|\mu\|^2 .
\]
This is the assertion with \(\lambda=1/r\). A general \(\mu\) is a weak limit of finite sums \(\mu_j\) of point masses with \(\|\mu_j\|\le\|\mu\|\), obtained from partitions into small squares; \(C_{\mu_j}\to C_\mu\) in \(L^1_{\rm loc}\), and Fatou's lemma applies twice along an almost everywhere convergent subsequence. For a point mass \(m\delta_a\) the area is \(\pi|m|^2/s^2\), and equality holds.
\end{proof}

\section{Sharp gradient bounds for nonlinear elliptic equations}\label{sec:nonlinear}

The Newtonian proof separates two tasks. The eikonal flow controls the volume loss, while the minimisation in the radius removes mass. For a nonlinear equation the derivative of the flux depends on the direction of the gradient. Averaging different directions in the minimum argument would change the elliptic operator. Instead we choose a Hamilton--Jacobi equation that preserves the sign of the divergence. It will agree with the eikonal flow wherever the latter still has large gradient.

\subsection{Flux and geometry}\label{sec:flux}

Let $H$ be a norm on $\mathbb R^d$, smooth off zero, with $D^2(H^2/2)>0$ there. Write $r(x)=H^\circ(x)=\sup_{H(q)\le1}q\cdot x$ for the dual norm, $W=\{r<1\}$ and $\sigma=d|W|$. Let $F$ be a continuous increasing bijection of $[0,\infty)$ onto itself, smooth with $F'>0$ on $(0,\infty)$. Define
\[
 J(q)=\int_0^{H(q)}F(s)\,ds,\qquad A(q)=DJ(q)=F(H(q))\,DH(q),\qquad
 Lu=\operatorname{div}A(\nabla u),
\]
where $A(0)=0$. Then $r(A(q))=F(H(q))$. The identities $H(\nabla r)=1$ and $DH(\nabla r)=x/r$ show that an increasing radial profile $b(r)$ with
\begin{equation}\label{eq:massprof}
 b'(r)=F^{-1}\bigl(M/(\sigma r^{d-1})\bigr)
\end{equation}
has flux $M$ through every $\partial(RW)$. Indeed $A(\nabla b)=Mx/(\sigma r^d)$ and $\int_{\partial(RW)}x\cdot n\,dS=\sigma R^d$.

\begin{theorem}[Comparison with a point source]\label{thm:flux}
Suppose $u$ is locally Lipschitz, $Lu\ge0$ in distributions and, outside a compact set, $u=b(r)$ with \eqref{eq:massprof}. For every $\lambda>0$,
\begin{equation}\label{eq:wulff}
 \boxed{\quad
 |\{H(\nabla u)\ge\lambda\}|
 \le |W|\left(\frac{M}{\sigma F(\lambda)}\right)^{d/(d-1)} .
 \quad}
\end{equation}
The constant is sharp even for Lipschitz potentials. The bound passes to limits with gradients converging in measure on compact sets and masses tending to $M$.
\end{theorem}

For $F(s)=s^{p-1}$, the exponent of $\lambda$ is $-d(p-1)/(d-1)$ for every $1<p<\infty$. Section~\ref{sec:energyextension} removes the exterior profile assumption for finite-energy solutions and truncations when $1<p<d$. Section~\ref{sec:allp} constructs solutions by approximation for all $p>1$ and arbitrary norms. In the Euclidean case $p=2$, Theorem~\ref{thm:field} already covers all positive measures. Cianchi and Maz'ya~\cite{CM} proved gradient rearrangement estimates for boundary value problems. For anisotropic Dirichlet and Neumann estimates see Chen, Hauer and Yang~\cite{CHY}. Here the whole-space constant is the volume for one pole, including for a general flux law $F$.

\subsection{Two facts about subsolutions}\label{sec:subcompact}

We give the details used to pass from smooth to Lipschitz functions. A weak inequality $Lv\ge-c$ means $\int A(\nabla v)\cdot\nabla\phi\le c\int\phi$ for nonnegative compactly supported tests. Locally Lipschitz tests are allowed by approximation. Maxima of two locally Lipschitz subsolutions with the same $c$ are subsolutions. Test the two inequalities with $\phi\chi_\epsilon(v_1-v_2)$ and $\phi(1-\chi_\epsilon(v_1-v_2))$, where $\chi_\epsilon$ increases from zero to one on $[0,\epsilon]$. The term with $\chi_\epsilon'$ is nonnegative by monotonicity of $A$.

We will also use locally uniform limits of uniformly Lipschitz functions $v_j$ with
$\operatorname{div}A_j(\nabla v_j)\ge-c$, where $A_j$ are monotone and converge locally uniformly to $A$. The positive measures $\operatorname{div}A_j(\nabla v_j)+c$ have locally bounded masses by testing against cutoffs. If $v_j\to v$, testing the divergence against $\chi(v_j-v)$, $\chi\ge0$ smooth and compactly supported, and using weak convergence of the gradients gives
\begin{equation}\label{eq:gradstr}
 \int\chi\,[A(\nabla v_j)-A(\nabla v)]\cdot(\nabla v_j-\nabla v)\longrightarrow0 .
\end{equation}
Strict monotonicity on the compact gradient range gives convergence of gradients in measure, and the bound passes to the limit. Thus suprema of translates with equibounded slopes, approximated by finite maxima, preserve the inequality. This applies to
\[
 E_hv(y)=\max_{r(x-y)\le h}v(x).
\]
It also proves local continuity in measure of $\nabla E_hv$ as $h$ varies, including at zero. Weak comparison with smooth supersolutions follows by testing with the positive part of the difference.

\subsection{The volume loss for a general flux}\label{sec:entflux}

We normalize $\lambda=F(1)=1$ by replacing $u$ by $u/\lambda$ and $F(s)$ by $F(\lambda s)/F(\lambda)$. The mass becomes $M/F(\lambda)$. Suppose $v$ is Lipschitz, $Lv\ge0$, and $v$ agrees with an increasing smooth radial profile of flux $m$ in a neighbourhood of $\partial(RW)$ wide enough to contain the translates used below. Suppose also that its gradient there has $H$-norm less than one. Write $\mathcal V_R(v)=|\{x\in RW:H(\nabla v(x))>1\}|$. For $h$ smaller than the width of this neighbourhood we claim
\begin{equation}\label{eq:entflux}
 \mathcal V_R(v)\le\mathcal V_R(E_hv)+mh .
\end{equation}
In the application the profile has constant flux throughout this neighbourhood.

First let $v$ be locally semiconvex. The function $w(y,t)=E_tv(y)$ is locally semiconvex in space and time as a supremum of $v(y+tz)$ for $r(z)\le1$. Put $q=\nabla_yw$, $s=H(q)$. Then $w_t=s$ almost everywhere by the semigroup law. In the notation of Section~\ref{sec:eikonal}, use the same $\Phi$ with derivative $b$ supported in $(1,1+\vartheta)$, and now put $B(s)=\int_s^\infty b(a)/F(a)\,da$. We have
\begin{equation}\label{eq:entropyH}
 \operatorname{div}_y(B(s)A(q))+\partial_t\Phi(s)\ge0 .
\end{equation}

Here is the verification, including the case when $DA$ is unbounded near zero. Write the left side as $B(0)L_yw$ plus the divergence in space and time of
$((B(s)-B(0))A(q),\Phi(s))$, a locally Lipschitz function of $q$ which vanishes near zero. The first measure is nonnegative and the second is a $BV$ derivative. At points of differentiability of $w$ with $q\ne0$, nearby gradients stay away from zero by semiconvexity. The diffuse chain rule there gives $B(s)\widetilde L_y w$, since $D_t q=D_y s$ and $B'(s)A(q)=-b(s)DH(q)$. At points with $q=0$ the second term vanishes locally. These computations account for the diffuse derivative of the second term. Indeed the nondifferentiability set of a semiconvex function is countably rectifiable of codimension one~\cite{CS}, and the Cantor part gives it zero mass.

At a jump of $Dw$ use the normal and traces $q_\pm=\tau+y_\pm n$, $y_-<y_+$ of Section~\ref{sec:eikonal}. The jump density of $L_yw$ is $(A(q_+)-A(q_-))\cdot n_y$. To see this directly, at almost every jump point the rescaled bounded field tends in local $L^1$ to the two constant traces. Its distributional divergence therefore tends to the indicated multiple of surface measure on the tangent plane. Differentiation of the positive measure $L_yw$ on the rectifiable jump set identifies the density there. Any remaining singular part off the jump set contributes only through the nonnegative first measure.

Put $f(y)=H(\tau+yn)$ and $s_\pm=f(y_\pm)$. For a unit mass of $b$ at $a$, the density divided by $|n_y|$ is
\[
 \frac{\mathbf1_{s_+<a}A(q_+)\cdot n-\mathbf1_{s_-<a}A(q_-)\cdot n}{F(a)}
 +\frac{s_+-s_-}{y_+-y_-}
  (\mathbf1_{s_+\ge a}-\mathbf1_{s_-\ge a}).
\]
If both traces are below $a$, use monotonicity of $A$. If both are above, the expression vanishes. In a crossing from below, the positive chord slope is at least $f'(y_-)$ when $s_->0$, hence at least $F(s_-)f'(y_-)/F(a)$ when that derivative is positive. A nonpositive derivative or $q_-=0$ needs only the sign of the slope. For a crossing from above use the upper bound $f'(y_+)$ on the negative chord slope in the same way. Averaging proves \eqref{eq:entropyH}.

Integrate as in Section~\ref{sec:eikonal}. On the boundary $w=b_0(R+t)$ for the exterior profile $b_0$, and the outward flux of $A(q)$ is $m(R/(R+t))^{d-1}\le m$. Since $B(0)\le1$, letting $\vartheta\downarrow0$ gives \eqref{eq:entflux}. For a general Lipschitz $v$, first use $\sup_z\{v(y+z)-|z|^2/(2\epsilon)\}$. These functions are semiconvex subsolutions and converge uniformly to $v$. Pass in \eqref{eq:entropyH} with $b$ fixed by \eqref{eq:gradstr} on each time slice and dominated convergence. The flux calculation is then applied to $v$ itself. This proves \eqref{eq:entflux} without a differentiability assumption at the origin on $A$.

\subsection{Preserving the sign of the divergence}\label{sec:flowH}

Write $G(s)=F(s)^{1/(d-1)}$. We use the viscosity solution of
\begin{equation}\label{eq:HJ}
 v_t=K(\nabla v),\qquad K(q)=h(H(q)),\qquad v(0,\cdot)=u .
\end{equation}
We use the usual comparison and stability theorems for viscosity solutions~\cite{CIL}. The Hamiltonians below are globally Lipschitz. Spatial Lipschitz constants are preserved by comparison with translates. The solution at $(t,x)$ depends only on the data in $|y-x|\le t\operatorname{Lip}(K)$, by comparison on backward cones. Equivalently one can add to a supersolution a smooth increasing approximation of $L(|y-x|+\operatorname{Lip}(K)s-\operatorname{Lip}(K)t)_+$ at time $s$, with $L$ large, and apply comparison. Comparison with $u\pm Ct$ for $C=\sup_{|q|\le\operatorname{Lip}(u)}|K(q)|$ and the semigroup law give time Lipschitz continuity.

\begin{lemma}\label{lem:preserve}
Let $u$ be as in Theorem~\ref{thm:flux}. Suppose $h$ is smooth, constant near zero, with $h'\ge0$, $h'=1$ for all sufficiently large $s$, and
\begin{equation}\label{eq:condH}
 (G h')'\ge0 .
\end{equation}
Then $Lv(t,\cdot)\ge0$ at every time.
\end{lemma}

\begin{proof}
\emph{The differential inequality.}
For smooth solutions use the regularisation $v_t=K(\nabla v)+\epsilon Lv$. With $z=Lv$, $C=DA(\nabla v)$ and $U=D^2v$, differentiation gives
\begin{equation}\label{eq:z}
 z_t=DK(\nabla v)\cdot\nabla z+\epsilon\operatorname{div}(C\nabla z)
   +\operatorname{tr}(C U D^2K(\nabla v) U).
\end{equation}
Indeed $L$ linearises to $\operatorname{div}(C\nabla\,\cdot\,)$ and $\operatorname{div}(C\nabla v_j)=\partial_j z$ for $v_j=\partial_jv$. It is the last term at $z=0$ that decides whether a nonnegative divergence can become negative.

Fix $q=\nabla v\ne0$, $s=H(q)$. Choose coordinates in gradient space with first vector $q/s$ and remaining vectors in $\ker DH(q)$ orthonormal for $sD^2H(q)$. In this basis the two Hessians, transformed by congruence, are
\[
 C=\operatorname{diag}(F',F/s,\ldots,F/s),\quad
 D^2K=\operatorname{diag}(h'',h'/s,\ldots,h'/s).
\]
Transform $U$ by the inverse congruence so both traces are unchanged. Write $U$ in blocks $a,b^T,b,D$ with $a$ scalar. For $z=F'a+(F/s)\operatorname{tr}D=0$, the last term of \eqref{eq:z} is
\[
 F'h''a^2+\frac{F'h'+Fh''}{s}|b|^2
       +\frac{Fh'}{s^2}\|D\|_{\rm HS}^2
 \ \ge\
 F'\left(h''+\frac{F'h'}{(d-1)F}\right)a^2+
 \frac{F'h'+Fh''}{s}|b|^2\ge0 .
\]
Here $\|D\|_{\rm HS}^2\ge(\operatorname{tr}D)^2/(d-1)$ and \eqref{eq:condH} gives both signs. Equality in the first scalar coefficient requires $h'\propto 1/G$. This will impose the desired speed on the exterior field.

\emph{Keeping the estimate uniform.}
First replace $h$ by $(1-\eta)h+\eta h_0$, where $h_0$ is smooth convex, constant near zero, and $h_0'=1$ wherever the original $h''$ can be negative. Choose its transition below the support of $h'$. Then on the closure of the region of negative $h''$ of the original function, the quadratic form is strictly positive on the trace-zero space away from $U=0$, including on the trace-free part of $D$. That region is a compact subset of $(0,\infty)$. Elsewhere $D^2K\ge0$.

Use smooth uniformly convex energies $J_j$ with bounded Hessians converging to $J$ in $C^1$ on compact sets and in $C^2$ away from zero. For example convolve $J$ on growing balls, add $|q|^2/j$, and outside a larger ball continue by a quadratic using a smooth convex maximum. For this last step one can first extend $J$ by the supremum of its supporting planes on the growing ball, then mollify. Put $A_j=DJ_j$, $L_j=\operatorname{div}A_j(\nabla\,\cdot\,)$. By compactness the strict bound persists with $C_j=DA_j$ for large $j$. Decomposing any $U$ into a trace-zero part and a multiple of the identity and completing the square now gives
\begin{equation}\label{eq:quadQ}
 \operatorname{tr}(C_j U D^2K U)\ge -C_\eta(\operatorname{tr}C_jU)^2
\end{equation}
with a constant independent of $j$. No estimate on $DA$ at zero enters.

\emph{Approximating the initial inequality.}
Cut off the radial flux at a large radius $R$ by replacing $M$ in \eqref{eq:massprof} with $M\chi(r/R)$, where $\chi$ decreases smoothly from one to zero between 1 and 2. Match the value at $R$ and extend periodically in a cube containing $2RW$ in its interior. On this torus the resulting function $U_R$ has a common Lipschitz bound and $LU_R\ge-\delta_R$, with $0<\delta_R=O(R^{-d})$, by the radial divergence formula. Take smooth mollifications $U_{R,j}$ tending uniformly to $U_R$ with the same Lipschitz bound. With $R$ fixed solve the periodic equation
\begin{equation}\label{eq:penalty}
 L_j w_j=\exp(j(w_j-U_{R,j}))-2\delta_R .
\end{equation}
The strictly convex integral with density
$J_j(\nabla w)+j^{-1}\exp(j(w-U_{R,j}))-2\delta_R w$
has a minimiser by coercivity and lower semicontinuity. Truncation between the extrema of $U_{R,j}$ shifted by $j^{-1}\log(2\delta_R)$ gives the corresponding bounds. Comparison with translates gives $\operatorname{Lip}(w_j)\le\operatorname{Lip}(U_R)$. For fixed $j$ classical uniform elliptic regularity gives smoothness. Indeed difference quotients satisfy linear uniformly elliptic divergence equations with bounded right hand sides, giving H\"older continuous first derivatives, followed by Schauder regularity~\cite{GT}.

A subsequential uniform limit $w$ satisfies $w\le U_R$ by integrating \eqref{eq:penalty}. On $\{w<U_R\}$ it satisfies $Lw=-2\delta_R$ by \eqref{eq:gradstr}. Weak comparison with $LU_R\ge-\delta_R$ there gives $w\ge U_R$ (test with $(U_R-w-a)_+$ and send $a\downarrow0$). Thus $w_j\to U_R$ uniformly and $L_jw_j\ge-2\delta_R$.

\emph{Removing the regularisations.}
Solve the smooth periodic parabolic equation with $L_j$ and data $w_j$. For clarity, the continuation criterion here follows from standard uniformly parabolic theory~\cite{Lieberman}. Short-time smooth solutions have bounded spatial gradient by translation comparison. Each spatial derivative solves a scalar uniformly parabolic divergence equation with bounded drift $DK$. Interior H\"older estimates followed by parabolic Schauder estimates give continuation on each finite time interval. These regularity bounds may depend on $j$ and $\epsilon$.

The minimum principle in \eqref{eq:z} and \eqref{eq:quadQ} gives
\[
 L_jv(t,\cdot)\ge\frac{-2\delta_R}{1-2 C_\eta\delta_R t}
\]
as long as the denominator is positive. For fixed $R,j$, let $\epsilon\downarrow0$. The solutions converge locally uniformly to \eqref{eq:HJ} with the modified $K$ and data $w_j$, by viscosity stability and uniqueness. Equicontinuity at time zero follows by comparison with $w_j\pm Ct$ for fixed $j$ and $0<\epsilon\le1$. At each fixed time \eqref{eq:gradstr} passes the lower bound first through this limit and then through $j\to\infty$. Let $R\to\infty$ using finite propagation, then $\eta\downarrow0$ using stability. The Lipschitz bounds and \eqref{eq:gradstr} again apply. This proves the lemma.
\end{proof}

\subsection{Contact along shrinking balls}\label{sec:contact}

The conclusion of Lemma~\ref{lem:preserve} also holds for $C^1$ functions $h$ for which $D=Gh'$ is continuous and nondecreasing, vanishes near zero and equals $G$ for large arguments. Smooth $D$ in the coordinate $G(s)$ by convolution with an even nonnegative mollifier of small support, extending by zero to the left. This preserves monotonicity and the two end conditions. Integrate $h_j'=D_j/G$ with $h_j(1)=h(1)$. Viscosity stability followed by \eqref{eq:gradstr} proves the assertion.

Choose such an $h$ with $h(s)\le s$ everywhere and $h(s)=s$ for $s\ge1$. Fix $y$ and write
\[
 M(t,a)=\max_{r(x-y)\le a}v(t,x).
\]
Comparison with the eikonal solution gives
\begin{equation}\label{eq:belowE}
 M(t+\tau,a)\le M(t,a+\tau).
\end{equation}
We show that a supporting slope greater than one forces equality all the way to radius zero. The important point is to control the radial slopes even if the gradient of $v$ jumps.

\begin{lemma}\label{lem:contact}
For $t,\tau\ge0$,
\[
 |\{x\in RW:H(\nabla E_\tau v(t,x))>1\}|
 \le \mathcal V_R(v(t+\tau,\cdot)).
\]
Here $E_\tau$ acts in the spatial variable alone, and $R>0$ is arbitrary.
\end{lemma}
\begin{proof}
For fixed $t$ the function $M(t,a)$ is nondecreasing and locally Lipschitz. On any annulus $0<a_1<a<a_2$ it lies below the radial solution through its endpoint values, by comparison. That solution has derivative $F^{-1}(c a^{1-d})$ for a unique $c\ge0$. In particular, if the left derivative at $a$ exists, the profile with
$c=a^{d-1}F(M_a^-(t,a))$ through the value at $a$ supports $M(t,\cdot)$ from below. To verify this, the flux parameters of the interpolants on $[a_1,a]$ and $[a,a_2]$ are ordered by the parameter on $[a_1,a_2]$, which lies between them. Taking one endpoint to $a$ gives the left and right derivatives, in this order, and the support assertion. At a differentiability point with slope greater than one, all nearby radial slopes, including at nearby times, are greater than one. Indeed choose a fixed left endpoint close enough and use continuity of the interpolating parameter and of the radius.

We next show $M_t=M_a$ almost everywhere in such a neighbourhood. At a point of differentiability of $M$ put $s=M_a>1$. Take a maximizing point $x$ on the sphere, possible by the maximum principle. The bound $v(t,z)\le M(t,r(z-y))$ touches at $x$ and has gradient $q=s\nabla r(x-y)$ there. It implies
\begin{equation}\label{eq:flat}
 v(t,x+\xi)=v(t,x)+q\cdot\xi+o(|\xi|).
\end{equation}
Indeed every locally uniform limit of spatial blow-ups is a Lipschitz subsolution by \eqref{eq:gradstr}, lies below the plane $q\cdot\xi$ and touches it at zero. It must equal the plane. Otherwise an open ball in the strict inequality set touches the coincidence set. In its outer half-annulus subtract from the plane a small positive multiple of $e^{-k|\xi-b|^2}-e^{-kR_0^2}$, with centre $b$ and radius $R_0$ of this ball. For large $k$ and small multiplier this is a strict supersolution, since $DA$ is uniformly positive near $q\ne0$. It dominates on both boundaries and also just outside the ball. It would be a strict upper test at the touching point, impossible by weak comparison on a small ball after a strict quadratic perturbation and a downward shift. This proves \eqref{eq:flat}.

Finite propagation and comparison with the affine solution give $v(t+\epsilon,x)=v(t,x)+\epsilon h(s)+o(\epsilon)$. Taking the maximum yields $M_t\ge h(s)=s$, while \eqref{eq:belowE} gives $M_t\le M_a$. Thus $M_t=M_a$ almost everywhere locally. By integration on lines and continuity, $M(t+b,a-b)$ is locally constant along each such line.

Suppose now that $a\mapsto M(t,a)$ is differentiable at $a=\tau$ with slope $s>1$. Equality
\[
 M(t+b,\tau-b)=M(t,\tau)
\]
holds initially and persists up to $b=\tau$. Indeed at every contact with $b<\tau$, the upper function $a\mapsto M(t,a+b)$ in \eqref{eq:belowE} is differentiable at $\tau-b$ with slope $s$. The ordered one-sided slopes of the lower function force both of its slopes to be $s$. Local constancy continues the contact, and continuity closes the interval. In particular $v(t+\tau,y)=E_\tau v(t,y)$.

Finally, at a differentiability point $y$ of $E_\tau v(t,\cdot)$ with gradient of $H$-norm greater than one, ball inclusion gives $M_a^+(t,\tau)>1$. If the radial derivative fails to exist, use differentiability radii decreasing to $\tau$ with slopes greater than one, by radial comparison, and then continuity. The two spatial functions coincide at $y$ and one dominates the other everywhere. Their gradients agree at mutual differentiability points, which proves the lemma.
\end{proof}

\begin{figure}[!htbp]
\centering
\input{fig_contact.tex}
\caption{Why contact persists in Lemma~\ref{lem:contact}. At a later time $t+b$ the radial maximum lies below the translate of the old one. Radial comparison orders its one-sided slopes. At a contact with a differentiable upper curve both slopes must therefore equal the old slope $s>1$. In this region the equation is $M_t=M_a$, so the contact travels to radius zero. The second panel shows why the exterior loses mass. A characteristic starting at $a_0$ has speed $a_0/\rho$ towards the centre, giving the same ratio $a/(\rho-t)$ on every time slice. Both panels are schematic.}
\label{fig:contact}
\end{figure}

\subsection{The exterior solution and extinction}\label{sec:exterior}

\begin{proof}[Proof of Theorem~\ref{thm:flux}]
Use the normalization of Section~\ref{sec:entflux} and put $\rho=(M/\sigma)^{1/(d-1)}$. The case $M=0$ follows by testing with $u$ minus its constant exterior value. Fix $0<T<\rho$. Choose $R_0$ so large that $u=b(r)$ on $r\ge R_0$ and $s_0(a)=b'(a)=G^{-1}(\rho/a)<1/2$ there. Fix $R>2R_0$. We choose the Hamiltonian so that
\begin{equation}\label{eq:hprofile}
 Gh'=1\quad\text{on}\quad [G^{-1}((\rho-T)/(2R)),\,1/2].
\end{equation}
Take $D=Gh'$ to be $\max\{1,G\}$ times a smooth nondecreasing cutoff which is zero near zero and one from some small $s_*>0$ onwards. In particular $D$ is continuous and nondecreasing, with a possible corner at one. Set $h(1)=1$. On $[s_*,1]$ one has $h'=1/G\ge1$, and above one $h'=1$. Choose $s_*$ below the lower endpoint in \eqref{eq:hprofile} and so small that $\int_{s_*}^1(1/G-1)\,ds>s_*$. This compensates for any loss below $s_*$ and gives $h(s)\le s$ throughout. The extension of Lemma~\ref{lem:preserve} and Lemma~\ref{lem:contact} apply.

For $r\ge R_0$ the solution remains radial up to time $T$. To see this, start a characteristic at $a_0\ge R_0$ with slope $s_0=s_0(a_0)$. Its radius at time $t$ is
\begin{equation}\label{eq:characteristic}
 a=a_0-th'(s_0)=a_0\left(1-\frac t\rho D(s_0)\right).
\end{equation}
This is strictly increasing in $a_0$ since $0\le D(s_0)\le1$ and $D(s_0)$ is nonincreasing in $a_0$. Its range covers $a\ge R_0$. The formula
\[
 B(t,a)=b(a_0)+t[h(s_0)-s_0 h'(s_0)]
\]
therefore defines a smooth solution of $B_t=h(B_a)$ with $B_a=s_0>0$.

No boundary data from the inner ball are needed for this conclusion. The maximum of $v$ on $r=a$ is nondecreasing in $a$ by $Lv\ge0$ and comparison. It is a viscosity subsolution of $M_t=h(|M_a|)$, since a test from above lifts to a radial upper test at a maximizing point. The spherical minimum is a supersolution by the same argument from below. To compare with $B$, add to $B$ for the upper test and subtract for the lower test
\[
 P=\epsilon e^{ct}\left(1+a+\frac1{a-R_0}\right),\qquad c>1+\|h'\|_\infty .
\]
At an upper contact the slope $B_a+P_a$ must be nonnegative and is at most $B_a+\epsilon e^{ct}$. At a lower contact $|B_a-P_a|\ge B_a-\epsilon e^{ct}$. Monotonicity and the Lipschitz bound of $h$ make either first crossing impossible. The penalty diverges at the inner boundary and dominates at infinity since both profiles differ from the initial one by a bounded amount on this time interval. One may add $\epsilon/(T'-t)$ to the penalty for $T<T'<\rho$ to keep contacts interior in time. Let $\epsilon\downarrow0$.

In a neighbourhood of $\partial(RW)$, \eqref{eq:hprofile} and \eqref{eq:characteristic} give $a_0=a\rho/(\rho-t)$ and
\[
 G(B_a(t,a))=(\rho-t)/a,\qquad m(t)=\sigma(\rho-t)^{d-1}.
\]
This is the flux through the boundary. All exterior slopes for $a\ge R_0$ are below one. On a partition $0=t_0<\dots<t_N=T$ of sufficiently small mesh, apply \eqref{eq:entflux} at $t_i$ followed by Lemma~\ref{lem:contact}. The result is
\[
 \mathcal V_R(u)\le\mathcal V_R(v(T))+
 \sum_{i<N}m(t_i)(t_{i+1}-t_i).
\]
The last volume tends to zero as $T\uparrow\rho$. Indeed, writing $v=v(T,\cdot)$, integration by parts against $v-B(T,R)$ gives
\[
 \int_{RW} H(\nabla v)F(H(\nabla v))\,dx
 \le \operatorname{osc}_{RW}(v)\,m(T).
\]
The left side dominates $\mathcal V_R(v)$ and the oscillation is bounded independently of the cutoff by the spatial Lipschitz estimate. Let the mesh tend to zero and then $T\uparrow\rho$. The resulting bound is $\int_0^\rho m(t)\,dt=|W|\rho^d$. Undo the normalization and approach $\lambda$ from below for the closed level set. The same argument with a slightly lower level and Fatou's lemma proves the assertion about limits. Finally, flatten the profile \eqref{eq:massprof} inside $r<\epsilon$. It has a positive source of mass $M$ on that sphere, and the omitted volume tends to zero.
\end{proof}

\subsection{Finite energy and truncations for the anisotropic \texorpdfstring{$p$}{p}-Laplacian}\label{sec:energyextension}

Take $F(s)=s^{p-1}$, $1<p<d$, and write $\mathcal D^{1,p}$ for the completion of $C_c^\infty(\mathbb R^d)$ in the gradient norm, represented in $L^{dp/(d-p)}$. The following version does not prescribe the shape of the potential at infinity.

\begin{theorem}\label{thm:ptrunc}
Let $U\ge0$ be finite almost everywhere. Suppose that for every $k>0$, $U_k=\min(U,k)$ belongs to $\mathcal D^{1,p}$, $-LU_k\ge0$, and
\begin{equation}\label{eq:truncbudget}
 \int H(\nabla U_k)^p\,dx\le kM .
\end{equation}
Then \eqref{eq:wulff} holds for $U$, with the gradient defined by truncation. In particular it holds for every finite-energy solution $-LU=\mu\ge0$ in $\mathcal D^{1,p}$ with finite source mass $M$. It holds also for limits of these solutions with locally convergent gradients in measure and masses bounded by $M$.
\end{theorem}
\begin{proof}
For the finite-energy assertion, testing with the negative part gives $U\ge0$. Truncation from above preserves the supersolution inequality by the minimum principle, or by testing with a decreasing cutoff in $U$. Testing with $U_k$ gives \eqref{eq:truncbudget}, using compact smooth approximants bounded between zero and $k$ in the energy norm. The same testing argument extends inequalities to nonnegative energy tests by density.

Fix $k,R$ and minimize $\int H(\nabla V)^p$ over $V\in\mathcal D^{1,p}$ with $V\ge U_k$ on $RW$. The closed convex constraint and strict convexity give a unique minimizer. It is a supersolution everywhere and solves $LV=0$ outside $\overline{RW}$. It satisfies $0\le V\le U_k$. For the upper bound use $(V-U_k)_+$ as a downward variation and as a test for $U_k$, then use strict monotonicity. Thus $V=U_k$ inside $RW$. We may assume $V\ne0$. By weak Harnack it has positive essential infimum on compact sets. Its positive measure $-LV$ is supported in $\overline{RW}$ and has finite mass $m$.

For $a>0$ smaller than the essential infimum near $\overline{RW}$, the two functions $\min(V,a)$ and $\min(U_k,a)$ are equal to $a$ there. Testing $-LV$ with either truncation gives $am$. For their difference, supported where $V<a$, the flux of $V$ equals that of $\min(V,a)$. Convexity therefore gives
\[
 am=\int H(\nabla\min(V,a))^p
 \le\int H(\nabla\min(U_k,a))^p\le aM\qquad(a<k).
\]
Testing with functions equal to a constant near the support is justified by subtracting a smooth cutoff and using energy density off the support. Thus $m\le M$.

We detail the exterior asymptotic because its coefficient determines the sharp constant. Put $\alpha=(d-1)/(p-1)>1$ and $N(a)=a^{1-\alpha}/(\alpha-1)$. Comparison outside a fixed sphere bounds $V/N(r)$ above and below by positive constants there. Use the positive part of the difference as a zero-boundary energy test on the exterior. The minimum of $V/N$ on spheres is nondecreasing with radius, and the maximum nonincreasing, by the same comparison. The dilations $b^{\alpha-1}V(bx)$ are locally precompact in $C^1$ off zero by the interior estimates for equations of $p$-growth~\cite{Tolksdorf}. Every limit touches its lower radial bound on each sphere. The two must coincide by strong comparison with a solution of nonvanishing gradient. Indeed near a contact the two gradients coincide and are nonzero, so the difference solves a uniformly elliptic linear divergence equation by integration of $DA$ along the segment between them. The contact set is open and closed. Flux is preserved by the dilations and passes to the limit. We have proved, uniformly on spheres,
\begin{equation}\label{eq:p-asym}
 V(x)=cN(r)(1+o(1)),\qquad c=(m/\sigma)^{1/(p-1)} .
\end{equation}

For clarity we describe the Lipschitz approximation needed inside the ball. Use the upper semicontinuous representative of $-V$ given by essential upper limits. A locally bounded weak subsolution agrees almost everywhere with this representative, by the local boundedness estimate on positive parts at Lebesgue points~\cite{HKM}. Its quadratic sup-convolutions $v_\epsilon$ are globally Lipschitz since $0\le V\le k$, converge to $-V$ almost everywhere and are subsolutions. To justify the last assertion one may take an essential supremum over translations. It agrees with the supremum for this representative, and is the increasing limit almost everywhere of finite maxima, each including the constant $-k$. For such a limit $f_j\uparrow f$ the local energy norms are bounded by testing with $\chi^p(f_j+k)$ and using Young's inequality. The limit is a subsolution by the monotone convergence theorem for bounded subsolutions~\cite{HKM}. Alternatively, testing with $\chi(f_j-f_i)$ for $j\ge i$ bounds $\limsup_j\int\chi H(\nabla f_j)^p$ by $\int\chi B\cdot\nabla f_i+o_i(1)$, with $B$ any weak limit of the fluxes. Sending $i\to\infty$ and using strict monotonicity gives strong local gradient convergence. For the decreasing $v_\epsilon$ use the nonnegative test $\chi(v_\epsilon+V)$ in their subsolution inequalities. The same energy bound and monotonicity give $\nabla v_\epsilon\to-\nabla V$ locally in measure.

For $c'>c$, choose a large $b$ and a constant $C$ so that $-c'N(r)+C$ lies strictly below $-V$ at $r=b$ and strictly above it at $r=2b$. This is possible by \eqref{eq:p-asym} since $N(2b)/N(b)=2^{1-\alpha}<1$. The inequalities persist for $v_\epsilon$ by uniform convergence on these exterior spheres. Keep $v_\epsilon$ inside, take its maximum with this radial function in the annulus, and keep the radial function outside. The resulting Lipschitz subsolution has mass $\sigma(c')^{p-1}$. Apply Theorem~\ref{thm:flux} on the original $RW$ and let $\epsilon\downarrow0$, then $c'\downarrow c$. As $R,k$ are arbitrary and $m\le M$, exhaustion and consistency of truncation gradients prove the theorem.
\end{proof}

The dimension restriction in Theorem~\ref{thm:ptrunc} concerns the zero boundary value at infinity in $\mathcal D^{1,p}$. Theorem~\ref{thm:flux} has no such restriction. For example, for every $p>1$ the same annular gluing applies to locally Lipschitz subsolutions with asymptotic
$u=C+cN_p(r)+o(r^{1-\alpha})$, where $c\ge0$, $N_p'(r)=r^{-\alpha}$ and $N_p(r)=\log r$ for $p=d$. The coefficient is then $M=\sigma c^{p-1}$. All these bounds are sharp, and by rearrangement give the corresponding inequalities of Corollary~\ref{cor:monotone} with balls of the dual norm.

\subsection{Every finite positive measure and every \texorpdfstring{$p>1$}{p greater than one}}\label{sec:allp}

We now construct solutions for every finite positive Borel measure $\mu$. We use the sign $-LU=\mu$ and write $T_k(s)=\max(-k,\min(s,k))$. A gradient defined by truncation is the vector $D U$ satisfying $\nabla T_k(U)=\mathbf1_{\{|U|<k\}}D U$ almost everywhere for each $k>0$. When $U\in W^{1,1}_{\rm loc}$ this is its weak gradient. We first specify the solutions for smooth compactly supported densities $f\ge0$ of mass $M$.
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item If $1<p<d$, take the solution in $\mathcal D^{1,p}$. It exists by minimizing $\int J(\nabla U)-\int fU$ and Sobolev's inequality.
\item If $p\ge d$, put $u=-U$. Choose a smooth increasing radial reference potential $b$ outside a fixed ball with derivative \eqref{eq:massprof}. Flatten it inside a smaller ball using a smooth nondecreasing flux from zero to $M$, flat at the ends of the transition, so $Lb=f_0$ is a compactly supported bounded density. Choose $u=b+w$ with $\nabla w\in L^p$ by the minimization below. Normalize $U$ to have mean zero on the Euclidean unit ball.
\end{itemize}

\newpage
\begin{theorem}[Arbitrary norms and finite measure data]\label{thm:allp}
Let $d\ge2$, $1<p<\infty$, let $H$ be \emph{any norm} on $\mathbb R^d$, and put $J=H^p/p$. Let $\mu\ge0$ have finite mass $M$. Approximate $\mu$ weakly by smooth nonnegative compactly supported densities with masses tending to $M$, and $H$ uniformly on the unit sphere by norms $H_j$ as in Section~\ref{sec:flux}. For the solutions just specified, a subsequence of $U_j$ and $H_j(\nabla U_j)$ converges almost everywhere to $U$ and $H(D U)$, respectively. The fluxes converge weakly locally in $L^s$ for $1<s<d/(d-1)$ to a vector field $Z$. Every such limit is finite almost everywhere, has $T_k(U)\in W^{1,p}_{\rm loc}$ for all $k>0$, and satisfies
\begin{equation}\label{eq:allp}
 \boxed{\quad -\operatorname{div}Z=\mu,\qquad Z\in\partial J(D U)\ \text{a.e.},\qquad
 |\{H(D U)\ge\lambda\}|
 \le |W|\left(\frac{M}{d|W|\lambda^{p-1}}\right)^{d/(d-1)} .\quad}
\end{equation}
Here $\lambda>0$, $W=\{H^\circ<1\}$ and $\partial J$ is the convex subdifferential. For $H$ differentiable off zero, $Z=H(D U)^{p-1}DH(D U)$ where $D U\ne0$, and $Z=0$ elsewhere. A pole attains equality at every level, including for polyhedral norms.
\end{theorem}
\begin{proof}
\emph{Smooth data at and above the critical dimension.}
Theorem~\ref{thm:ptrunc} gives the smooth-data estimate for $p<d$. Suppose $p\ge d$ and $M>0$. Minimize on $W^{1,p}_{\rm loc}$ modulo constants, with $\nabla w\in L^p$, the functional
\[
 \int_{\mathbb R^d}\!\left[J(\nabla b+\nabla w)-J(\nabla b)-A(\nabla b)\cdot\nabla w\right]
 +\int_{\mathbb R^d}(f-f_0)w .
\]
The second integral depends only on the gradient and is bounded in absolute value by $C\|\nabla w\|_p$ by Poincar\'e on a ball containing the supports. The first integrand is bounded below by $c|\nabla w|^p$. Indeed $D^2J(q)\ge c_1|q|^{p-2}I$ off zero, and integrating along a segment gives the assertion since $p\ge2$. The integral is allowed to be infinite and is finite at zero. Weak compactness after fixing a local mean and lower semicontinuity on exhausting balls give a minimizer. Compactly supported variations give $Lu=f$. Local $C^{1,\gamma}$ regularity follows from the interior estimates of~\cite{Tolksdorf}. For $M=0$ take the zero solution.

The vanishing tail of $\int|\nabla w|^p$ suffices for gluing. Put $\alpha=(d-1)/(p-1)$ and $l_R=R^{1-\alpha}$. On the fixed annulus $\mathcal A=\{1/2<r<4\}$,
\[
 \|\nabla[w(R\,\cdot)/l_R]\|_{L^p(\mathcal A)}
 =R^{\alpha-d/p}\|\nabla w\|_{L^p(R\mathcal A)}
 \longrightarrow0,\qquad \alpha-d/p=\frac{d-p}{p(p-1)}\le0 .
\]
After subtracting its mean, $w(R\,\cdot)/l_R$ tends to zero in $L^p$ there. The scaled radial function after subtraction of its value at $r=1$ is independent of $R$ for large $R$. The scaled $u$ is $p$-harmonic for this norm on $\mathcal A$, so interior compactness upgrades the convergence of the difference to uniform convergence on $1\le r\le2$. Thus $u=b+C_R+o(l_R)$ on $R\le r\le2R$. A radial profile with coefficient $c'>(M/\sigma)^{1/(p-1)}$ gains an extra
\[
 \bigl(c'-(M/\sigma)^{1/(p-1)}\bigr)l_R\int_1^2 s^{-\alpha}\,ds
\]
between these spheres. Shift it by a constant and glue by a maximum as in Theorem~\ref{thm:ptrunc}. Sending $R$ to infinity and then decreasing $c'$ proves \eqref{eq:allp} for smooth data. At $p=d$ the gain is a fixed positive multiple of $\log 2$.

\emph{Compactness without a moment assumption.}
Smooth approximating norms exist by averaging rotated copies over shrinking neighbourhoods of the identity and adding a vanishing positive multiple of the Euclidean norm. The norms are uniformly equivalent and $|W_j|\to |W|$. Write
\[
 \xi_j=\nabla U_j,\qquad s_j=H_j(\xi_j),\qquad Z_j=D(H_j^p/p)(\xi_j),
 \qquad q_*=\frac{d(p-1)}{d-1}.
\]
The smooth-data estimate gives uniform weak $L^{q_*}$ bounds for $\xi_j$ and weak $L^{d/(d-1)}$ bounds for $Z_j$, since $H_j^\circ(Z_j)=s_j^{p-1}$. Extract a weak local limit $Z$ as stated. It has $-\operatorname{div}Z=\mu$ by testing with smooth functions. For $p<d$, \eqref{eq:truncbudget} and Sobolev give
\[
 |\{U_j\ge k\}|\le C k^{-d(p-1)/(d-p)} .
\]
Local compactness of integer truncations and this tail estimate give an almost everywhere finite subsequential limit $U$. For $p\ge d$, $q_*>1$. The local $L^s$ gradient bounds for $1<s<q_*$ and the common normalization give the same conclusion by Poincar\'e and compactness. In either case,
\begin{equation}\label{eq:localtr}
 \int\chi|\nabla T_k(U_j)|^p\le C_\chi k
\end{equation}
for compactly supported smooth $\chi\ge0$, by testing with $\chi T_k(U_j)$ and using the local $L^1$ flux bound. Thus $T_k(U_j)$ converges weakly in $W^{1,p}_{\rm loc}$ to $T_k(U)$. Consistency under further truncation defines $D U$.

\emph{Recovering the norm when the unit sphere has flat faces.}
Two different gradients may have the same flux. The scalar size of the gradient can still be recovered. Put
\[
 D_{ij}=(Z_i-Z_j)\cdot(\xi_i-\xi_j).
\]
By duality $Z_i\cdot\xi_j\le s_i^{p-1}H_i(\xi_j)$, so uniform convergence of the norms gives
\begin{equation}\label{eq:scalarmono}
 D_{ij}\ge (s_i^{p-1}-s_j^{p-1})(s_i-s_j)
             -\epsilon_{ij}(s_i^p+s_j^p),\qquad \epsilon_{ij}\to0.
\end{equation}
Let $0\le\zeta_L\le1$ be one on $[-L,L]$, zero off $[-2L,2L]$, with $|\zeta_L'|\le2/L$. Subtract the equations and test with
$\chi\,\zeta_L(U_i)\zeta_L(U_j)T_\delta(U_i-U_j)$.
The term with $\nabla\chi$ is bounded by $C_\chi\delta$ by the flux estimate. The derivatives of the other cutoffs cost at most $C_\chi\delta$ by Young's inequality and \eqref{eq:localtr} at $2L$. The same bound for the source terms follows from their masses. By \eqref{eq:scalarmono} the integral of the negative part on the support of the cutoffs is at most $C_\chi L\epsilon_{ij}$ with weight $\chi$. Hence
\begin{equation}\label{eq:pair}
 \int_{\{|U_i|,|U_j|\le L,\ |U_i-U_j|<\delta\}}\chi\,|D_{ij}|
 \le C_\chi(\delta+L\epsilon_{ij}).
\end{equation}
For fixed $K,\eta>0$, the scalar product of differences on the right of \eqref{eq:scalarmono} has a positive minimum for $s_i,s_j\le K$ and $|s_i-s_j|\ge\eta$ whenever this set is nonempty. On a given compact set discard the large $s_j$ and large $|U_j|$ using the uniform tails and convergence in measure. Apply \eqref{eq:pair}, first letting $i,j\to\infty$ and then $\delta\downarrow0$. Thus the $s_j$ are Cauchy locally in measure. Pass to a subsequence with $s_j\to s$ almost everywhere.

To see why $s=H(D U)$, take a bounded measurable set $E$ on which $U_j,s_j$ converge uniformly and are bounded. Such sets cover almost all of space by Egorov's theorem and exhaustion. On $E$, $\xi_j$ converges weakly to $D U$ by using a truncation above the common bound. Duality and weak passage in the inequalities against a countable dense set of directions give
\[
 H(D U)\le s,\qquad H^\circ(Z)\le s^{p-1}.
\]
For instance apply $a\cdot\xi_j\le H_j^\circ(a)s_j$ for rational $a$. Now \eqref{eq:pair} gives $\int_E|D_{ij}|\to0$, since for fixed $\delta$ the difference of the potentials is eventually smaller than $\delta$ throughout $E$. Expand this integral without the absolute value, using $Z_j\cdot\xi_j=s_j^p$. First let $i\to\infty$ and then $j\to\infty$. Both cross terms pass by weak convergence, one index at a time, since the fields are bounded on $E$. Thus
\[
 \int_E(s^p-Z\cdot D U)=0 .
\]
The integrand is nonnegative. Equality in both bounds follows wherever $s>0$, and the zero case is immediate. This proves $s=H(D U)$ and $Z\in\partial J(D U)$. Fatou at levels below $\lambda$ proves \eqref{eq:allp}.

For a pole take smooth nonnegative densities of mass $M$, radial in the approximating dual norms and supported in shrinking annuli about zero. The enclosed flux equals $M$ beyond each annulus. The radial solutions with the indicated normalizations have the prescribed variational properties by convexity. For $p\ge d$ their difference from $b$ has compactly supported gradient, so integration by parts against arbitrary local energy variations is valid for the difference of the fluxes. The limiting gradient size is $(M/(\sigma r^{d-1}))^{1/(p-1)}$, giving equality.
\end{proof}

\begin{figure}[!htbp]
\centering
\input{fig_polyhedral.tex}
\caption{A pole for two nonsmooth norms in the plane. The contours are dilates of the dual unit ball, drawn at separate scales. The solid arrows give the direction of $-Z=Mx/(\sigma r^2)$, while the dashed arrows give that of $-D U$. Along one side the gradient stays constant and the flux changes direction. Their sizes in dual norms obey $H^\circ(Z)=H(D U)^{p-1}$ at every marked point. The arrows indicate directions only.}
\label{fig:polyhedral}
\end{figure}

For a pole the flux can also be written directly as $Z=-Mx/(\sigma r^d)$. Euler's identity $x\cdot\nabla r=r$ at differentiability points gives $Z\cdot D U=H(D U)^p$, and integration on dilates of $W$ gives the source mass. The estimate applies to every limit in Theorem~\ref{thm:allp}. No uniqueness assertion for general measure data is needed. Some normalization at infinity is essential, since an affine function can have zero source and a nonzero constant gradient.

\begin{corollary}[All finite-energy solutions]\label{cor:allenergy}
For $1<p<d$ and any norm $H$, suppose $U\in\mathcal D^{1,p}$ and $Z\in\partial J(\nabla U)$ almost everywhere, with $-\operatorname{div} Z=\mu$ a finite positive measure. Then $U$ satisfies the sharp bound \eqref{eq:allp}.
\end{corollary}
\begin{proof}
The flux belongs to $L^{p/(p-1)}$, so $\mu$ belongs to the dual of $\mathcal D^{1,p}$. Approximate $\mu$ in this dual norm by nonnegative smooth compactly supported densities with masses tending to $M$. Indeed first cut off at radius $R$ with $\chi_R(x)=\chi(x/R)$, where $0\le\chi\le1$ equals one near zero and has compact support. The error tested on $\phi$ is $\int Z\cdot\nabla((1-\chi_R)\phi)$, bounded by the tail norm of $Z$ times $C\|\nabla\phi\|_p$ by Sobolev and $\|\nabla\chi_R\|_d=O(1)$. Then convolve, using translation continuity in the dual by the divergence representation.

The solutions with smooth approximating norms are uniformly bounded in energy by testing with themselves. Every weak limit minimizes $\int J(\nabla V)-\langle\mu,V\rangle$ by weak lower semicontinuity and comparison with each fixed $V$, since $|J_j-J|\le o(1)|\,\cdot\,|^p$. The given $U$ is a minimizer too, by its subgradient equation. All minimizers have the same gradient norm almost everywhere. Otherwise the midpoint strictly reduces the energy by strict convexity of $s^p$ on $[0,\infty)$. Thus Theorem~\ref{thm:allp} gives the bound for $U$ itself.
\end{proof}

\section{Construction for arbitrary probability sources}\label{sec:construction}

\subsection{Field estimates without moment assumptions}\label{sec:n1}

We first allow a finite positive source of mass \(M\). The kernel belongs locally to \(L^p\) whenever \(1\le p<\beta\). Splitting it at radius one gives a near part in global \(L^p\) and a bounded far part. Minkowski's inequality therefore proves that its absolute convolution is finite almost everywhere and that \(g_\mu\in L^p_{\mathrm{loc}}\). Its distributional divergence is \(\mu\), because \(\operatorname{div}K_d=\delta_0\).

Theorem~\ref{thm:field} gives the distribution estimate \begin{equation}\label{eq:n:1.1}
\bigl|\{x:|g_\mu(x)|>\ell\}\bigr|
\le A_d M^\beta\ell^{-\beta},\qquad
A_d=\frac{\omega_d}{s_d^{\beta}}=\frac1{d\,s_d^{1/(d-1)}},
\end{equation} in which the constant is optimal.

If probabilities \(\mu_j\) converge weakly to \(\mu\), then \begin{equation}\label{eq:n:1.2}
g_{\mu_j}\longrightarrow g_\mu
\quad\hbox{in }L^p(B_R),\qquad 1\le p<\beta.
\end{equation} For a complete justification, the map \[
y\longmapsto K_d(\,\cdot-y\,)|_{B_R}
\] is bounded and continuous into \(L^p(B_R)\), and tends to zero in that Banach space as \(|y|\to\infty\). Translation continuity proves continuity near finite \(y\), and the estimate \(|K_d(x-y)|\le [s_d(|y|-R)^{d-1}]^{-1}\) proves decay. Its range, with zero added, is compact. A finite cover of that range and a continuous partition of unity uniformly approximate the map by finite sums of fixed vectors multiplied by bounded continuous scalar functions. Weak convergence of the source measures gives convergence of the integrals of those approximants, and then \eqref{eq:n:1.2}.

The distribution estimate also controls all remote preimages. For \(L>R\), \begin{equation}\label{eq:n:1.3}
\begin{split}
&\bigl|\{x:|x|>L,\ |T_t^\mu(x)|\le R\}\bigr|\\
&\hspace{15mm}\le A_d\left(\frac{tM}{L-R}\right)^\beta.
\end{split}
\end{equation} The inclusion follows from \(t|g_\mu(x)|\ge|x|-|T_t^\mu(x)|>L-R\). In particular, \((T_t^\mu)_\#dx\) is locally finite.

If \(t_j\to t>0\) and \(\mu_j\Rightarrow\mu\), \eqref{eq:n:1.2} gives convergence in measure of the maps on each fixed ball. A bounded continuous target test then converges in \(L^1\) over that ball. Estimate \eqref{eq:n:1.3} controls the remaining inputs uniformly. Hence \begin{equation}\label{eq:n:1.4}
(T_{t_j}^{\mu_j})_\#dx\longrightarrow(T_t^\mu)_\#dx
\quad\hbox{vaguely}.
\end{equation}

\subsection{Positivity before the mass calculation}\label{sec:n2}

First let \(\mu=\rho\,dx\), where \(\rho\ge0\) is smooth and compactly supported. Use \[
\Gamma_2(x)=\frac1{2\pi}\log|x|,
\qquad \Gamma_d(x)=-\frac{|x|^{2-d}}{(d-2)s_d}\quad(d\ge3),
\] so that \(\Delta\Gamma_d=\delta_0\). Let \(u=\Gamma_d*\rho\); then \(\nabla u=g_\mu\). For a target \(y\), the function \[
F_y(x)=\tfrac12|x-y|^2-tu(x)
\] is coercive. The potential decays at infinity in dimension at least three and grows at most logarithmically in the plane. At a global minimum, \[
T_t^\mu(x)=y,
\qquad DT_t^\mu(x)=I-tD^2u(x)\succeq0.
\] If \(y\) is a regular value, the latter matrix is positive definite. Its trace is \(d-t\rho(x)\le d\), so the arithmetic-geometric mean inequality yields \begin{equation}\label{eq:n:2.1}
0<\det DT_t^\mu(x)\le1.
\end{equation} Sard's theorem makes the set of critical target values null. The area formula expresses the density contributed by regular preimages as a sum of reciprocals of absolute Jacobians. At least one summand is at least one by \eqref{eq:n:2.1}; mass from critical preimages is positive. Consequently \begin{equation}\label{eq:n:2.2}
(T_t^\mu)_\#dx\ge dx.
\end{equation}

Approximate an arbitrary probability weakly by smooth compactly supported probabilities. Equation \eqref{eq:n:1.4} passes \eqref{eq:n:2.2} to the limit. Thus \begin{equation}\label{eq:n:2.3}
\sigma_t[\mu]:=(T_t^\mu)_\#dx-dx
\end{equation} is a positive Radon measure for every probability source. Its total mass has not yet been assumed or calculated.

\subsection{Two elementary remainder bounds}\label{sec:n3}

Let \(z\ge0\) be a measurable function with \[
|\{z>\ell\}|\le A\ell^{-\beta}.
\] If \(1<\beta<2\), splitting at \(b/a\) gives \begin{equation}\label{eq:n:3.1}
\int\min(az^2,bz)\,dx
\le C_\beta A a^{\beta-1}b^{2-\beta},
\end{equation} where, for example, \(C_\beta=2/(2-\beta)+\beta/(\beta-1)\) suffices. The two estimates used here are \begin{equation}\label{eq:n:3.2}
\int_{z\le r}z^2\,dx\le\frac{2A}{2-\beta}r^{2-\beta},
\qquad
\int_{z>r}z\,dx\le\frac{A\beta}{\beta-1}r^{1-\beta}.
\end{equation}

At the endpoint \(\beta=2\), let \(E\) have volume \(V<\infty\). Using the bound \(\min(V,A\ell^{-2})\) for the distribution function on \(E\) gives \begin{equation}\label{eq:n:3.3}
\int_E\min(az^2,bz)\,dx
\le C A a\left[1+\log_+\left(\frac{b\sqrt V}{a\sqrt A}\right)\right].
\end{equation} To see this directly when \(b/a\ge\sqrt{A/V}\), integrate \(2\ell\min(V,A\ell^{-2})\) up to \(b/a\), and use the second estimate in \eqref{eq:n:3.2}, with \(\beta=2\), for the remaining tail. When \(b/a<\sqrt{A/V}\), the bound \(b\int_Ez\le2b\sqrt{AV}\le2Aa\) proves \eqref{eq:n:3.3}.

For a compactly supported Lipschitz test \(h\), define \begin{equation}\label{eq:n:3.4}
R_t^\mu[h](x)=h(x-tg_\mu(x))-h(x)
+t\nabla h(x)\cdot g_\mu(x)
\end{equation} at differentiability points. Every term in the compact-test identity \begin{equation}\label{eq:n:3.5}
\int h\,d\sigma_t[\mu]
=t\int h\,d\mu+\int R_t^\mu[h](x)\,dx
\end{equation} is finite. Indeed, the two composition terms are integrable by local finiteness of the pushforward, and the gradient term is integrable by local integrability of the field. The equation follows from \(\operatorname{div}g_\mu=\mu\). To extend that distributional equation to compact Lipschitz tests, mollify them: the functions converge uniformly, while their gradients are uniformly bounded and converge almost everywhere. Dominated convergence applies against the locally integrable field.

\subsection{The total mass, with no source moment}\label{sec:n4}

Choose a smooth radial \(\theta\) with values in \([0,1]\), equal to one on \(B_1\), zero outside \(B_2\), and nonincreasing in the radius. Put \(\theta_R(x)=\theta(x/R)\), so that \(\theta_R\uparrow1\). Taylor's theorem and the Lipschitz bound give \begin{equation}\label{eq:n:4.1}
|R_t^\mu[\theta_R](x)|
\le C\min\left(\frac{t^2|g_\mu(x)|^2}{R^2},
\frac{t|g_\mu(x)|}{R}\right).
\end{equation}

For \(d>2\), \eqref{eq:n:1.1} and \eqref{eq:n:3.1} imply \begin{equation}\label{eq:n:4.2}
\int|R_t^\mu[\theta_R]|\,dx
\le C_d(t/R)^\beta\longrightarrow0.
\end{equation} For \(d=2\), use \eqref{eq:n:3.3} on \(B_{3R}\). The bound there is \begin{equation}\label{eq:n:4.3}
\frac{C_dt^2}{R^2}
\left[1+\log_+\left(\frac{R^2}{t}\right)\right].
\end{equation} Outside \(B_{3R}\), the cutoff and its gradient vanish. A nonzero remainder requires \(|T_t^\mu(x)|\le2R\), hence \(|g_\mu(x)|>R/t\). The remaining integral is at most \(A_d(t/R)^2\) by \eqref{eq:n:1.1}. Thus the integral of the remainder tends to zero in the plane as well.

Apply \eqref{eq:n:3.5} with \(h=\theta_R\) and use monotone convergence on its first two terms. The result is \begin{equation}\label{eq:n:4.4}
\sigma_t[\mu](\mathbb R^d)=t.
\end{equation} Therefore \begin{equation}\label{eq:n:4.5}
\boxed{\quad
(T_t^\mu)_\#dx=dx+t\nu_t[\mu],\qquad
\nu_t[\mu]\in\mathcal P(\mathbb R^d).
\quad}
\end{equation} This proves the construction in Theorem~\ref{thm:main}. For every finite-volume Borel set \(E\), it also gives \begin{equation}\label{eq:n:4.6}
0\le |(T_t^\mu)^{-1}E|-|E|
=t\nu_t[\mu](E)\le t.
\end{equation}

\section{The convex remainder and joint source--time comparison}\label{sec:comparison}

\subsection{The convex identity before any first-moment estimate}\label{sec:n5}

Let \(f\ge0\) be convex and globally Lipschitz. Its remainder \eqref{eq:n:3.4} is nonnegative. Set \(f_R=\theta_Rf\). The product identity is \begin{equation}\label{eq:n:5.1}
\begin{split}
R_t^\mu[f_R](x)={}&\theta_R(x)R_t^\mu[f](x)\\
&+[\theta_R(T_t^\mu x)-\theta_R(x)]
[f(T_t^\mu x)-f(x)]\\
&+f(x)[\theta_R(T_t^\mu x)-\theta_R(x)
+t\nabla\theta_R(x)\cdot g_\mu(x)].
\end{split}
\end{equation} Denote the sum of the last two lines by \(E_R(x)\). Since \(|f(x)|\le C_f(1+|x|)\), on \(B_{3R}\), for \(R\ge1\), \begin{equation}\label{eq:n:5.2}
|E_R(x)|\le C_f
\min\left(\frac{t^2|g_\mu(x)|^2}{R},\ t|g_\mu(x)|\right).
\end{equation} The first error uses \(|\theta_R(Tx)-\theta_R(x)|\le\min(Ct|g|/R,1)\); the second uses \eqref{eq:n:4.1} and \(|f(x)|\le C_fR\).

Outside \(B_{3R}\), the two errors combine to \begin{equation}\label{eq:n:5.3}
E_R(x)=\theta_R(T_t^\mu x)f(T_t^\mu x).
\end{equation} This is at most \(C_fR\), and it can be nonzero only if \(|g_\mu(x)|>R/t\). The exterior error integral is consequently at most \begin{equation}\label{eq:n:5.4}
C_fA_dt^\beta R^{1-\beta}.
\end{equation} For \(d>2\), \eqref{eq:n:3.1} bounds the integral in \eqref{eq:n:5.2} by the same order \(C_{d,f}t^\beta R^{1-\beta}\). For \(d=2\), \eqref{eq:n:3.3} instead gives \begin{equation}\label{eq:n:5.5}
\frac{C_{d,f}t^2}{R}
\left[1+\log_+\left(\frac{R^2}{t}\right)\right].
\end{equation} Both tend to zero. Thus \(\|E_R\|_1\to0\).

Use \eqref{eq:n:3.5} for \(f_R\). All of \(\theta_Rf\), \(\theta_RR_t^\mu[f]\), and the positive measures increase in the required monotone-convergence arguments. Equations \eqref{eq:n:5.1}--\eqref{eq:n:5.5} prove the extended identity \begin{equation}\label{eq:n:5.6}
\boxed{\quad
\int f\,d\nu_t[\mu]
=\int f\,d\mu+\frac1t\int R_t^\mu[f](x)\,dx.
\quad}
\end{equation} At this stage the nonnegative integrals may be infinite. There is no subtraction of two infinite integrals.

\subsection{One point source controls every convex Lipschitz remainder}\label{sec:n6}

Set \(\kappa_t=\nu_t[\delta_0]\). This law is rotationally invariant. For \(f(x)=|x|\) and \(a=t/s_d\), direct calculation gives \[
R_t^{\delta_0}[f](x)=2(a|x|^{1-d}-|x|)_+.
\] Its support is the ball of radius \(a^{1/d}\). Equation \eqref{eq:n:5.6} and polar integration yield \begin{equation}\label{eq:n:6.1}
\boxed{\quad
\int|z|\,\kappa_t(dz)
=\frac{2d}{d+1}\left(\frac t{s_d}\right)^{1/d}.
\quad}
\end{equation} In particular, \(\kappa_t\in\mathcal P_1\), and rotational invariance gives barycentre zero. This derives the first-moment fact needed below directly from the extended identity.

For a nonnegative convex \(L\)-Lipschitz test and any \(y\), translation covariance and \eqref{eq:n:5.6} now imply \begin{equation}\label{eq:n:6.2}
\int R_t^{\delta_y}[f](x)\,dx
=t\left[\int f(y+z)\,\kappa_t(dz)-f(y)\right]
\le tL\int|z|\,\kappa_t(dz).
\end{equation} At a differentiability point of \(f\), the function \[
h\longmapsto f(x-h)-f(x)+\nabla f(x)\cdot h
\] is nonnegative and convex. Since \(g_\mu(x)=\int K_d(x-y)\,\mu(dy)\), Jensen's inequality and Tonelli's theorem give \begin{equation}\label{eq:n:6.3}
0\le\int R_t^\mu[f]\,dx
\le\int\mu(dy)\int R_t^{\delta_y}[f]\,dx
\le tL\int|z|\,\kappa_t(dz).
\end{equation} Thus the remainder in \eqref{eq:n:5.6} is finite for \textbf{every} probability source. If merely \(\mu(f)<\infty\), without a full first moment, then \begin{equation}\label{eq:n:6.4}
\boxed{\quad
0\le\nu_t[\mu](f)-\mu(f)
\le\frac{2d}{d+1}\left(\frac t{s_d}\right)^{1/d}L.
\quad}
\end{equation} The constant is sharp, with equality for \(\mu=\delta_0\) and \(f=L|x|\).

For \(\mu\in\mathcal P_1\), applying \eqref{eq:n:5.6} to \(|x|\) first gives \(\nu_t[\mu]\in\mathcal P_1\). The cutoff argument then also applies to every convex Lipschitz test of either sign, by dominated convergence on the measure integrals. Affine tests have zero remainder, so all output laws have the barycentre of \(\mu\).

For an arbitrary probability source and a convex Lipschitz function of either sign, subtract an affine supporting function. The resulting function is nonnegative and has the same remainder, so that remainder is finite. Jensen's inequality applied to the original function, together with the point-source identity, then gives the bound with its original Lipschitz constant \(L\). This proves the compensated form of Theorem~\ref{thm:main}(iii).

\subsection{All nonnegative convex comparisons and arbitrary mixtures}\label{sec:n7}

For fixed \(x\), the function \(t\mapsto R_t^\mu[f](x)\) is convex, nonnegative, and zero at zero. Its quotient by \(t\) is increasing. Equation \eqref{eq:n:5.6} gives \begin{equation}\label{eq:n:7.1}
\mu(f)\le\nu_s[\mu](f)\le\nu_t[\mu](f),
\qquad 0\le s\le t,
\end{equation} where \(\nu_0[\mu]=\mu\). Equation \eqref{eq:n:6.3}, with its point-source identity, gives \begin{equation}\label{eq:n:7.2}
\nu_t[\mu](f)\le(\mu*\kappa_t)(f).
\end{equation}

Let \(\alpha\mapsto\mu_\alpha\) be a measurable probability kernel on a probability parameter space \((A,\pi)\), and set \(\bar\mu=\int\mu_\alpha\,\pi(d\alpha)\). Absolute integrability of the kernel at almost every spatial point gives \[
g_{\bar\mu}(x)=\int g_{\mu_\alpha}(x)\,\pi(d\alpha).
\] The same displacement Jensen inequality therefore proves \begin{equation}\label{eq:n:7.3}
\boxed{\quad
\nu_t[\bar\mu](f)
\le\int\nu_t[\mu_\alpha](f)\,\pi(d\alpha).
\quad}
\end{equation} There is no integrability condition on source first moments. Measurability of the output kernel follows either from the weak continuity proved in Section~\ref{sec:n9}, or directly by applying Tonelli to nonnegative compact target tests in the defining pushforward formula. All uses of Tonelli here concern nonnegative remainders; source expectations are added in the extended sense.

Every nonnegative lower semicontinuous convex function is the increasing limit of finite nonnegative maxima of affine minorants. Those approximants are convex and globally Lipschitz. Monotone convergence therefore extends \eqref{eq:n:7.1}--\eqref{eq:n:7.3} to every such function, including extended-valued convex functions. Consequently, for every probability source and every nonnegative lower semicontinuous convex \(f\), \begin{equation}\label{eq:n:7.4}
\boxed{\quad
\mu(f)\le\nu_s[\mu](f)\le\nu_t[\mu](f)
\le(\mu*\kappa_t)(f),\qquad0\le s\le t.
\quad}
\end{equation} On \(\mathcal P_1\), subtracting an affine lower support extends this to the usual convex order. The optimality of the convolution law is preserved: a law \(\lambda\in\mathcal P_1\) can replace \(\kappa_t\) for all \(\mathcal P_1\) sources precisely when \(\kappa_t\le_{\rm cx}\lambda\). Necessity uses \(\delta_0\), and sufficiency uses preservation of convex order under convolution.

\subsection{A joint inequality in the source and inverse time}\label{sec:n8}

The same remainder gives a stronger mixture statement. Let \(\lambda_i\ge0\), \(\sum_i\lambda_i=1\), let \(t_i>0\), and define \[
\mu_* =\sum_i\lambda_i\mu_i,
\qquad
t_* =\left(\sum_i\frac{\lambda_i}{t_i}\right)^{-1}.
\] Then, for every nonnegative lower semicontinuous convex test, \begin{equation}\label{eq:n:8.1}
\boxed{\quad
\nu_{t_*}[\mu_*](f)
\le\sum_i\lambda_i\nu_{t_i}[\mu_i](f)
\le\sum_i\lambda_i(\mu_i*\kappa_{t_i})(f).
\quad}
\end{equation}

To prove the first inequality for Lipschitz \(f\), write \(\tau_i=1/t_i\) and \[
\mathcal R_x(v)=f(x-v)-f(x)+\nabla f(x)\cdot v.
\] The perspective \((v,\tau)\mapsto\tau\mathcal R_x(v/\tau)\) is jointly convex for \(\tau>0\). Therefore \begin{equation}\label{eq:n:8.2}
\tau_*\mathcal R_x\left(\frac{\sum_i\lambda_i g_{\mu_i}(x)}{\tau_*}\right)
\le\sum_i\lambda_i\tau_i\mathcal R_x\left(\frac{g_{\mu_i}(x)}{\tau_i}\right),
\quad \tau_*=\sum_i\lambda_i\tau_i.
\end{equation} Integrating \eqref{eq:n:8.2} and adding the linear source expectation proves \eqref{eq:n:8.1} through \eqref{eq:n:5.6}. Increasing approximation gives all stated convex tests. The second inequality is \eqref{eq:n:7.2} componentwise.

The proof also gives arbitrary probability mixtures with measurable \(t_\alpha>0\), provided \[
0<\int t_\alpha^{-1}\,\pi(d\alpha)<\infty.
\] No source-moment assumption or upper bound on the times is required; the right side is allowed to be infinite. Measurability follows from the joint weak continuity in Section~\ref{sec:n9}.

Taking all sources equal shows that \[
\tau\longmapsto\nu_{1/\tau}[\mu](f)
\] is convex on \((0,\infty)\), in the extended sense. Taking all times equal recovers source Jensen. Equation \eqref{eq:n:8.1} permits different component times and gives convolution bounds with component-dependent scales.

For example, whenever each component has a valid convex Lipschitz gap bound \(c_i t_i^{1/d}\), minimizing \(\sum_i\lambda_i c_i t_i^{1/d}\) subject to \(\sum_i\lambda_i/t_i=1/t\) gives \begin{equation}\label{eq:n:8.3}
t^{1/d}\left(\sum_i\lambda_i c_i^{d/(d+1)}\right)^{(d+1)/d}.
\end{equation} For positive \(c_i\), the optimizer satisfies \(t_i^{-1}\propto c_i^{d/(d+1)}\); zero coefficients are obtained by a limiting argument. This is a consequence of the joint inequality whenever such component-specific estimates are available.

\section{Weak continuity and the universal scaling limit}\label{sec:continuity}

\subsection{Joint weak continuity and universal scaling}\label{sec:n9}

At positive times, \eqref{eq:n:1.4} and the mass formula imply \begin{equation}\label{eq:n:9.1}
\nu_{t_j}[\mu_j]\Rightarrow\nu_t[\mu]
\quad\hbox{if }t_j\to t>0\hbox{ and }\mu_j\Rightarrow\mu.
\end{equation} Indeed, vague convergence of probability measures to a probability is weak convergence.

At zero, fix \(h\in C_c^2\). Equation \eqref{eq:n:3.5} gives \begin{equation}\label{eq:n:9.2}
\nu_t[\mu](h)-\mu(h)=\frac1t\int R_t^\mu[h](x)\,dx.
\end{equation} For \(d>2\), the global bound \[
|R_t^\mu[h]|\le
\min\left(\tfrac12\|D^2h\|_\infty t^2|g_\mu|^2,
2\operatorname{Lip}(h)t|g_\mu|\right)
\] and \eqref{eq:n:3.1} bound the right side of \eqref{eq:n:9.2} by \(C_{d,h}t^{\beta-1}\), uniformly in the source. In the plane, apply \eqref{eq:n:3.3} on a fixed ball containing the support with a surrounding margin. Outside it, a nonzero composition term requires \(|g_\mu|>c_h/t\). The combined bound is \begin{equation}\label{eq:n:9.3}
|\nu_t[\mu](h)-\mu(h)|
\le C_h t[1+\log_+(1/t)],\qquad0<t\le1.
\end{equation} Both bounds tend to zero uniformly in \(\mu\). Thus \(t_j\to0\) and \(\mu_j\Rightarrow\mu\) imply vague, hence weak, convergence to \(\mu\). This proves joint weak continuity on the whole stated domain.

For \(D_r(x)=rx\), homogeneity and a change of variables in \eqref{eq:n:4.5} yield \begin{equation}\label{eq:n:9.4}
\nu_t[(D_r)_\#\mu]=(D_r)_\#\nu_{t/r^d}[\mu].
\end{equation} Consequently \begin{equation}\label{eq:n:9.5}
(D_{t^{-1/d}})_\#\nu_t[\mu]
=\nu_1[(D_{t^{-1/d}})_\#\mu].
\end{equation} Every probability satisfies \((D_r)_\#\mu\Rightarrow\delta_0\) as \(r\downarrow0\), by dominated convergence against bounded continuous tests. Joint weak continuity therefore proves \begin{equation}\label{eq:n:9.6}
\boxed{\quad
(D_{t^{-1/d}})_\#\nu_t[\mu]\Rightarrow\kappa_1
\quad(t\to\infty)
\quad\hbox{for every }\mu\in\mathcal P(\mathbb R^d).
\quad}
\end{equation}

\section{The point-source law}\label{sec:kernel}

\subsection{The point-source kernel in every dimension}\label{sec:radial-kernel}

Put \(a=t/s_d\). The point-source map is \[
T_t(x)=\left(1-\frac a{|x|^d}\right)x.
\] Its radial function \(h(r)=r-ar^{1-d}\) is strictly increasing from \(-\infty\) to \(+\infty\), since \[
h'(r)=1+(d-1)ar^{-d}>0.
\] For \(R>0\), let \(r_+(R),r_-(R)>0\) be the unique solutions of \[
h(r_+)=R,\qquad h(r_-)=-R.
\] The inverse image of the ball \(B_R\) is the annulus \(r_-<|x|<r_+\). Hence \begin{equation}\label{eq:e:1.1}
\boxed{\quad
\kappa_t(B_R)=\frac{r_+(R)^d-r_-(R)^d-R^d}{da}.
\quad}
\end{equation} This gives a one-dimensional description of the universal kernel. It is rotationally invariant, has mean zero, and satisfies \[
\kappa_t=(x\mapsto t^{1/d}x)_\#\kappa_1.
\]

The large-radius expansions are \[
r_+^d=R^d+da-\frac{d(d-1)}2a^2R^{-d}+O(R^{-2d}),
\] and \[
r_-^d=a^{d/(d-1)}R^{-d/(d-1)}(1+o(1)).
\] Consequently, for \(d>2\), \begin{equation}\label{eq:e:1.2}
\kappa_t(\mathbb R^d\setminus B_R)
\sim \frac1d a^{1/(d-1)}R^{-d/(d-1)}.
\end{equation} For \(d=2\), the two contributions have the same order and their sum is \begin{equation}\label{eq:e:1.3}
\kappa_t(\mathbb R^2\setminus B_R)\sim aR^{-2}.
\end{equation} Thus \begin{equation}\label{eq:e:1.4}
\int |x|^q\,\kappa_t(dx)<\infty
\quad\Longleftrightarrow\quad
0\le q<\frac d{d-1}.
\end{equation} The endpoint moment diverges.

\subsection{Closed form in the plane}\label{sec:planar-kernel}

For \(d=2\), \(a=t/(2\pi)\), and \[
r_\pm(R)=\frac{\sqrt{R^2+4a}\pm R}{2}.
\] Thus \begin{equation}\label{eq:e:3.1}
\boxed{\quad
\kappa_t(B_R)
=\frac{R\sqrt{R^2+4a}-R^2}{2a}.
\quad}
\end{equation} The radial survival function is \begin{equation}\label{eq:e:3.2}
1-\kappa_t(B_R)
=\frac{(\sqrt{R^2+4a}-R)^2}{4a}.
\end{equation} The probability density with respect to planar Lebesgue measure, for \(y\ne0\), is \begin{equation}\label{eq:e:3.3}
\boxed{\quad
\frac1{2\pi a}
\left(\frac{|y|^2+2a}{|y|\sqrt{|y|^2+4a}}-1\right).
\quad}
\end{equation} There is no atom at zero. This density integrates to one; its first radial moment is \(4\sqrt a/3\), and its second moment is infinite. The unnormalized first term in parentheses is the familiar point-lens total magnification formula. The use here is as the optimal universal convolution bound for the excess transform.

\section{Point-source moments and sharp moment increments}\label{sec:moments}

\subsection{Moments of the universal law}\label{sec:gamma}

For \(1\le q<\beta\), define \begin{equation}\label{eq:m:2.1}
C_{d,q}=\frac{\Gamma(q+1)}d
\left[
\frac{\Gamma(1-q+q/d)}{\Gamma(2+q/d)}
+\frac{\Gamma(-1-q/d)}{\Gamma(q-q/d)}
\right].
\end{equation} Both displayed summands are positive. Equivalently, with \(b=q/d\) and \(\alpha=q-q/d\), \begin{equation}\label{eq:m:2.2}
C_{d,q}=
\frac{\Gamma(q+1)\Gamma(1-\alpha)}{d\Gamma(2+b)}
\left(1+\frac{\sin(\pi\alpha)}{\sin(\pi b)}\right).
\end{equation} Then \begin{equation}\label{eq:m:2.3}
\boxed{\displaystyle
\int |y|^q\,\kappa_t(dy)
=C_{d,q}\left(\frac t{s_d}\right)^{q/d}.}
\end{equation} For \(q=1\), this reduces to \(C_{d,1}=2d/(d+1)\). In the plane, \begin{equation}\label{eq:m:2.4}
C_{2,q}=\frac{\Gamma(q+1)\Gamma(1-q/2)}{\Gamma(2+q/2)}.
\end{equation}

\subsubsection{Proof of the integral}\label{proof-of-the-integral}

The convex-remainder identity applies directly to Lipschitz convex tests. For \(1\le q<\beta\), apply it first to the convex Lipschitz approximants \[
f_R(x)=\begin{cases}
|x|^q,&|x|\le R,\\
qR^{q-1}|x|-(q-1)R^q,&|x|>R.
\end{cases}
\] They increase to \(|x|^q\). For \(S>R\), the difference \(f_S-f_R\) is convex: as a radial function it is zero up to radius \(R\), has nonnegative increasing radial derivative between \(R\) and \(S\), and has constant nonnegative radial derivative beyond \(S\). Therefore its convex remainder is nonnegative, so the remainders of \(f_R\) increase. The same conclusion for \(q=1\) is immediate. Thus the identity holds for \(|x|^q\).

Put \(a=t/s_d\). Polar coordinates give \begin{equation}\label{eq:m:2.5}
t\int |y|^q\,\kappa_t(dy)
=s_d\int_0^\infty
\left[|r-ar^{1-d}|^q-r^q+qa r^{q-d}\right]r^{d-1}\,dr.
\end{equation} The substitution \(u=r^d/a\) yields \[
\int |y|^q\,\kappa_t(dy)
=\frac{a^{q/d}}d I_{d,q},
\] where \begin{equation}\label{eq:m:2.6}
I_{d,q}=\int_0^\infty
\left[|u-1|^q u^{-\alpha}-u^b+q u^{b-1}\right]du.
\end{equation} On \((0,1)\), the integral is \begin{equation}\label{eq:m:2.7}
B(1-\alpha,q+1)-\frac1{b+1}+\frac qb.
\end{equation} In the remaining integral substitute \(v=1/u\). It becomes \begin{equation}\label{eq:m:2.8}
\int_0^1[(1-v)^q-1+qv]v^{-b-2}\,dv.
\end{equation} Twice integrating by parts gives, initially for \(q>1\), \begin{equation}\label{eq:m:2.9}
\begin{aligned}
\eqref{eq:m:2.8}
&=\frac1{b+1}-\frac qb
+\frac{q(q-1)}{b(b+1)}B(1-b,q-1)\\
&=\frac1{b+1}-\frac qb+B(-b-1,q+1).
\end{aligned}
\end{equation} The boundary terms at zero vanish because \(b<1\); the terms at one have the indicated finite values. For \(q=1\), \eqref{eq:m:2.8} vanishes and the right side of \eqref{eq:m:2.9} does too. Here the beta function with a negative first argument denotes its gamma-function expression; the first line of \eqref{eq:m:2.9} uses only a convergent ordinary beta integral. Adding \eqref{eq:m:2.7} and \eqref{eq:m:2.9} proves \eqref{eq:m:2.1} and \eqref{eq:m:2.3} throughout \(1\le q<\beta\). Formula \eqref{eq:m:2.2} follows from Euler's reflection identity.

The point-source formula \[
C_{d,q}=\frac{\Gamma(q+1)}d
\left[
\frac{\Gamma(1-q+q/d)}{\Gamma(2+q/d)}
+\frac{\Gamma(-1-q/d)}{\Gamma(q-q/d)}
\right]
\] extends to every \(0<q<\beta\), and \begin{equation}\label{eq:n:18.11}
\int|x|^q\,\kappa_t(dx)
=C_{d,q}\left(\frac t{s_d}\right)^{q/d}.
\end{equation} Both sides are holomorphic in the connected strip \(0<\operatorname{Re}q<\beta\). For the Mellin integral, compact substrips are dominated near infinity by a slightly higher finite moment, and near zero by a slightly smaller positive power; the same bounds handle logarithmic derivatives. The gamma expression has no poles in this strip. Since the formulas agree on \(1<q<\beta\) by the calculation above, the identity theorem proves \eqref{eq:n:18.11}. This continuation concerns the point-source moment. The additive convex moment inequality below has the hypothesis \(q\ge1\).

\subsection{A sharp additive moment inequality}\label{sec:sharp-moments}

Let \(1\le q<\beta\), let \(\mu\in\mathcal P_q(\mathbb R^d)\), and let \(a\in\mathbb R^d\). Then \begin{equation}\label{eq:m:3.1}
\boxed{\displaystyle
0\le
\int |x-a|^q\,\nu_t[\mu](dx)
-\int |x-a|^q\,\mu(dx)
\le C_{d,q}\left(\frac t{s_d}\right)^{q/d}.}
\end{equation} The upper bound is attained by \(\mu=\delta_a\), so its constant is optimal for each \(d,q,t\). For every nonzero linear map \(B:\mathbb R^d\to\mathcal H\) into a real Hilbert space, the sharper direction-sensitive version is \begin{equation}\label{eq:m:3.2}
\boxed{\displaystyle
0\le
\int \|B(x-a)\|^q\,\nu_t[\mu](dx)
-\int \|B(x-a)\|^q\,\mu(dx)
\le C_{d,q}\left(\frac t{s_d}\right)^{q/d}
\int_{S^{d-1}}\|B\theta\|^q\,d\bar\sigma(\theta),}
\end{equation} where \(\bar\sigma\) is uniform probability on the sphere. Equality again holds for the point source at the centre.

To prove these bounds, let \(X\sim\mu\) and \(Z\sim\kappa_t\) independently. The lower bounds follow from convex order. Since \(q\le2\), concavity of \(r\mapsto r^{q/2}\) and the parallelogram identity give \begin{equation}\label{eq:m:3.3}
\frac{\|u+v\|^q+\|u-v\|^q}2
\le(\|u\|^2+\|v\|^2)^{q/2}
\le\|u\|^q+\|v\|^q.
\end{equation} The law of \(Z\) is symmetric. Apply \eqref{eq:m:3.3}, condition on \(X\), and use the upper convex-order comparison in \eqref{eq:n:7.4}. The radial and angular variables of \(Z\) are independent, so \eqref{eq:m:2.3} then proves \eqref{eq:m:3.2}, including \eqref{eq:m:3.1} as \(B=I\).

\section{Smooth-test estimates and finite transport}\label{sec:transport}

\subsection{Uniform bounded smooth-test estimates in dimension at least three}\label{sec:n10}

Let \(d\ge3\), let \(f\in C_b^{1,1}(\mathbb R^d)\), and suppose \[
\operatorname{Lip}(f)\le L,
\qquad \operatorname{Lip}(\nabla f)\le H.
\] For \(b,H>0\), put \[
\phi_{b,H}(r)=\int_0^r\min(Hu,b)\,du
=\begin{cases}
Hr^2/2,&r\le b/H,\\
br-b^2/(2H),&r>b/H.
\end{cases}
\] The fundamental theorem of calculus gives \begin{equation}\label{eq:n:10.1}
|f(x-h)-f(x)+\nabla f(x)\cdot h|
\le\phi_{2L,H}(|h|).
\end{equation} The function \(h\mapsto\phi_{2L,H}(|h|)\) is convex. Jensen and Tonelli therefore give \begin{equation}\label{eq:n:10.2}
\int|R_t^\mu[f]|\,dx
\le\int\phi_{2L,H}(t|K_d(x)|)\,dx.
\end{equation} The integral is finite because \(1<\beta<2\). Its value follows from \[
|\{x:t|K_d(x)|>u\}|=\frac{s_d}d
\left(\frac t{s_du}\right)^\beta.
\] Layer-cake integration gives \begin{equation}\label{eq:n:10.3}
\frac1t\int\phi_{2L,H}(t|K_d|)\,dx
=\frac{(d-1)^2}{d(d-2)}
\left(\frac t{s_d}\right)^{1/(d-1)}
H^{1/(d-1)}(2L)^{(d-2)/(d-1)}.
\end{equation}

The cutoff product proof in Section~\ref{sec:n5} applies to a bounded Lipschitz function of either sign. The error estimates \eqref{eq:n:5.2}--\eqref{eq:n:5.5} remain valid. Since \eqref{eq:n:10.2} gives absolute integrability of its remainder, dominated convergence now proves the identity \begin{equation}\label{eq:n:10.4}
\nu_t[\mu](f)-\mu(f)=\frac1t\int R_t^\mu[f]\,dx.
\end{equation} Hence \begin{equation}\label{eq:n:10.5}
\boxed{\quad
|\nu_t[\mu](f)-\mu(f)|
\le\frac{(d-1)^2}{d(d-2)}
\left(\frac t{s_d}\right)^{1/(d-1)}
H^{1/(d-1)}(2L)^{(d-2)/(d-1)}.
\quad}
\end{equation} Zero values of \(L\) or \(H\) are understood by continuity; a bounded affine function is constant.

The time exponent cannot be improved uniformly even for a fixed smooth bounded test. For a point source, the radial formula in Section~\ref{sec:kernel} gives, for fixed \(R>0\), \begin{equation}\label{eq:n:10.6}
\kappa_t\{|x|>R\}\sim
\frac1d\left(\frac t{s_d}\right)^{1/(d-1)}R^{-\beta}
\quad(t\downarrow0).
\end{equation} Choose a nonnegative smooth function which vanishes near zero and is bounded below on a fixed annulus. The probability of a narrower annulus, obtained by subtracting two instances of \eqref{eq:n:10.6}, is a positive constant times \(t^{1/(d-1)}\). This gives the matching lower order. The numerical constant in \eqref{eq:n:10.5} is an explicit bound; sharpness of that constant is not claimed.

If \(g_\mu\in L^2\), \eqref{eq:n:10.4} instead gives the stronger energy estimate \begin{equation}\label{eq:n:10.7}
|\nu_t[\mu](f)-\mu(f)|\le\frac{Ht}{2}\int|g_\mu|^2dx.
\end{equation} For \(f\in C_b^2\) with bounded Hessian, dominated convergence also gives \begin{equation}\label{eq:n:10.8}
\lim_{t\downarrow0}\frac{\nu_t[\mu](f)-\mu(f)}t
=\frac12\int g_\mu(x)^TD^2f(x)g_\mu(x)\,dx.
\end{equation} The energy assumption concerns the field; no source moment is used in these bounded-test statements.

\subsection{A transport estimate from \(L^1\) field stability}\label{sec:n11}

For any probabilities \(\mu,\eta\) with \(g_\mu-g_\eta\in L^1\), \begin{equation}\label{eq:n:11.1}
\boxed{\quad
W_1(\nu_t[\mu],\nu_t[\eta])
\le\|g_\mu-g_\eta\|_{L^1},\qquad t>0.
\quad}
\end{equation} For a compactly supported Lipschitz test, the defining pushforward identities give \begin{equation}\label{eq:n:11.2}
\begin{split}
\left|\int f\,d(\nu_t[\mu]-\nu_t[\eta])\right|
&=\frac1t\left|\int[f(T_t^\mu x)-f(T_t^\eta x)]\,dx\right|\\
&\le\operatorname{Lip}(f)\|g_\mu-g_\eta\|_1.
\end{split}
\end{equation} For a bounded Lipschitz test, apply this to \(\theta_Rf\). Its Lipschitz constant is at most \(\operatorname{Lip}(f)+C\|f\|_\infty/R\), and the measure integrals converge by dominated convergence. Thus \eqref{eq:n:11.2} holds for all bounded Lipschitz tests.

For completeness, the bounded Lipschitz dual gives the extended cost asserted here. Set \(c_N(x,y)=\min(|x-y|,N)\). This is a bounded metric. Its Kantorovich dual consists of functions which are Euclidean 1-Lipschitz and have oscillation at most \(N\), so \eqref{eq:n:11.2} bounds the minimum \(c_N\)-cost uniformly. Take almost optimal couplings as \(N\to\infty\). Couplings of fixed probability marginals form a tight weakly compact family. A weak limit has cost at most the same bound for each fixed \(c_R\), by continuity and boundedness of \(c_R\). Monotone convergence in \(R\) bounds its Euclidean cost. This proves \eqref{eq:n:11.1} without assuming either first moment is finite.

\subsection{Uniform transport in every dimension by smoothing the source}\label{sec:n12}

Let \(\zeta_\rho\) be uniform probability on \(B_\rho\), and set \[
\mu_\rho=\mu*\zeta_\rho,
\qquad k_\rho=K_d*\zeta_\rho,
\qquad g=K_d*\mu_\rho=k_\rho*\mu.
\] Rotational symmetry and the divergence equation give the ball field \begin{equation}\label{eq:n:12.1}
k_\rho(x)=
\begin{cases}
x/(s_d\rho^d),&|x|\le\rho,\\
K_d(x),&|x|>\rho.
\end{cases}
\end{equation} In particular, \begin{equation}\label{eq:n:12.2}
\|K_d-k_\rho\|_1=\frac d{d+1}\rho,
\qquad
\|Dk_\rho\|_\infty=\frac{d-1}{s_d\rho^d}.
\end{equation} The derivative norm is the matrix operator norm. The first identity follows by radial integration of \((1-(r/\rho)^d)/(s_dr^{d-1})\) on \(0<r<\rho\).

Young's inequality and \eqref{eq:n:11.1} imply \begin{equation}\label{eq:n:12.3}
W_1(\nu_t[\mu],\nu_t[\mu_\rho])\le\frac d{d+1}\rho.
\end{equation} The independent convolution coupling also gives \begin{equation}\label{eq:n:12.4}
W_1(\mu_\rho,\mu)\le\frac d{d+1}\rho.
\end{equation} Both statements hold for arbitrary sources, including those with infinite first moments.

It remains to compare \(\nu_t[\mu_\rho]\) with \(\mu_\rho\). The following calculation applies to a bounded Lipschitz vector field \(g\) with \[
\operatorname{div}g=\mu_\rho,
\qquad g\in L^p,\quad Dg\in L^q,
\qquad 1/p+1/q=1,
\] provided \begin{equation}\label{eq:n:12.5}
t\|Dg\|_\infty\le\frac1{2d}.
\end{equation} For \(0\le u\le t\), the map \(S_u=\operatorname{Id}-ug\) is a global bi-Lipschitz homeomorphism. The inverse exists by contraction, and the Jacobian \(J_u=\det(I-uDg)\) satisfies, almost everywhere, \begin{equation}\label{eq:n:12.6}
\tfrac12\le J_u\le2,
\qquad |J_u-1|\le2du|Dg|.
\end{equation} For the ball-smoothed field, \(Dg\) is symmetric; its eigenvalues lie in the required interval. The determinant bounds also follow directly from the operator norm bound.

The vector measure \((S_u)_\#(g\,dx)\) has density \(g(S_u^{-1}y)/J_u(S_u^{-1}y)\). Pulling the difference back to \(x\) gives \begin{equation}\label{eq:n:12.7}
\begin{split}
\|g-(S_u)_\#g\|_1
&=\int|J_u(x)g(S_ux)-g(x)|\,dx\\
&\le2\int|g(S_ux)-g(x)|\,dx
+2du\int|g(x)||Dg(x)|\,dx.
\end{split}
\end{equation} Here and below the pushforward of the vector field means the pushforward vector measure, with this density.

Along the segment from \(x\) to \(S_ux\), the fundamental theorem of calculus and Hölder's inequality give \begin{equation}\label{eq:n:12.8}
\begin{split}
\int|g(S_ux)-g(x)|\,dx
&\le u\int_0^1\int|g(x)|\,|Dg(S_{vu}x)|\,dx\,dv\\
&\le u2^{1/q}\|g\|_p\|Dg\|_q.
\end{split}
\end{equation} The last step uses the lower Jacobian bound in \eqref{eq:n:12.6}. These formulas hold for Lipschitz fields. For each fixed segment parameter, the intermediate map is bi-Lipschitz, so it pulls the null set of nondifferentiability back to a null set. Fubini's theorem gives the chain rule for almost every pair consisting of a spatial point and a segment parameter. Absolute continuity along the segments and the bi-Lipschitz change-of-variables formula then give the displayed estimates. They can alternatively be obtained by smooth convolution followed by convergence in the displayed norms.

Combining \eqref{eq:n:12.7}--\eqref{eq:n:12.8}, \begin{equation}\label{eq:n:12.9}
\|g-(S_u)_\#g\|_1
\le(2d+2^{1+1/q})u\|g\|_p\|Dg\|_q.
\end{equation} Differentiating the pushforward against a compact smooth test gives \[
\frac d{du}(S_u)_\#dx
=\operatorname{div}((S_u)_\#g).
\] Integrate from zero to \(t\), use \eqref{eq:n:4.5}, and subtract \(\operatorname{div}g=\mu_\rho\). The resulting signed measure satisfies \begin{equation}\label{eq:n:12.10}
\nu_t[\mu_\rho]-\mu_\rho
=\operatorname{div}F,
\qquad
F=\frac1t\int_0^t[(S_u)_\#g-g]\,du.
\end{equation} The difference in brackets is \(L^1\) by \eqref{eq:n:12.9}, so this Bochner integral is an \(L^1\) field. Testing its divergence against compact Lipschitz functions and then using the bounded-test dual argument in Section~\ref{sec:n11} gives \begin{equation}\label{eq:n:12.11}
W_1(\nu_t[\mu_\rho],\mu_\rho)
\le\|F\|_1
\le(d+2^{1/q})t\|g\|_p\|Dg\|_q.
\end{equation}

Take \(p=3\), \(q=3/2\), which works in every dimension \(d\ge2\). Direct integration of \eqref{eq:n:12.1} gives \begin{equation}\label{eq:n:12.12}
\|k_\rho\|_3^3
=s_d^{-2}\rho^{3-2d}
\left(\frac1{d+3}+\frac1{2d-3}\right),
\end{equation} and \begin{equation}\label{eq:n:12.13}
\|Dk_\rho\|_{3/2}^{3/2}
=s_d^{-1/2}\rho^{-d/2}
\frac{1+2(d-1)^{3/2}}d.
\end{equation} Young's inequality bounds the corresponding norms of \(g=k_\rho*\mu\) by these kernel norms. Define \begin{equation}\label{eq:n:12.14}
\mathfrak b_d=\left(\frac1{d+3}+\frac1{2d-3}\right)^{1/3}
\left(\frac{1+2(d-1)^{3/2}}d\right)^{2/3}.
\end{equation} Then \begin{equation}\label{eq:n:12.15}
\|g\|_3\|Dg\|_{3/2}\le\frac{\mathfrak b_d}{s_d}\rho^{1-d}.
\end{equation} Equations \eqref{eq:n:12.3}, \eqref{eq:n:12.4}, and \eqref{eq:n:12.11} now prove the explicit family of bounds \begin{equation}\label{eq:n:12.16}
\boxed{\quad
W_1(\nu_t[\mu],\mu)
\le\frac{2d}{d+1}\rho
+\frac{(d+2^{2/3})\mathfrak b_d}{s_d}t\rho^{1-d},
\quad
\rho^d\ge\frac{2d(d-1)t}{s_d}.
\quad}
\end{equation} The triangle inequality used here holds for the extended transport cost by the gluing lemma.

For example, put \begin{equation}\label{eq:n:12.17}
R_d=\left(\frac{2d(d-1)}{s_d}\right)^{1/d},
\qquad
C_d^{\mathrm{ball}}=\frac{2d}{d+1}R_d
+\frac{(d+2^{2/3})\mathfrak b_d}{s_d}R_d^{1-d}.
\end{equation} Then \begin{equation}\label{eq:n:12.18}
\boxed{\quad
W_1(\nu_t[\mu],\mu)\le C_d^{\mathrm{ball}}t^{1/d}
\quad\hbox{for every }d\ge2,\ t\ge0,\ \mu\in\mathcal P(\mathbb R^d).
\quad}
\end{equation} One can minimize \eqref{eq:n:12.16} over its admissible radii to improve this explicit constant. In the plane, the displayed choice gives approximately \(2.06\sqrt t\). The exponent \(1/d\) is optimal because \begin{equation}\label{eq:n:12.19}
W_1(\kappa_t,\delta_0)=\int|z|\,\kappa_t(dz)
=\frac{2d}{d+1}\left(\frac t{s_d}\right)^{1/d}.
\end{equation} 

\subsection{A smaller explicit transport constant in dimension at least three}\label{sec:n13}

For \(d\ge3\), smoothing the test in \eqref{eq:n:10.5} gives another constant. Let \(f\) be bounded and \(L\)-Lipschitz, and convolve it with uniform probability on \(B_\varepsilon\). Write the result as \(f_\varepsilon\). Define \[
m_d=\frac d{d+1},
\qquad
b_d=\frac{d\,\Gamma(d/2)}{\sqrt\pi\,\Gamma((d+1)/2)}.
\] Then \begin{equation}\label{eq:n:13.1}
\|f_\varepsilon-f\|_\infty\le m_dL\varepsilon,
\quad
\operatorname{Lip}(f_\varepsilon)\le L,
\quad
\operatorname{Lip}(\nabla f_\varepsilon)\le b_dL/\varepsilon.
\end{equation} For the last bound, differentiate the ball convolution in the distributional sense. For unit vectors \(v,w\), the second directional derivative is a boundary integral of \(\partial_v f\), weighted by \(w\cdot\theta\). Its absolute value is at most \[
\frac{dL}{\varepsilon}\int_{S^{d-1}}|w\cdot\theta|\,d\bar\sigma(\theta)
=\frac{b_dL}{\varepsilon}.
\] The resulting weak Hessian bound gives a \(C^{1,1}\) representative.

Use \eqref{eq:n:10.5} with \eqref{eq:n:13.1}, add the two uniform approximation errors, and minimize over \(\varepsilon>0\). The result is \begin{equation}\label{eq:n:13.2}
\boxed{\quad
W_1(\nu_t[\mu],\mu)\le C_d^{\mathrm{test}}t^{1/d},
\qquad
(C_d^{\mathrm{test}})^d
=\frac{2^{d-1}d\,m_db_d}{s_d}
\left(\frac{d-1}{d-2}\right)^{d-1}.
\quad}
\end{equation} The bounded Lipschitz dual argument in Section~\ref{sec:n11} again gives this for arbitrary probabilities. Thus the minimum of the constants in \eqref{eq:n:12.18} and \eqref{eq:n:13.2} is available when \(d\ge3\). For \(d=3\), the latter is approximately \(1.626\), while the point-source lower constant is approximately \(0.645\). These constants are explicit estimates, and the lower example establishes the optimal time exponent.

\subsection{Bounds for the optimal constant}\label{sec:optimal-transport}

Let
\[
C_d^{\mathrm{opt}}
=\sup_{\mu\in\mathcal P(\mathbb R^d),\ t>0}
t^{-1/d}W_1(\nu_t[\mu],\mu).
\]
By scaling the supremum may be taken over \(t=1\). The first moment of the point-source law and the two constructions above give
\[
\frac{2d}{d+1}s_d^{-1/d}
\le C_d^{\mathrm{opt}}\le C_d^{\mathrm{ball}},
\qquad C_d^{\mathrm{opt}}\le C_d^{\mathrm{test}}\quad(d\ge3).
\]
For convex tests the lower bound is the best constant, by Theorem~\ref{thm:main}(iii).

\section{Moment continuity}\label{sec:moment-topology}

\subsection{Every moment order below the point-source threshold}\label{sec:n14}

For \(0<q<1\), use the standard transport cost for the metric \(|x-y|^q\): \[
\mathsf T_q(\alpha,\gamma)
=\inf_{\pi\in\Pi(\alpha,\gamma)}\int|x-y|^q\,\pi(dx,dy).
\] The root \(\mathsf T_q^{1/q}\) is not called a metric here. Jensen's inequality for the concave function \(r^q\) and \eqref{eq:n:12.18} give \begin{equation}\label{eq:n:14.1}
\mathsf T_q(\nu_t[\mu],\mu)
\le(C_dt^{1/d})^q.
\end{equation} Since \(||x|^q-|y|^q|\le|x-y|^q\), this proves that \begin{equation}\label{eq:n:14.2}
\mu\in\mathcal P_q\quad\Longleftrightarrow\quad
\nu_t[\mu]\in\mathcal P_q,
\qquad0<q\le1,
\end{equation} and gives the quantitative moment bound \begin{equation}\label{eq:n:14.3}
\left|\int|x-a|^q\,\nu_t[\mu](dx)-\int|x-a|^q\,\mu(dx)\right|
\le C_d^q t^{q/d}
\end{equation} when either expectation is finite. For \(q=1\), the convex estimate \eqref{eq:n:6.4} gives the sharper one-sided constant.

Joint continuity also extends below order one. Suppose \(\mu_j\to\mu\) weakly with uniformly integrable \(q\)-moments and \(t_j\to t\ge0\). The output laws converge weakly by Section~\ref{sec:n9}. Choose couplings of \(X_j\sim\mu_j\) and \(Y_j\sim\nu_{t_j}[\mu_j]\) with \[
\sup_j\mathbb E|Y_j-X_j|<\infty,
\] using \eqref{eq:n:12.18} and boundedness of the times. With \(D_j=Y_j-X_j\), \begin{equation}\label{eq:n:14.4}
\mathbb E[|D_j|^q\mathbf1_{|D_j|>R}]
\le R^{q-1}\mathbb E|D_j|.
\end{equation} Thus \(|D_j|^q\) is uniformly integrable. Together with the assumed uniform integrability of \(|X_j|^q\), this implies that \(|Y_j|^q\) is uniformly integrable: use \(|Y_j|^q\le|X_j|^q+|D_j|^q\) and uniform integrability of the sum. Weak convergence and this uniform integrability give convergence in \(\mathsf T_q\).

For \(1\le q<\beta\), suppose \(\mu_j\to\mu\) in \(W_q\) and \(t_j\to t\ge0\). Coupling the first factors and using the scaling of \(\kappa_t\) shows that \[
\mu_j*\kappa_{t_j}\longrightarrow\mu*\kappa_t
\quad\hbox{in }W_q.
\] The functions \((|x|-R)_+^q\) are convex. Their expectations under the output laws are bounded by the expectations under these convolution laws, which tend to zero uniformly as \(R\to\infty\). The inequality \[
|x|^q\mathbf1_{\{|x|>2R\}}\le2^q(|x|-R)_+^q
\] therefore gives uniform integrability of the output \(q\)-moments. Joint weak continuity from Section~\ref{sec:continuity} upgrades to \(W_q\)-continuity. Combining the two ranges, the transform is jointly continuous in the topology of weak convergence and convergence of the \(q\)-th moment for \textbf{every} \begin{equation}\label{eq:n:14.5}
0<q<\frac d{d-1}.
\end{equation} Scaling then strengthens \eqref{eq:n:9.6} to that moment topology whenever \(\mu\in\mathcal P_q\). The threshold is sharp for a conclusion valid for all such sources, since \(\delta_0\) has every moment while \(\kappa_t\) has finite \(q\)-th moment precisely for \(q<d/(d-1)\).

\section{Quadratic identities and martingale bounds}\label{sec:quadratic}

\subsection{The extended quadratic identity}\label{sec:n15}

For any \(v\in\mathbb R^d\), apply \eqref{eq:n:5.6} to the nonnegative one-dimensional Huber approximants \[
f_R(x)=
\begin{cases}
(v\cdot x)^2,&|v\cdot x|\le R,\\
2R|v\cdot x|-R^2,&|v\cdot x|>R.
\end{cases}
\] These increase to \((v\cdot x)^2\). For \(S>R\), the difference \(f_S-f_R\) is convex, so their remainders also increase. The pointwise limiting remainder is \(t^2(v\cdot g_\mu)^2\). Monotone convergence proves \begin{equation}\label{eq:n:15.1}
\boxed{\quad
\int(v\cdot y)^2\,\nu_t[\mu](dy)
=\int(v\cdot x)^2\,\mu(dx)
+t\int(v\cdot g_\mu(x))^2\,dx.
\quad}
\end{equation} This is an extended equality for every probability source. If the relevant second moments and energy are finite, it gives the covariance increment below.

If \(\mu\in\mathcal P_2\) and \(g_\mu\in L^2\), polarization and preservation of the barycentre yield \begin{equation}\label{eq:n:15.5}
\operatorname{Cov}(\nu_t[\mu])
=\operatorname{Cov}(\mu)+t\int g_\mu(x)g_\mu(x)^T\,dx.
\end{equation} Conversely, a finite second moment of the output forces both the source second moment and the field energy to be finite, by summing the coordinate identities.

For \(\mu\in\mathcal P_1\), convex order and Strassen's theorem \cite{Strassen1965} give a martingale coupling of \(\nu_s[\mu]\) and \(\nu_t[\mu]\) whenever \(s\le t\). Successive pairwise couplings can be glued on every prescribed finite time grid. Under the finite second-moment and finite-energy conditions, every such pair satisfies \begin{equation}\label{eq:n:15.6}
\mathbb E[(X_t-X_s)(X_t-X_s)^T]
=(t-s)\int g_\mu g_\mu^T\,dx.
\end{equation} Indeed, the martingale identity makes both cross moments equal to the second moment at time \(s\). Consequently \begin{equation}\label{eq:n:15.7}
W_2(\nu_s[\mu],\nu_t[\mu])^2
\le(t-s)\int|g_\mu|^2\,dx.
\end{equation} The finite-grid construction uses only the stated first-moment assumption.

\begin{theorem}[A martingale at all times]\label{thm:mart}
For every $\mu\in\mathcal P_1$ there is a c\`adl\`ag martingale $(X_t)_{t\ge0}$ in $\mathbb R^d$ with $X_t\sim\nu_t[\mu]$ at every time. It is continuous in $L^1$. If $\mu\in\mathcal P_2$ and $g_\mu\in L^2$, it is continuous in $L^2$ and every increment has second moment matrix \eqref{eq:n:15.6}.
\end{theorem}
\begin{proof}
Exhaust the nonnegative rational times by nested finite sets. On each set use the finite-grid construction and give the other rational coordinates their prescribed laws independently. The resulting laws on the countable product are tight, by choosing compact sets in the coordinates with summable errors. A weak limit along a subsequence preserves each marginal and every martingale identity tested against bounded continuous functions of finitely many past coordinates. Indeed one can truncate the two coordinates of the increment with errors controlled by their fixed integrable laws. A monotone class argument gives a martingale on rational times.

On each bounded interval all its coordinates are conditional expectations of the value at a larger integer. They are therefore uniformly integrable. Doob's upcrossing inequality applied componentwise gives one-sided limits simultaneously, almost surely. The right limits define a c\`adl\`ag process and converge in $L^1$ along decreasing rational sequences. Its laws are the prescribed ones by weak continuity. Passing to right limits in the finite-dimensional martingale identities gives the martingale property in its natural filtration. At each fixed positive time, the left limit and the value have the same law by weak continuity. The former is the conditional expectation of the latter given the past, so strict Jensen for $\sqrt{1+|x|^2}$ gives equality almost surely. Uniform integrability thus gives $L^1$ continuity, and \eqref{eq:n:15.6} gives the last assertion.
\end{proof}

For a smooth compact source in dimension at least three, integration by parts also identifies the energy: \[
\int|\nabla u|^2\,dx=-\int u\,d\mu,
\qquad u=\Gamma_d*\mu.
\] The boundary term vanishes because \(u=O(|x|^{2-d})\) and \(\nabla u=O(|x|^{1-d})\). The covariance formula itself applies to all sources satisfying its stated moment and energy conditions.

\section{Moment criteria and divergence in every direction}\label{sec:high-moments}

\subsection{All powers above one and the two moment thresholds}\label{sec:n18}

\subsubsection{The remainder for every convex power}\label{the-remainder-for-every-convex-power}

Let \(B:\mathbb R^d\to\mathcal H\) be a linear map into a real Hilbert space, let \(a\in\mathbb R^d\), and let \(p\ge1\). For \(r\ge0\), define \[
\psi_R(r)=
\begin{cases}
r^p,&r\le R,\\
pR^{p-1}r-(p-1)R^p,&r>R.
\end{cases}
\] The functions \(f_R(x)=\psi_R(\|B(x-a)\|)\) are nonnegative convex Lipschitz functions and increase to \(f(x)=\|B(x-a)\|^p\). For \(S>R\), the radial derivative of \(\psi_S-\psi_R\) is nonnegative and increasing, so \(f_S-f_R\) is convex. Their remainders consequently increase. At almost every fixed \(x\), the values and gradients agree with those of \(f\) as soon as \(R\) exceeds the finitely many norms appearing there. Thus \eqref{eq:n:5.6} and monotone convergence prove \begin{equation}\label{eq:n:18.1}
\boxed{\quad
\nu_t[\mu](f)=\mu(f)+\frac1t\int
\left[f(x-tg_\mu(x))-f(x)+t\nabla f(x)\cdot g_\mu(x)\right]dx
\quad}
\end{equation} as an extended equality for every probability source and every \(p\ge1\). No upper restriction on the power is needed for the identity.

\subsubsection{Quadratic and higher powers}\label{a-necessary-and-sufficient-condition-above-order-two}

For vectors \(u,h\) in a Hilbert space and \(p\ge2\), put \[
\mathcal R_p(u,h)=\|u-h\|^p-\|u\|^p
+p\|u\|^{p-2}\langle u,h\rangle.
\] There are explicit positive constants depending only on \(p\) such that \begin{equation}\label{eq:n:18.2}
c_p\left(\|u\|^{p-2}\|h\|^2+\|h\|^p\right)
\le\mathcal R_p(u,h)
\le C_p\left(\|u\|^{p-2}\|h\|^2+\|h\|^p\right).
\end{equation} At \(p=2\), the factor \(\|u\|^0\) is one, including at zero. One possible choice is \begin{equation}\label{eq:n:18.3}
c_p=\frac{p}{2(p-1)4^{p-1}},
\qquad C_p=\frac{p(p-1)}2\,2^{\max(p-3,0)}.
\end{equation} To verify the lower bounds, convexity of \(s^{p/2}\) gives the particularly useful estimate \begin{equation}\label{eq:n:18.4}
\mathcal R_p(u,h)\ge\frac p2\|u\|^{p-2}\|h\|^2.
\end{equation} The integral Hessian formula also gives \[
\mathcal R_p(u,h)
\ge p\|h\|^2\int_0^1(1-s)\|u-sh\|^{p-2}ds.
\] For \(h\ne0\), put \(b=\langle u,h\rangle/\|h\|^2\), restrict to \(0<s<1/2\), and use \(\|u-sh\|\ge|b-s|\|h\|\). The minimum of \(\int_0^{1/2}|b-s|^{p-2}ds\) occurs at \(b=1/4\), with value \(2\cdot4^{-(p-1)}/(p-1)\). This proves \[
\mathcal R_p(u,h)\ge
\frac{p}{(p-1)4^{p-1}}\|h\|^p.
\] Combining this with \eqref{eq:n:18.4} gives the lower constant in \eqref{eq:n:18.3}. For the upper bound, the operator norm of the Hessian of \(\|u\|^p\) is at most \(p(p-1)\|u\|^{p-2}\). Integrate along the segment and use \((a+b)^{p-2}\le2^{\max(p-3,0)}(a^{p-2}+b^{p-2})\).

Apply \eqref{eq:n:18.2} in \eqref{eq:n:18.1}, with \(u=B(x-a)\) and \(h=tBg_\mu(x)\). For each \(t>0\), the criterion is \begin{equation}\label{eq:n:18.5}
\boxed{\quad
\nu_t[\mu](\|B(\,\cdot-a)\|^p)<\infty
\quad\Longleftrightarrow\quad
\begin{cases}
\mu(\|B(\,\cdot-a)\|^p)<\infty,\\
\displaystyle\int\left(
\|B(x-a)\|^{p-2}\|Bg_\mu(x)\|^2
+\|Bg_\mu(x)\|^p\right)dx<\infty.
\end{cases}
\quad}
\end{equation} When these quantities are finite, the moment increment is bounded above and below by the constants in \eqref{eq:n:18.3} times \begin{equation}\label{eq:n:18.6}
t\int\|B(x-a)\|^{p-2}\|Bg_\mu(x)\|^2dx
+t^{p-1}\int\|Bg_\mu(x)\|^pdx.
\end{equation} In particular, finiteness of a given moment of order \(p\ge2\) at one positive time is equivalent to its finiteness at every positive time.

\subsubsection{The criterion for every power above one}\label{sec:all-power-criterion}

For every \(p>1\), the power remainder satisfies
\begin{equation}\label{eq:all-power-remainder}
c_p(\|u\|+\|h\|)^{p-2}\|h\|^2
\le\mathcal R_p(u,h)
\le C_p(\|u\|+\|h\|)^{p-2}\|h\|^2,
\end{equation}
where \(c_p,C_p>0\) depend only on \(p\), and the expression is zero at \(u=h=0\). For \(p\ge2\), this follows from \eqref{eq:n:18.2} and elementary comparability of
\[
(\|u\|+\|h\|)^{p-2}\|h\|^2
\quad\hbox{and}\quad
\|u\|^{p-2}\|h\|^2+\|h\|^p.
\]
For \(1<p<2\), valid constants are
\begin{equation}\label{eq:subquadratic-constants}
c_p=\frac{p(p-1)}2,\qquad
C_p=\frac{p\,6^{2-p}}{p-1}.
\end{equation}
The Hessian of \(\|u\|^p\), away from zero, has eigenvalues between
\(p(p-1)\|u\|^{p-2}\) and \(p\|u\|^{p-2}\). Its singularity along a segment through zero is integrable because \(p-2>-1\), so the integral Taylor formula remains valid. Put \(S=\|u\|+\|h\|\). Since the exponent is negative and \(\|u-sh\|\le S\),
\[
\mathcal R_p(u,h)
\ge p(p-1)\|h\|^2\int_0^1(1-s)\|u-sh\|^{p-2}ds
\ge\frac{p(p-1)}2S^{p-2}\|h\|^2.
\]
For the upper bound, if \(\|u\|\ge2\|h\|\), then
\[
\mathcal R_p(u,h)
\le\frac p2\left(\frac{\|u\|}{2}\right)^{p-2}\|h\|^2
\le\frac p2\,3^{2-p}S^{p-2}\|h\|^2.
\]
In the remaining case \(S\le3\|h\|\). For \(h\ne0\), put \(b=\langle u,h\rangle/\|h\|^2\). Projection onto the line through \(h\) gives
\[
\begin{aligned}
\mathcal R_p(u,h)
&\le p\|h\|^p\int_0^1|b-s|^{p-2}ds\\
&\le\frac{p\,2^{2-p}}{p-1}\|h\|^p\\
&\le\frac{p\,6^{2-p}}{p-1}S^{p-2}\|h\|^2.
\end{aligned}
\]
The integral is maximized at \(b=1/2\). This proves \eqref{eq:all-power-remainder}.

Apply \eqref{eq:all-power-remainder} in the extended identity \eqref{eq:n:18.1}, with \(u=B(x-a)\) and \(h=tBg_\mu(x)\). The output \(p\)-moment is finite precisely when its source moment and
\[
\int
\bigl(\|B(x-a)\|+t\|Bg_\mu(x)\|\bigr)^{p-2}
\|Bg_\mu(x)\|^2\,dx
\]
are finite. For every fixed \(t>0\),
\[
\min(1,t)(r+s)\le r+ts\le\max(1,t)(r+s).
\]
Thus the integrability condition is equivalent to its value at \(t=1\), including when \(p-2<0\). This proves the criterion in Theorem~\ref{thm:moments}. It also gives two-sided moment-increment estimates with the same constants and the integrand at time \(t\), multiplied by \(t\).

\begin{corollary}[Finiteness of moments at positive times]\label{cor:moment-time-invariance}
For every probability source \(\mu\), every linear map \(B\), and every \(q>0\), finiteness of
\(\nu_t[\mu](\|B(\,\cdot-a)\|^q)\) is independent of \(t>0\). It is also independent of the centre \(a\).
\end{corollary}
\begin{proof}
The criterion just proved gives the assertion for \(q>1\). For \(0<q\le1\), Theorem~\ref{thm:transport} gives a coupling with \(X\sim\mu\), \(Y\sim\nu_t[\mu]\), and \(\mathbb E|X-Y|<\infty\). Hence \(\mathbb E\|B(X-Y)\|^q<\infty\), while
\[
\bigl|\|B(X-a)\|^q-\|B(Y-a)\|^q\bigr|
\le\|B(X-Y)\|^q.
\]
The source and output moments are therefore finite simultaneously. Translating \(a\) changes the norm by at most a constant, which preserves moment finiteness at every positive order.
\end{proof}

\subsubsection{\texorpdfstring{Every nonzero projection has infinite \(d\)-th moment}{Every nonzero projection has infinite d-th moment}}\label{every-nonzero-projection-has-infinite-d-th-moment}

For every probability source, every \(t>0\), and every nonzero \(v\in\mathbb R^d\), \begin{equation}\label{eq:n:18.7}
\boxed{\quad
\int|v\cdot x|^d\,\nu_t[\mu](dx)=\infty.
\quad}
\end{equation} To prove this, set \(\mu_R=(D_{1/R})_\#\mu\). Then \(\mu_R\Rightarrow\delta_0\), and \eqref{eq:n:1.2} gives \begin{equation}\label{eq:n:18.8}
g_{\mu_R}(z)=R^{d-1}g_\mu(Rz)
\longrightarrow K_d(z)
\quad\hbox{locally in }L^q,\quad1\le q<\beta.
\end{equation} On the annulus \(A=\{1<|z|<2\}\), convergence in measure and Fatou's lemma imply \begin{equation}\label{eq:n:18.9}
\liminf_{R\to\infty}
\int_A|v\cdot z|^{d-2}|v\cdot g_{\mu_R}(z)|^2dz
\ge\int_A|v\cdot z|^{d-2}|v\cdot K_d(z)|^2dz>0.
\end{equation} For justification of the liminf over all \(R\), take a sequence realizing the liminf, and then an almost-everywhere convergent subsequence from \eqref{eq:n:18.8}. The weight is bounded on the annulus and is understood as one when \(d=2\).

A change of variables shows that the integral on the left of \eqref{eq:n:18.9} equals \[
\int_{R<|x|<2R}|v\cdot x|^{d-2}|v\cdot g_\mu(x)|^2dx.
\] Disjoint dyadic annuli therefore force the integral over all space to diverge. Use \eqref{eq:n:18.4} with \(p=d\), the scalar map \(B(x)=v\cdot x\), and identity \eqref{eq:n:18.1}. This proves \eqref{eq:n:18.7}.

It follows that every nonzero linear map \(B\) into a Hilbert space satisfies \begin{equation}\label{eq:n:18.10}
\int\|B(x-a)\|^p\,\nu_t[\mu](dx)=\infty
\quad\hbox{for every }p\ge d\hbox{ and every }a.
\end{equation} Choose a nonzero scalar functional of \(B\), use \eqref{eq:n:18.7}, and note that translating the centre does not change moment finiteness.

For the radial conclusion alone, there is a short flux proof. The distributional equation \(\operatorname{div}g_\mu=\mu\), tested against smooth radial cutoffs, yields \[
\int_{S_R}g_\mu\cdot\theta\,dS=\mu(B_R)
\quad\hbox{for almost every }R>0.
\] Cauchy-Schwarz on the spheres then gives \[
\int|x|^{d-2}|g_\mu(x)|^2dx
\ge\frac1{s_d}\int_0^\infty\mu(B_R)^2\frac{dR}{R}=\infty,
\] because \(\mu(B_R)\to1\). Equation \eqref{eq:n:18.4} again forces the radial \(d\)-th moment to diverge.

\begin{corollary}[An atom forces the point-source moment threshold]\label{cor:atomic-moments}
Suppose that \(\mu\) has at least one atom. Then, for every \(t>0\), every nonzero linear map \(B:\mathbb R^d\to\mathcal H\), every centre \(a\), and every \(q\ge\beta=d/(d-1)\),
\[
\int\|B(x-a)\|^q\,\nu_t[\mu](dx)=\infty.
\]
No condition is imposed on the rest of the source.
\end{corollary}
\begin{proof}
Let \(x_0\) be an atom of mass \(m>0\), and put
\[
\mu_r=(y\mapsto(y-x_0)/r)_\#\mu.
\]
Then \(\mu_r\) converges vaguely to \(m\delta_0\) as \(r\downarrow0\), by dominated convergence against compactly supported continuous tests. The kernel-valued map used in \eqref{eq:n:1.2} is continuous, bounded, and vanishes at infinity. Its finite-rank approximations can therefore be chosen with scalar coefficients in \(C_0\). Consequently the same argument proves local \(L^\ell\)-convergence under vague convergence of finite positive sources with uniformly bounded masses. It follows that
\[
g_{\mu_r}(z)=r^{d-1}g_\mu(x_0+rz)
\longrightarrow mK_d(z)
\quad\hbox{locally in }L^\ell,\qquad1\le\ell<\beta.
\]
Set \(A=\{1<|z|<2\}\), \(u_r(z)=r^{d-1}\|B(x_0+rz-a)\|\), and \(w_r(z)=\|Bg_{\mu_r}(z)\|\). Then \(u_r\to0\) uniformly on \(A\), and \(w_r\to m\|BK_d\|\) in measure there. Since \(d-\beta(d-1)=0\), a change of variables gives
\[
\begin{aligned}
&\int_{r<|x-x_0|<2r}
\bigl(\|B(x-a)\|+\|Bg_\mu(x)\|\bigr)^{\beta-2}
\|Bg_\mu(x)\|^2\,dx\\
&\hspace{15mm}=\int_A(u_r(z)+w_r(z))^{\beta-2}w_r(z)^2\,dz.
\end{aligned}
\]
Take an almost-everywhere convergent subsequence along any sequence realizing the lower limit. Fatou's lemma gives
\[
\liminf_{r\downarrow0}\int_A(u_r+w_r)^{\beta-2}w_r^2\,dz
\ge m^\beta\int_A\|BK_d(z)\|^\beta\,dz>0.
\]
The integrand is zero when both terms vanish. The last integral is positive because \(B\ne0\). Summing over the disjoint annuli with radii \(r=2^{-k}\) makes the weighted field integral diverge. The criterion at \(p=\beta>1\) proves divergence of the \(\beta\)-th output moment. Every higher moment diverges as well.
\end{proof}

\subsubsection{Sharpness of the ceiling and the complete point-source moment range}\label{sharpness-of-the-ceiling-and-the-complete-point-source-moment-range}

If \(\mu\) has a bounded compactly supported density, then \(g_\mu\) is bounded locally and is \(O(|x|^{1-d})\) at infinity. For \(d\ge3\), these facts give \(g_\mu\in L^2\), and \eqref{eq:n:15.1} gives a finite second moment. For \(2\le p<d\), both integrals in \eqref{eq:n:18.5} are finite: the weighted quadratic term has radial tail \(O(r^{p-d-1})\), and the \(p\)-th field term is integrable because \(p(d-1)>d\). Thus these sources have finite output moments for every \(0<q<d\), while \eqref{eq:n:18.10} excludes every \(q\ge d\). In the plane, the already proved universal moment comparison gives all \(q<2=d\). Hence the upper threshold \(d\) is attained as a moment threshold by bounded compact source densities.

There are consequently two distinct thresholds: \(d/(d-1)\) is the range guaranteed uniformly over all sources with the corresponding moment, and \(d\) is the highest possible moment threshold of any positive-time output. The first is attained by a point source, while the second is attained by bounded compact source densities.

\section{Sharp bounds from source-averaged Laplacians}\label{sec:curvature}

\subsection{The integral to be estimated}

Let \(d\ge2\), \(s_d=|S^{d-1}|\), \(K_d(x)=x/(s_d|x|^d)\), and \(g_\mu=K_d*\mu\), where \(\mu\) is any probability on \(\mathbb R^d\). For a finite convex globally Lipschitz function \(f\), write \[
\mathcal R_t(\mu,f)=\frac1t\int_{\mathbb R^d}
 [f(x-tg_\mu(x))-f(x)+t\nabla f(x)\cdot g_\mu(x)]\,dx.
\] This is a finite nonnegative number even when the two expectations \(\mu(f)\) and \(\nu_t[\mu](f)\) are infinite. When those expectations are finite, \[
\mathcal R_t(\mu,f)=\nu_t[\mu](f)-\mu(f).
\] Subtracting an affine supporting function leaves \(\mathcal R_t\) unchanged. Jensen's inequality in the field gives the compensated inequality \begin{equation}\label{eq:l:1}
\mathcal R_t(\mu,f)
\le \int\mu(dy)\int\kappa_t(dz)\,[f(y+z)-f(y)].
\end{equation} The inner difference is absolutely integrable uniformly in \(y\), since \(\kappa_t\) has a finite first moment. Thus \eqref{eq:l:1} is meaningful for every source probability.

\subsection{Only a source-averaged curvature bound is needed}

The distributional Laplacian \(\Delta f\) of a convex function is a positive Radon measure. Define, for almost every \(r>0\), \[
A_{\mu,f}(r)=\frac1{s_d r^{d-1}}
 \int_{\mathbb R^d}\Delta f(B(y,r))\,\mu(dy).
\] Let \(\overline F_t(r)=\kappa_t\{|z|>r\}\). Then the right side of \eqref{eq:l:1} equals \begin{equation}\label{eq:l:2}
\boxed{\quad
\int_0^\infty \overline F_t(r) A_{\mu,f}(r)\,dr.
\quad}
\end{equation} In particular, if \(f\) is \(L\)-Lipschitz and \begin{equation}\label{eq:l:3}
A_{\mu,f}(r)\le Hr\quad\text{for almost every }r>0,
\end{equation} then \begin{equation}\label{eq:l:4}
\boxed{\quad
0\le\mathcal R_t(\mu,f)\le B_d(t;L,H)
:=\int_0^\infty\overline F_t(r)\min\{Hr,L\}\,dr.
\quad}
\end{equation} A source-independent sufficient condition for \eqref{eq:l:3} is \begin{equation}\label{eq:l:5}
\Delta f\le dH\,dx.
\end{equation} The more restrictive matrix inequality \(D^2f\preceq HI\) is unnecessary. Condition \eqref{eq:l:3}, which averages curvature only over balls centred at the source, is weaker still.

\subsubsection{Proof}\label{proof}

For a centre \(y\), set \[
m_y(r)=\int_{S^{d-1}} f(y+r\theta)\,d\bar\sigma(\theta)-f(y),
\] where \(\bar\sigma\) is uniform probability on the sphere. The spherical mean identity and the divergence theorem give \begin{equation}\label{eq:l:6}
m_y'(r)=\frac{\Delta f(B(y,r))}{s_d r^{d-1}}
\quad\text{for almost every }r>0.
\end{equation} For nonsmooth convex \(f\), this follows by positive mollification and the distributional spherical mean formula. Convexity gives \(m_y'\ge0\), and the Lipschitz condition gives \(m_y'\le L\). Rotational invariance of \(\kappa_t\), followed by Tonelli, proves \[
\int\mu(dy)\int\kappa_t(dz)[f(y+z)-f(y)]
=\int\mu(dy)\int\kappa_t(dz)\int_0^{|z|}m_y'(r)\,dr
=\int_0^\infty\overline F_t(r)A_{\mu,f}(r)\,dr.
\] The centred spherical means are nonnegative, so this interchange has no cancellation issue. Condition \eqref{eq:l:3} and \(A_{\mu,f}\le L\) prove \eqref{eq:l:4}. Finally, \eqref{eq:l:5} implies \(\Delta f(B(y,r))\le dH|B_r|=s_dHr^d\), which proves \eqref{eq:l:3}.

\subsection{The bound is attained}

For \(L,H>0\), let \[
\phi_{L,H}(r)=\int_0^r\min\{Hs,L\}\,ds
=\begin{cases}
Hr^2/2,&0\le r\le L/H,\\
Lr-L^2/(2H),&r\ge L/H.
\end{cases}
\] The function \(f(x)=\phi_{L,H}(|x|)\) is convex and \(L\)-Lipschitz. It has \[
\Delta f(x)=\begin{cases}
dH,&|x|<L/H,\\
(d-1)L/|x|,&|x|>L/H,
\end{cases}
\] with no surface measure at the joining sphere, because the radial derivative is continuous. Therefore \(\Delta f\le dH\,dx\). For \(\mu=\delta_0\), every step in \eqref{eq:l:1}--\eqref{eq:l:4} is an equality, and \[
\mathcal R_t(\delta_0,f)
=\int\phi_{L,H}(|z|)\,\kappa_t(dz)
=B_d(t;L,H).
\] Thus \eqref{eq:l:4} is the optimal universal bound both under \eqref{eq:l:3} and under the simpler global condition \eqref{eq:l:5}. If \(L=0\) or \(H=0\), its value is zero.

\subsection{Explicit planar formula and small-time behaviour}

Put \(a=t/s_d\). For the point-source law, let \(r_-(R),r_+(R)>0\) solve \[
r_\pm-a r_\pm^{1-d}=\pm R.
\] Then \begin{equation}\label{eq:l:7}
\kappa_t(B_R)=\frac{r_+(R)^d-r_-(R)^d-R^d}{da}.
\end{equation} Consequently \eqref{eq:l:4} is an explicit one-dimensional integral in every dimension.

In dimension two, \[
\overline F_t(r)=\frac{(\sqrt{r^2+4a}-r)^2}{4a},\qquad a=t/(2\pi).
\] Writing \(z=L/(H\sqrt a)\), integration in \eqref{eq:l:4} gives \begin{equation}\label{eq:l:8}
\boxed{\quad
B_2(t;L,H)=Ha\left[
\operatorname{arsinh}(z/2)
+\frac{z\sqrt{z^2+4}(z^2+10)-z^4-12z^2}{24}
\right].
\quad}
\end{equation} This expression is understood by continuity when \(L=0\). Its integral form is more stable numerically when \(z\) is large. For fixed positive \(L,H\), \begin{equation}\label{eq:l:9}
B_2(t;L,H)=Ha\left[\log\frac{L}{H\sqrt a}+\frac34+o(1)\right]
\qquad(t\downarrow0).
\end{equation}

For \(d>2\), the point-source tail has \[
\overline F_t(r)\sim\frac1d a^{1/(d-1)}r^{-d/(d-1)}
\quad\text{when }r/a^{1/d}\longrightarrow\infty.
\] Scaling the integral \eqref{eq:l:4}, or splitting it at a fixed multiple of \(a^{1/d}\) and applying the radial tail bound, gives \begin{equation}\label{eq:l:10}
\boxed{\quad
B_d(t;L,H)\sim
\frac{(d-1)^2}{d(d-2)}
\left(\frac t{s_d}\right)^{1/(d-1)}
H^{1/(d-1)}L^{(d-2)/(d-1)}.
\quad}
\end{equation} To justify dominated convergence in this calculation, \eqref{eq:l:7} gives a constant \(C_d\) with \(\overline F_t(r)\le C_d\min\{1,a^{1/(d-1)}r^{-d/(d-1)}\}\). The integral of \(r^{-d/(d-1)}\min\{Hr,L\}\) is finite precisely because \(d>2\); its value is \((d-1)^2H^{1/(d-1)}L^{(d-2)/(d-1)}/(d-2)\).

If a convex Lipschitz \(f\) is integrable under an arbitrary source \(\mu\), the finite-cost coupling in Theorem~\ref{thm:transport} implies that it is integrable under \(\nu_t[\mu]\). The cutoff proof of the remainder identity then passes by dominated convergence, so \[
\nu_t[\mu](f)-\mu(f)=\mathcal R_t(\mu,f).
\] Thus the sharp bounds in this section require only integrability of the chosen test when they are written as finite expectation differences. Their compensated forms hold for every probability source.

\section{Finite sources and constant elliptic operators}\label{sec:affine}

\subsection{Finite positive sources}

Every finite positive source \(\rho\) of mass \(M>0\) is also covered without moment assumptions. Put \[
Q_t[\rho]=M\nu_{tM}[\rho/M].
\] Then \begin{equation}\label{eq:n:15.2}
(\operatorname{Id}-tK_d*\rho)_\#dx=dx+tQ_t[\rho],
\qquad Q_t[\rho](\mathbb R^d)=M,
\end{equation} and \begin{equation}\label{eq:n:15.3}
\rho(f)\le Q_s[\rho](f)\le Q_t[\rho](f)
\le(\rho*\kappa_{tM})(f)
\end{equation} for nonnegative convex tests and \(0\le s\le t\). The same unnormalized remainder proves convexity in the finite positive source whenever a mixture has finite total mass. This gives a conic version of the construction, with \begin{equation}\label{eq:n:15.4}
Q_t[c\rho]=cQ_{ct}[\rho],\qquad c\ge0.
\end{equation} For mass zero define \(Q_t[0]=0\).

\subsection{Constant elliptic operators and affine covariance}\label{sec:elliptic}

Let \(A\) be a real symmetric positive definite \(d\times d\) matrix, put \(L=A^{1/2}\), and let \(J=\det L=\sqrt{\det A}\). With \(\Delta\Gamma_d=\delta_0\), define \begin{equation}\label{eq:m:6.1}
G_A(x)=J^{-1}\Gamma_d(L^{-1}x),\qquad
K_A(x)=A\nabla G_A(x)=J^{-1}L K_d(L^{-1}x).
\end{equation} Then \(\operatorname{div}(A\nabla G_A)=\delta_0\) distributionally. For \(g^A_\mu=K_A*\mu\), define \(T_t^{A,\mu}=\operatorname{Id}-tg^A_\mu\). A direct change of variables gives \begin{equation}\label{eq:m:6.2}
\boxed{\displaystyle
(T_t^{A,\mu})_\#dx=dx+t\nu_t^A[\mu],
\qquad
\nu_t^A[\mu]=L_\#\nu_{t/J}[(L^{-1})_\#\mu].
}
\end{equation} Here a matrix in a pushforward denotes its associated linear map. Positivity, the mass formula, joint weak continuity, and all nonnegative convex integral comparisons follow from the isotropic results, since invertible linear maps preserve convexity. On \(\mathcal P_1\) these are ordinary convex-order comparisons. The optimal universal convolution law is \begin{equation}\label{eq:m:6.3}
\kappa_t^A=L_\#\kappa_{t/J},
\qquad
\mu\le_{\rm cx}\nu_t^A[\mu]\le_{\rm cx}\mu*\kappa_t^A.
\end{equation} For every convex \(\ell\)-Lipschitz function in the Euclidean metric, \begin{equation}\label{eq:m:6.4}
\boxed{\displaystyle
0\le\int f\,d\nu_t^A[\mu]-\int f\,d\mu
\le\frac{2d\ell}{d+1}
\left(\frac t{s_d\sqrt{\det A}}\right)^{1/d}
\int_{S^{d-1}}|A^{1/2}\theta|\,d\bar\sigma(\theta).
}
\end{equation} This coefficient is attained: use \(\mu=\delta_0\) and \(f(x)=\ell|x|\). The factor depends only on the shape of \(A\), because replacing \(A\) by a positive scalar multiple leaves both \(K_A\) and \eqref{eq:m:6.4} unchanged. The analogous sharp \(q\)-moment increment is obtained by replacing the first-moment coefficient by \begin{equation}\label{eq:m:6.5}
C_{d,q}\left(\frac t{s_d\sqrt{\det A}}\right)^{q/d}
\int_{S^{d-1}}|A^{1/2}\theta|^q\,d\bar\sigma(\theta).
\end{equation} This extends the construction from the Laplacian to every constant uniformly elliptic operator in divergence form, with the flux \(A\nabla G_A\) as the displacement field.

The finite transport estimate also gives, for every probability source, \[
W_1(\nu_t^A[\mu],\mu)
\le \|A^{1/2}\|\,C_d
\left(\frac{t}{\sqrt{\det A}}\right)^{1/d}.
\] The inverse-time mixture inequality is preserved by the same change of variables. Every nonzero linear image of \(\nu_t^A[\mu]\) has infinite \(d\)-th moment.

\section{Examples and limitations of the comparisons}\label{sec:examples}

\subsection{A probability with finite Newtonian energy}\label{sec:ball-example}

Take \(d=3\) and let \(\mu\) be uniform on the unit ball. Then \[
g_\mu(x)=
\begin{cases}
x/(4\pi),&|x|\le1,\\
x/(4\pi|x|^3),&|x|>1.
\end{cases}
\] Direct radial integration gives \[
\int g_\mu g_\mu^T\,dx=\frac1{10\pi}I_3,
\qquad \operatorname{Cov}(\mu)=\frac15I_3.
\] The quadratic identity in Section~\ref{sec:quadratic} yields \begin{equation}\label{eq:e:4.1}
\boxed{\quad
\operatorname{Cov}(\nu_t[\mu])
=\left(\frac15+\frac t{10\pi}\right)I_3.
\quad}
\end{equation} In this example every positive-time excess law has a finite second moment, although the universal comparison kernel has an infinite second moment.

Put \(\tau=t/(4\pi)\). For \(f(x)=|x|\), the remainder integral can also be evaluated in closed form: \begin{equation}\label{eq:e:4.2}
\int |x|\,\nu_t[\mu](dx)
=
\begin{cases}
3/4,&0\le\tau\le1,\\
(3/2)\tau^{1/3}-3/4,&\tau>1.
\end{cases}
\end{equation} Indeed, the remainder vanishes while the radial map preserves orientation, and for \(\tau>1\) its positive part contributes \[
\frac2\tau\left[
\int_0^1(\tau-1)r^3\,dr+
\int_1^{\tau^{1/3}}(\tau-r^3)\,dr
\right]
=\frac32(\tau^{1/3}-1).
\] At \(t=4\pi\), the entire unit ball is mapped to zero. Since its volume is \(4\pi/3\), the probability \(\nu_{4\pi}[\mu]\) has an atom of mass \(1/3\) at zero. Thus singular parts of the excess measure are essential even for an input probability with bounded density. The measure formulation of the theorem retains them.

\begin{corollary}[Composition changes the moment threshold]\label{cor:nonsemigroup}
Let \(d\ge3\), let \(\mu\) be uniform probability on \(B_1\), and put \(t_0=s_d\). For every \(s>0\),
\[
\nu_s[\nu_{t_0}[\mu]]\ne\nu_{s+t_0}[\mu].
\]
The iterated law has a finite \(q\)-th moment precisely for \(0<q<d/(d-1)\), while the single-step law has a finite \(q\)-th moment precisely for \(0<q<d\).
\end{corollary}
\begin{proof}
The ball field \eqref{eq:n:12.1} gives \(g_\mu(x)=x/s_d\) on \(B_1\). Thus \(T_{t_0}^\mu\) maps the entire ball to zero. Outside the ball, its radial function \(r-r^{1-d}\) vanishes only at \(r=1\), a null source set. The defining pushforward identity therefore gives
\[
\nu_{t_0}[\mu]\{0\}=\frac{|B_1|}{s_d}=\frac1d.
\]
Since \(\mu\) has a bounded compact density, its positive-time outputs have precisely the finite moment orders \(0<q<d\), by Theorem~\ref{thm:moments}. In particular, \(\nu_{t_0}[\mu]\) has every moment below \(\beta=d/(d-1)\). Moment preservation gives those moments for \(\nu_s[\nu_{t_0}[\mu]]\), and Corollary~\ref{cor:atomic-moments} excludes every order \(q\ge\beta\). The single-step output \(\nu_{s+t_0}[\mu]\) retains every order below \(d\). Since \(\beta<d\), the laws differ.
\end{proof}

\subsection{The source convex order is not preserved}\label{sec:source-obstruction}

The mixture inequality in the main theorem is a convexity statement about the source measure. The transformation does not preserve convex order between two sources. A radial example shows this.

In dimension three, let \(\beta\) be uniform probability on the unit ball. Jensen's inequality gives \(\delta_0\le_{\rm cx}\beta\). At \(t=4\pi\), the point-source moment formula gives \[
\int |x|\,\nu_{4\pi}[\delta_0](dx)=\frac32.
\] The calculation in Section~\ref{sec:ball-example} gives \[
\int |x|\,\nu_{4\pi}[\beta](dx)=\frac34.
\] Therefore \(\nu_{4\pi}[\delta_0]\not\le_{\rm cx}\nu_{4\pi}[\beta]\). In particular, a lower comparison with the point-source kernel cannot be added solely from a condition on the source barycentre.

\subsection{The one-dimensional boundary}\label{sec:dimension-one}

The dimension restriction in the convex-order theorem is needed. In one dimension take \(\Gamma_1(x)=|x|/2\), and let \(\mu\) be uniform probability on \([-1,1]\). Then

\[
g(x)=\begin{cases}
-1/2,&x<-1,\\
x/2,&|x|\le1,\\
1/2,&x>1.
\end{cases}
\]

For \(0<t<2\), the excess measure has density

\[
\frac{t}{2-t}\,\mathbf1_{[-1+t/2,\,1-t/2]},
\]

and \(\nu_t\) is uniform on the shrinking interval \([-1+t/2,1-t/2]\). Its variance is \((1-t/2)^2/3\), which decreases with \(t\). Thus the increasing time comparison fails in dimension one. The linear-growth cutoff error has order one in this dimension.

\section{A question on signed measures}\label{sec:question}

At high levels we can give an exact signed result, including the
location and direction of the large field. Write $\bar\sigma$ for
uniform probability on the sphere.

\begin{proposition}\label{pr:marked}
For any finite real signed measure $\mu$, with $\beta=d/(d-1)$,
and every bounded continuous $\varphi$ on
$\mathbb R^d\times S^{d-1}$,
\[
 \lim_{\lambda\to\infty}\lambda^\beta
 \int_{\{|g_\mu|>\lambda\}}\!
 \varphi(x,g_\mu/|g_\mu|)\,dx
 =\frac{\omega_d}{s_d^\beta}\sum_y|\mu\{y\}|^\beta
 \int\varphi(y,\theta)\,d\bar\sigma(\theta).
\]
\end{proposition}
\begin{proof}
First suppose the measure is a finite sum of atoms plus a
nonatomic signed measure. The latter field exceeds $\epsilon
\lambda$ on a set of volume $o(\lambda^{-\beta})$, by applying
the positive high-level limit to its two parts. For finitely many
atoms the level set at $(1-\epsilon)\lambda$ lies in balls of
radius $C_\epsilon\lambda^{-1/(d-1)}$ about them, by the triangle
inequality. In each ball use $x=y+\lambda^{-1/(d-1)}z$.
The field divided by $\lambda$ converges in measure there in the
$z$ variable to $\mu\{y\}K_d(z)$, since the other atoms give a
uniformly vanishing term and the diffuse term vanishes in measure.
The unit level of this limit has measure zero. Polar integration
now gives the claim, including for negative atoms by reflection.

For infinitely many atoms truncate the atomic part, retaining
the diffuse part. If the discarded variation is $m$, the omitted
field exceeds $\epsilon\lambda$ on a set of scaled volume at most
$C_d(m/\epsilon)^\beta$ by Remark~\ref{rem:signed}. For nonnegative
bounded Lipschitz tests the two integrals are then bracketed by
the truncated ones at $(1\pm\epsilon)\lambda$, with errors at most
$C_{d,\varphi}(\epsilon+(m/\epsilon)^\beta)$, since directions on
the remaining strong field differ by at most $4\epsilon$ for
$\epsilon<1/2$. Use the finite result, then send $m$ and finally
$\epsilon$ to zero. Bounded Lipschitz tests determine weak
convergence of finite measures, as required.
\end{proof}

The unresolved question concerns uniform control at every level.

\begin{question}\label{question:signed}
Let \(\mu\) be a finite signed measure on \(\mathbb R^d\), \(d\ge2\), with total variation \(\|\mu\|\). Is
\[
\bigl|\{|g_\mu|>\lambda\}\bigr|\le\omega_d\Bigl(\frac{\|\mu\|}{s_d\lambda}\Bigr)^{d/(d-1)}\qquad\text{for every }\lambda>0\,?
\]
Equivalently, is the point mass extremal in the weak-type \((1,d/(d-1))\) inequality for \(\nabla\Delta^{-1}\) on the whole of \(L^1\)?
\end{question}

Remark~\ref{rem:signed} gives the inequality with a factor \(2\) on the right. In the plane, Theorem~\ref{thm:complex} proves the average of the inequality over the levels above \(\lambda\) against \(ds/s\), with the conjectured constant and even for complex measures, and the dictionary of Section~\ref{sec:matrices} turns the question for complex measures into the assertion that for a normal matrix \(A\) and vectors \(b,c\) with \(|b_j|=|c_j|\) in an eigenbasis the averaged squared departure from normality of \(A+re^{i\theta}bc^*\) is nondecreasing in \(r\). The proof of Theorem~\ref{thm:field} uses positivity at two places that have no evident replacement: maxima over moving balls are controlled for subharmonic functions only, and in the entropy inequality \eqref{eq:entropy} the density \(B(|g|)\,\Delta_yw\) has a sign only for positive sources. A flow that shrinks positive masses makes negative masses grow.

\end{document}

%% file: fig_field_flow.tex
\begin{tikzpicture}
\node[anchor=south west,inner sep=0] (im) at (0,0) {\includegraphics[width=\textwidth]{figures/field_flow.pdf}};
\begin{scope}[x={(im.south east)},y={(im.north west)},every node/.style={font=\small,inner sep=1pt}]
\node[anchor=base] at (0.1575,0.9450) {(a) five masses, total mass $1$};
\node[anchor=base] at (0.4925,0.9450) {(b) $\{|\nabla u_k|\ge1\}$, $u_{k+1}=\Psi_\delta u_k$};
\node[anchor=base] at (0.8620,0.9450) {(c) volume$\,/\,\omega_d$ against time};
\node[anchor=base,font=\footnotesize] at (0.1575,0.0220) {$|\{|\nabla u_0|\ge1\}|=0.58\,\pi$;\quad one mass: $\pi$};
\node[anchor=base,font=\footnotesize] at (0.4925,0.0220) {mass at time $t=k\delta$: $(1-t)^{d-1}$};
\node[anchor=north,font=\footnotesize] at (0.7350,0.1630) {$0$};
\node[anchor=north,font=\footnotesize] at (0.8625,0.1630) {$\tfrac12$};
\node[anchor=north,font=\footnotesize] at (0.9900,0.1630) {$1$};
\node[anchor=east,font=\footnotesize] at (0.7270,0.1850) {$0$};
\node[anchor=east,font=\footnotesize] at (0.7270,0.5110) {$\tfrac12$};
\node[anchor=east,font=\footnotesize] at (0.7270,0.8370) {$1$};
\node[anchor=west,font=\footnotesize] at (0.8370,0.6414) {one mass: $(1-t)^d$};
\node[anchor=west,font=\footnotesize] at (0.7439,0.2339) {five masses};
\node[anchor=west,font=\footnotesize] at (0.8701,0.4393) {allowed loss};
\draw[black!55,line width=.4pt] (0.8676,0.4393) -- (0.7822,0.4099);
\end{scope}
\end{tikzpicture}

%% file: fig_mechanism.tex
\begin{tikzpicture}
\node[anchor=south west,inner sep=0] (im) at (0,0) {\includegraphics[width=\textwidth]{figures/newtonian_mechanism.pdf}};
\begin{scope}[x={(im.south east)},y={(im.north west)},every node/.style={font=\small,inner sep=1pt}]
\node[anchor=north,font=\footnotesize] at (0.0550,0.1680) {$0.5$};
\node[anchor=north,font=\footnotesize] at (0.1400,0.1680) {$1$};
\node[anchor=north,font=\footnotesize] at (0.2250,0.1680) {$1.5$};
\node[anchor=north,font=\footnotesize] at (0.3100,0.1680) {$2$};
\node[anchor=east,font=\footnotesize] at (0.0470,0.3660) {$-1$};
\node[anchor=east,font=\footnotesize] at (0.0470,0.5420) {$0$};
\node[anchor=east,font=\footnotesize] at (0.0470,0.7180) {$1$};
\node[anchor=east,font=\footnotesize] at (0.3066,0.7198) {$R$};
\node[anchor=east,font=\footnotesize] at (0.3066,0.4206) {$-R$};
\node[anchor=west,font=\footnotesize] at (0.1064,0.2217) {$r_-$};
\node[anchor=east,font=\footnotesize] at (0.2007,0.2217) {$r_+$};
\node[anchor=west,font=\scriptsize] at (0.2114,0.5684) {$h(r)=r-r^{-2}$};
\node[anchor=north,font=\footnotesize] at (0.3850,0.1680) {$0$};
\node[anchor=north,font=\footnotesize] at (0.4831,0.1680) {$0.5$};
\node[anchor=north,font=\footnotesize] at (0.5812,0.1680) {$1$};
\node[anchor=east,font=\footnotesize] at (0.3770,0.1900) {$0$};
\node[anchor=east,font=\footnotesize] at (0.3770,0.4833) {$1$};
\node[anchor=east,font=\footnotesize] at (0.3770,0.7767) {$2$};
\node[anchor=center,font=\small] at (0.4674,0.4393) {area $\tfrac32$};
\node[anchor=west,font=\footnotesize] at (0.5419,0.6153) {$2(1-r^3)_+$};
\node[anchor=north,font=\footnotesize] at (0.8169,0.1680) {$1$};
\node[anchor=north,font=\footnotesize] at (0.9341,0.1680) {$10$};
\node[anchor=east,font=\footnotesize] at (0.7270,0.3175) {$10^{-4}$};
\node[anchor=east,font=\footnotesize] at (0.7270,0.5725) {$10^{-2}$};
\node[anchor=east,font=\footnotesize] at (0.7270,0.8275) {$1$};
\node[anchor=west,font=\scriptsize] at (0.8708,0.7242) {one point: $\sim R^{-3/2}$};
\node[anchor=west,font=\scriptsize] at (0.7521,0.4503) {uniform ball: $\sim R^{-3}$};
\draw[black!55,line width=.4pt] (0.8711,0.4806) -- (0.8923,0.5602);
\node[anchor=base] at (0.1825,0.9300) {(a) preimage of the ball $B_R$};
\node[anchor=base] at (0.5125,0.9300) {(b) radial remainder of $|x|$};
\node[anchor=base] at (0.8625,0.9300) {(c) tails $\nu_{4\pi}[\mu]\{|x|>R\}$};
\node[anchor=north,font=\footnotesize] at (0.1825,0.0750) {$r$};
\node[anchor=north,font=\footnotesize] at (0.5125,0.0750) {$r$};
\node[anchor=north,font=\footnotesize] at (0.8625,0.0750) {$R$};
\end{scope}
\end{tikzpicture}

%% file: fig_moving_balls.tex
\begin{tikzpicture}[x=2.55cm,y=2.55cm,font=\small]
\definecolor{fblue}{HTML}{257DE0}\definecolor{forange}{HTML}{F47230}
\pgfmathsetmacro{\kx}{0.26}\pgfmathsetmacro{\ky}{0.52}
\pgfmathsetmacro{\kk}{sqrt((1+\kx)^2+\ky^2)}
\pgfmathsetmacro{\ph}{atan2(\ky,1+\kx)}
\pgfmathsetmacro{\r}{0.30}
\coordinate (y) at (0,0); \coordinate (x) at (1,0);
\foreach \t in {35,215}{
  \pgfmathsetmacro{\cx}{\r*cos(\t)}\pgfmathsetmacro{\cy}{\r*sin(\t)}
  \pgfmathsetmacro{\R}{exp(\kx*\cx+\ky*\cy)}
  \draw[fblue!55,line width=.5pt] (\cx,\cy) circle[radius=\R];}
\draw[black,line width=1.1pt] (0,0) circle[radius=1];
\draw[fblue,line width=.9pt] (0,0) circle[radius=\r];
\pgfmathsetmacro{\kr}{\kk*\r}
\draw[forange,line width=.9pt] (1,0) circle[radius=\kr];
\foreach \t/\l in {35/1,125/2,215/3,305/4}{
  \pgfmathsetmacro{\cx}{\r*cos(\t)}\pgfmathsetmacro{\cy}{\r*sin(\t)}
  \pgfmathsetmacro{\px}{1+\kr*cos(\t-\ph)}\pgfmathsetmacro{\py}{\kr*sin(\t-\ph)}
  \node[circle,fill=fblue,text=white,inner sep=1.1pt,font=\scriptsize] at (\cx,\cy) {\l};
  \node[circle,fill=forange!85!black,text=white,inner sep=1.1pt,font=\scriptsize] at (\px,\py) {\l};}
\fill (0,0) circle[radius=.022]; \node[below left=-1pt] at (0,0) {$y_0$};
\fill (1,0) circle[radius=.022]; \node[below left=-1pt] at (1,0) {$x_0$};
\draw[-{Stealth[length=5pt]},line width=.7pt] (1,0) -- ++(.25,0) node[pos=.62,above=-1pt] {$e$};
\node[anchor=east] at (-.74,.76) {$B(y_0,R_0)$};
\node[fblue!80!black,anchor=west] at (.36,1.24) {ball with centre 1, radius $R(y_0+\eta)$};
\node[fblue!80!black,anchor=east] at (-.92,-.72) {ball with centre 3};
\node[align=left,anchor=west] at (1.72,.42) {centres $y_0+\eta$, $|\eta|=r$: \textcolor{fblue!85!black}{blue}\\[2pt] points $x_0+A\eta$: \textcolor{forange!80!black}{orange}\\[6pt] $A=k\,O$,\quad $A^{\mathsf T}e=e+\kappa$\\[2pt] $\kappa=\nabla R(y_0)$};
\end{tikzpicture}

%% file: fig_contact.tex
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
\definecolor{ctblue}{HTML}{185FA5}\definecolor{ctgold}{HTML}{C55213}
\node[anchor=west] at (0,4.65) {\textbf{(a)}\quad A common slope at contact};
\node[anchor=west] at (8.35,4.65) {\textbf{(b)}\quad Radial characteristics};
\begin{scope}[shift={(.45,.48)}]
\draw[->,black!70] (0,0)--(6.85,0) node[right] {$a$};
\draw[->,black!70] (0,0)--(0,3.85);
\draw[densely dotted,black!55] (3,0) node[below] {$\tau-b$}--(3,1.8);
\fill[ctblue!9] plot[domain=.25:5.9,samples=60] (\x,{1.8+.48*(\x-3)+.045*(\x-3)^2}) -- plot[domain=5.9:.25,samples=60] (\x,{1.8+.48*(\x-3)-.035*(\x-3)^2})--cycle;
\draw[ctblue,thick] plot[domain=.25:5.9,samples=60] (\x,{1.8+.48*(\x-3)+.045*(\x-3)^2});
\draw[ctgold,thick] plot[domain=.25:5.9,samples=60] (\x,{1.8+.48*(\x-3)-.035*(\x-3)^2});
\draw[black!80,dashed] (.2,.456)--(6.18,3.326);
\fill (3,1.8) circle(1.7pt);
\node[anchor=west,ctblue] at (.12,3.35) {$M(t,a+b)$};
\draw[ctblue,thin] (2.05,3.2)--(4.4,2.56);
\node[anchor=west,ctgold] at (3.3,.65) {$M(t+b,a)$};
\draw[ctgold,thin] (4.85,.9)--(5.45,2.72);
\node[anchor=west] at (.09,2.12) {$s>1$};
\draw[->] (1.25,2.02)--(2.78,1.74);
\end{scope}
\begin{scope}[shift={(9.1,.48)}]
\draw[->,black!70] (0,0)--(6.6,0) node[right] {$t$};
\draw[->,black!70] (0,0)--(0,3.9) node[left] {$a$};
\fill[ctblue!7] (0,3.6)--(6,0)--(0,1.4)--cycle;
\foreach \z in {1.4,1.95,3.05,3.6} {
 \draw[ctblue!75] (0,\z)--(6,0);
 \draw[ctblue!75,-{Stealth[length=4pt]}] (1,{5*\z/6})--(1.2,{.8*\z});}
\draw[ctgold,very thick] (0,2.5) node[left] {$a_0$}--(6,0);
\draw[ctgold,thick,->] (1.25,1.979)--(1.6,1.833);
\draw[densely dotted] (2.5,0) node[below] {$T$}--(2.5,3.9);
\fill[ctgold] (2.5,1.4583) circle(2.2pt);
\fill (6,0) circle(1.5pt) node[below] {$\rho$};
\node[anchor=west] at (2.75,3.28) {$\displaystyle\frac{a}{\rho-t}=\frac{a_0}\rho$};
\node[anchor=west,ctgold] at (3.05,2.00) {$a(T)$};
\draw[->,ctgold] (3.0,1.9)--(2.6,1.55);
\end{scope}
\end{tikzpicture}

%% file: fig_polyhedral.tex
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth]
\definecolor{polblue}{HTML}{125692}\definecolor{polred}{HTML}{BA4414}
\definecolor{polteal}{HTML}{0E7770}
\tikzset{flux/.style={->,line width=1.05pt,polred},grad/.style={->,line width=1pt,polblue,densely dashed}}
\begin{scope}[shift={(3.55,2.55)}]
\node at (0,2.77) {\textbf{(a)}\quad $H(q)=\|q\|_\infty$, \enspace $r(x)=\|x\|_1$};
\fill[polteal!7] (2,0)--(0,2)--(-2,0)--(0,-2)--cycle;
\foreach \a in {.7,1.35,2} {
 \draw[polteal!68] (\a,0)--(0,\a)--(-\a,0)--(0,-\a)--cycle;}
\draw[polteal,thick] (2,0)--(0,2)--(-2,0)--(0,-2)--cycle;
\foreach \ang in {0,90,180,270}{
 \begin{scope}[rotate=\ang]
 \foreach \x in {.4,1.6}{
  \pgfmathsetmacro{\y}{2-\x}
  \draw[black!35,thin] (0,0)--(\x,\y);
  \draw[flux] (\x,\y)--({1.40*\x},{1.40*\y});
  \draw[grad] (\x,\y)--({\x+.49},{\y+.49});
  \fill (\x,\y) circle(1.3pt);}
 \end{scope}}
\fill (0,0) circle(2pt);
\node at (0,-2.64) {$-D U\ \parallel\ (\operatorname{sgn}x_1,\operatorname{sgn}x_2)$};
\end{scope}
\begin{scope}[shift={(11.72,2.55)}]
\node at (0,2.77) {\textbf{(b)}\quad $H(q)=\|q\|_1$, \enspace $r(x)=\|x\|_\infty$};
\fill[polteal!7] (-1.5,-1.5) rectangle (1.5,1.5);
\foreach \a in {.5,1,1.5} {
 \draw[polteal!68] (-\a,-\a) rectangle (\a,\a);}
\draw[polteal,thick] (-1.5,-1.5) rectangle (1.5,1.5);
\foreach \ang in {0,90,180,270}{
 \begin{scope}[rotate=\ang]
 \foreach \x in {-.95,.95}{
  \draw[black!35,thin] (0,0)--(\x,1.5);
  \draw[flux] (\x,1.5)--({1.41*\x},2.115);
  \draw[grad] (\x,1.5)--(\x,2.27);
  \fill (\x,1.5) circle(1.3pt);}
 \end{scope}}
\fill (0,0) circle(2pt);
\node at (0,-2.64) {$-D U\ \parallel\ \operatorname{sgn}(x_j)e_j$ for $|x_j|=r$};
\end{scope}
\draw[grad] (2.53,-.82)--(3.58,-.82) node[right,black] {Normal to the level set};
\draw[flux] (9.38,-.82)--(10.43,-.82) node[right,black] {Radial flux $-Z$};
\end{tikzpicture}